\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=160mm,height=242mm,headheight=14pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}

\usepackage{microtype,booktabs,graphicx,enumitem,needspace,fancyhdr,xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period]{caption}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\usepackage{bookmark}
\definecolor{blueblack}{HTML}{183855}
\definecolor{diameter}{HTML}{1D4C68}
\definecolor{leaf}{HTML}{AA411A}
\definecolor{teal}{HTML}{1D4C68}
\hypersetup{colorlinks=true,linkcolor=blueblack,urlcolor=blueblack,citecolor=blueblack,
 pdftitle={A complete solution to Erd\H{o}s Problem 1045 on the maximum product of distances in a planar set of given diameter},
 pdfauthor={Brian Yu},pdfsubject={Erd\H{o}s problem 1045},
 pdfkeywords={Erd\H{o}s Problem 1045, diameter, discriminant, logarithmic energy, extremal polygons}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}

\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\setlist{topsep=4pt plus 1pt,partopsep=0pt,itemsep=2.5pt,parsep=1pt,leftmargin=1.6em}
\setlist[itemize]{label={\(\circ\)}}
\setlist[enumerate]{label={\arabic*.}}

\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\filelink}[2]{\href{https://github.com/spiderduckpig/erdos-1045/blob/651f846561407ae222c2a322118adcc54b97982e/proof/#1}{#2}}
\newcommand{\chapterref}[1]{\hyperref[sec:#1]{\S\ref*{sec:#1}}}
\newcommand{\subpair}[3]{\S\S\ref{sec:#1}.#2 and~\ref{sec:#1}.#3}
\newcommand{\sectionlink}[3]{\hyperref[#3]{\S\ref*{sec:#1}.#2}}
\newcommand{\equationlink}[3]{\hyperlink{eq-#3}{(\ref*{sec:#1}.#2)}}
\newcommand{\minorhead}[2]{\par\Needspace{4\baselineskip}\smallskip\noindent\phantomsection\label{#1}\textit{#2.}\enspace}

\newsavebox{\formula}
\newlength{\available}
\newcommand{\displaymathblock}[3]{%
\begin{equation*}
\setlength{\available}{\linewidth}%
\if\relax\detokenize{#2}\relax\else\addtolength{\available}{-39pt}\fi
\sbox{\formula}{\(\displaystyle #3\)}%
\if\relax\detokenize{#2}\relax\else
 \hbox{\raisebox{\dimexpr\ht\formula+8pt\relax}[0pt][0pt]{\hypertarget{eq-#1}{}}}%
\fi
\ifdim\wd\formula>\available
 \typeout{FORMULA #1 WIDTH \the\wd\formula\space LIMIT \the\available}%
 \resizebox{\available}{!}{\usebox{\formula}}%
\else\usebox{\formula}\fi
\if\relax\detokenize{#2}\relax\else\tag{\thesection.#2}\fi
\end{equation*}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A complete solution to Erd\H{o}s Problem 1045 on the maximum\\[3pt]
product of distances in a planar set of given diameter\par}
\vspace{9pt}
{\large\scshape Brian Yu\par}
\end{center}
\begin{abstract}
\noindent
We determine the largest possible product of the mutual distances
of \(n\) points in the plane when no distance exceeds two. For each
\(n\ge3\) the maximizing set is unique up to translation and rotation. For odd \(n\) it is a regular polygon.
For even \(n\ge6\) the diameters form a cycle of length \(n-3\) with three
pendant edges. The leaves divide the boundary into three paths whose
lengths differ by at most one. We recover the polygon and the maximum
by a finite algebraic rule. For even \(n\ge6\) the parameters range over
one open simplex if \(6\mid n\), and a product of two open simplices
otherwise. For \(n\ge3\) a stress inequality forces every local maximizer
with positive product to have \(n\) diameters. The proof uses finite computations.
The classification for every \(n\) has also been formalized in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let \(P\) be a monic polynomial of degree \(n\) whose zeros have diameter
at most two. How large can its discriminant be in absolute value?
Erd\H{o}s, Herzog and Piranian \cite[Problem~13]{EHP} asked this question
in 1958 and suggested the regular polygon. If \(z_0,\ldots,z_{n-1}\) are the zeros,
we seek
\[
 M_n=\max_{\substack{z_i\in\C\\ |z_i-z_j|\le 2}}
       \Delta(z),\qquad
 \Delta(z)=\prod_{i<j}|z_i-z_j|^2
          =\prod_{i\ne j}|z_i-z_j|.
\]
Fixing \(z_0=0\) gives compactness. For \(n\ge2\) a maximizer has
distinct points and diameter exactly two.

There is a quick explanation for the difficulty at even orders.
Take the vertices of a regular \(2m\)-gon, \(m\ge2\), and translate the
two ends of just one diameter together. All diameters keep their lengths
and the other inequalities remain strict for small translations. Up to a
constant factor the product is the squared modulus of a nonconstant
polynomial in the complex translation. The maximum modulus principle
excludes a local maximum. Danzer and Pommerenke \cite{DP} discovered
the failure of the regular polygon at even orders.

Call two points \emph{partners} if they are at distance two. They are
then adjacent in the \emph{diameter graph}. A leaf has just one partner.
We number the vertices of a convex polygon counterclockwise, taking
indices modulo \(n\).

\begin{theorem}\label{th:shape}
For every \(n\ge 3\) there is a unique maximizing set up to translation
and rotation. It is in strictly convex position.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(n\) is odd, the maximizing polygon is regular and
\[
 M_n=n^n\sec^{\,n(n-1)}\!\frac{\pi}{2n}.
\]
\item If \(n=2m\ge6\), number the vertices starting at a suitable leaf.
Every vertex \(j\) has \(j+m\) as a partner. The leaves are precisely
\[
 0,\qquad m-b,\qquad m+b,\qquad b=\left\lfloor\frac{m+1}{3}\right\rfloor.
\]
The graph consists of a cycle of length \(n-3\) and three pendant edges.
Proposition~\ref{p:pattern} below specifies every edge in boundary order.
The polygon has three axes of symmetry if \(6\mid n\), and one otherwise.
\end{enumerate}
\end{theorem}

The empty products give \(M_0=M_1=1\), and \(M_2=4\).
At four points take the vertices of an equilateral triangle of side two
and the midpoint of one of the three arcs of its Reuleaux triangle
(\sectionlink{SATURATION}{7}{sec-SATURATION-7}).
The first two nonregular values are
\[
 M_4=2^{12}(7-4\sqrt3),\qquad M_6=2^{33}(2-\sqrt3)^9 .
\]

\begin{figure}[tbp]
\centering
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tikzpicture}[x=1.86cm,y=1.86cm,line cap=round,line join=round]
\path[use as bounding box] (-1.18,-1.20) rectangle (1.18,1.20);
\coordinate (p0) at (0.00000000,0.88457221);
\coordinate (p1) at (-0.57828342,0.79914483);
\coordinate (p2) at (-1.00000000,0.38468920);
\coordinate (p3) at (-0.89676983,-0.24955381);
\coordinate (p4) at (-0.59733764,-0.81885243);
\coordinate (p5) at (-0.00000000,-1.11542779);
\coordinate (p6) at (0.59733764,-0.81885243);
\coordinate (p7) at (0.89676983,-0.24955381);
\coordinate (p8) at (1.00000000,0.38468920);
\coordinate (p9) at (0.57828342,0.79914483);
\draw[black!34,line width=.5pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p9)--cycle;
\draw[diameter,line width=.7pt] (p1)--(p5);
\draw[diameter,line width=.7pt] (p1)--(p6);
\draw[diameter,line width=.7pt] (p2)--(p6);
\draw[diameter,line width=.7pt] (p2)--(p8);
\draw[diameter,line width=.7pt] (p4)--(p8);
\draw[diameter,line width=.7pt] (p4)--(p9);
\draw[diameter,line width=.7pt] (p5)--(p9);
\draw[leaf,line width=1.15pt] (p0)--(p5);
\draw[leaf,line width=1.15pt] (p2)--(p7);
\draw[leaf,line width=1.15pt] (p3)--(p8);
\filldraw[fill=leaf,draw=white,line width=.32pt] (p0) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p1) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p2) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p3) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p4) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p5) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p6) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p7) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p8) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p9) circle[radius=1.65pt];
\end{tikzpicture}\par
\small \(n=10\quad(3,1,3)\)
\end{minipage}\hfill%
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tikzpicture}[x=1.86cm,y=1.86cm,line cap=round,line join=round]
\path[use as bounding box] (-1.18,-1.20) rectangle (1.18,1.20);
\coordinate (p0) at (0.00000000,0.92401499);
\coordinate (p1) at (-0.51755862,0.85588793);
\coordinate (p2) at (-0.93183036,0.53799251);
\coordinate (p3) at (-1.00000000,0.02027495);
\coordinate (p4) at (-0.80022045,-0.46200749);
\coordinate (p5) at (-0.48244138,-0.87616288);
\coordinate (p6) at (-0.00000000,-1.07598501);
\coordinate (p7) at (0.48244138,-0.87616288);
\coordinate (p8) at (0.80022045,-0.46200749);
\coordinate (p9) at (1.00000000,0.02027495);
\coordinate (p10) at (0.93183036,0.53799251);
\coordinate (p11) at (0.51755862,0.85588793);
\draw[black!34,line width=.5pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p9)--(p10)--(p11)--cycle;
\draw[diameter,line width=.7pt] (p1)--(p6);
\draw[diameter,line width=.7pt] (p1)--(p7);
\draw[diameter,line width=.7pt] (p2)--(p7);
\draw[diameter,line width=.7pt] (p2)--(p9);
\draw[diameter,line width=.7pt] (p3)--(p9);
\draw[diameter,line width=.7pt] (p3)--(p10);
\draw[diameter,line width=.7pt] (p5)--(p10);
\draw[diameter,line width=.7pt] (p5)--(p11);
\draw[diameter,line width=.7pt] (p6)--(p11);
\draw[leaf,line width=1.15pt] (p0)--(p6);
\draw[leaf,line width=1.15pt] (p2)--(p8);
\draw[leaf,line width=1.15pt] (p4)--(p10);
\filldraw[fill=leaf,draw=white,line width=.32pt] (p0) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p1) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p2) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p3) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p4) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p5) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p6) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p7) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p8) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p9) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p10) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p11) circle[radius=1.65pt];
\end{tikzpicture}\par
\small \(n=12\quad(3,3,3)\)
\end{minipage}\hfill%
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tikzpicture}[x=1.86cm,y=1.86cm,line cap=round,line join=round]
\path[use as bounding box] (-1.18,-1.20) rectangle (1.18,1.20);
\coordinate (p0) at (0.00000000,0.95020299);
\coordinate (p1) at (-0.45997748,0.89658957);
\coordinate (p2) at (-0.85099656,0.64848512);
\coordinate (p3) at (-1.00000000,0.22335994);
\coordinate (p4) at (-0.94992043,-0.22139879);
\coordinate (p5) at (-0.71751495,-0.59239024);
\coordinate (p6) at (-0.40882659,-0.90484860);
\coordinate (p7) at (-0.00000000,-1.04979701);
\coordinate (p8) at (0.40882659,-0.90484860);
\coordinate (p9) at (0.71751495,-0.59239024);
\coordinate (p10) at (0.94992043,-0.22139879);
\coordinate (p11) at (1.00000000,0.22335994);
\coordinate (p12) at (0.85099656,0.64848512);
\coordinate (p13) at (0.45997748,0.89658957);
\draw[black!34,line width=.5pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--(p7)--(p8)--(p9)--(p10)--(p11)--(p12)--(p13)--cycle;
\draw[diameter,line width=.7pt] (p1)--(p7);
\draw[diameter,line width=.7pt] (p1)--(p8);
\draw[diameter,line width=.7pt] (p2)--(p8);
\draw[diameter,line width=.7pt] (p2)--(p10);
\draw[diameter,line width=.7pt] (p3)--(p10);
\draw[diameter,line width=.7pt] (p3)--(p11);
\draw[diameter,line width=.7pt] (p4)--(p11);
\draw[diameter,line width=.7pt] (p4)--(p12);
\draw[diameter,line width=.7pt] (p6)--(p12);
\draw[diameter,line width=.7pt] (p6)--(p13);
\draw[diameter,line width=.7pt] (p7)--(p13);
\draw[leaf,line width=1.15pt] (p0)--(p7);
\draw[leaf,line width=1.15pt] (p2)--(p9);
\draw[leaf,line width=1.15pt] (p5)--(p12);
\filldraw[fill=leaf,draw=white,line width=.32pt] (p0) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p1) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p2) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p3) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p4) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p5) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p6) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p7) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p8) circle[radius=1.65pt];
\filldraw[fill=leaf,draw=white,line width=.32pt] (p9) circle[radius=2.24pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p10) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p11) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p12) circle[radius=1.65pt];
\filldraw[fill=diameter,draw=white,line width=.32pt] (p13) circle[radius=1.65pt];
\end{tikzpicture}\par
\small \(n=14\quad(3,5,3)\)
\end{minipage}
\caption{Three maximizers. The heavy edges end at leaves. The triples count the edges of the diameter cycle between successive attachment vertices. The pale outlines indicate boundary order.}\label{fig:examples}
\end{figure}

\noindent
The three gaps on the boundary in part~(ii) are \(m-b,2b,m-b\)
up to cyclic order. Equivalently, the two nonzero indices are
\[
       m-b=\left\lfloor\frac{n+1}3\right\rfloor,\qquad
       m+b=\left\lfloor\frac{2n+1}3\right\rfloor .
\]
Thus the sizes of the three gaps differ by at most one. Along the \emph{cycle} the
corresponding path lengths between attachment vertices are
\(2b-1,2(m-2b)-1,2b-1\).
The order in which a diameter changes its two ends explains both
sequences.

\begin{theorem}\label{th:value}
For \(n=2m\ge6\) the rule in \S\ref{sec:ROOT} gives \(M_n\) as the
largest member of an explicitly specified finite set of real algebraic
numbers. It recovers a maximizing polygon. After the circle equations
and linear equations are imposed, the number of free real parameters is
\[
  \begin{cases}
       n/6-1, & 6\mid n,\\
       n/2-2, & 6\nmid n.
  \end{cases}
\]
\end{theorem}

The rule requires just one ordered graph for each \(n\). For twelve points one real parameter suffices, yet \(M_{12}\)
has degree \(52\) over \(\mathbb Q\) (\S\ref{sec:TWELVE}).
For odd \(n\), the formula follows at once from the maximizing shape.
The circumradius is \(R=\sec(\pi/(2n))\), and the derivative of
\(X^n-R^n\) has modulus \(nR^{n-1}\) at each of its zeros.
Multiplying these \(n\) identities gives the discriminant. In particular
\(M_n/n^n\to\exp(\pi^2/8)\) through odd values of \(n\).

\subsection{Previous work}
For early estimates on the discriminant see Pommerenke \cite{Pom}.
Danzer and Pommerenke \cite{DP} settled the four-point case, and
Ibragimov and Le \cite{IL} the five-point case. Liu \cite{Liu}
determined the maximum and proved uniqueness for \(6\le n\le9\).
Eren \cite{Eren} treated the odd orders through fifteen.
There are separate proofs at six and seven points \cite{Cole,Radoff}
and a conditional result at seventeen \cite{Pribil}.

How much can be gained at an even order by departing from the regular
polygon? Sothanaphan \cite{Soth} proved that the gain stays bounded
away from zero, in the sense that
\(\liminf_{m\to\infty} M_{2m}/(2m)^{2m}>1\).
Cambie, Decadt, Dong, Hu and Tang \cite{CD} improved the bound
(see also Wang \cite{Wang}). Their Conjecture~4 predicts regularity at odd orders, the symmetries
in Theorem~\ref{th:shape} at even orders, and the cycle with three
leaves. The cycle assertion requires \(n\ge6\). We determine also the
three points of attachment and the order of all the partners.

Davis \cite{Davis} proved that for \(n\ge1600\) the
diameters of a maximizer form a connected unicyclic graph and that all
contact multipliers are positive. B.~Hu \cite{Hu} proved the eventual
classification, with bounds \(2^{10^8}\) in the odd case and
\(2^{10^{120}}\) in the even case. We use his sign representation
and Fourier model. The odd assertion for every order also follows from
Zhou's sharp perimeter inequality \cite{Zhou}. The chord estimates below
use the paired projection of \cite{Puniru}. We include the odd argument
because the quantitative terms that can be dropped there provide the
starting estimate in the even case.

\subsection{Outline of the proof}
Two questions arise even if one knows in advance the isomorphism type
of the diameter graph. Where do its vertices lie in the cyclic order?
And how does one distinguish different realizations of the same
ordered graph? It helps to answer the first question before attacking
the second.

We start in \S\ref{sec:ROOT} with the value rule, taking as input
one statement about ordered graphs, Proposition~\ref{p:pattern}.
Its proof occupies the rest of the main argument. First we show that
every local maximum has precisely \(n\) diameters. The main device in
\S\ref{sec:SATURATION} is a second convex polygon whose sides are the
contact forces. A stress inequality on this polygon excludes a tree of
diameters, even when nothing is known about the value at the local
maximum. In \S\ref{sec:BRIDGE} we bound the gain in log discriminant
by a multiple of the gain in perimeter. The difference polygon shows
why this settles every odd order.

For even \(n=2m\), consider in turn the two ends of a directed diameter.
At each change in direction just one end advances by one vertex.
If every opposite pair is a diameter, two successive advances take
\((j,j+m)\) to \((j+1,j+m+1)\). Their order is a sign. The entire
graph can then be specified by \(m\) signs. The difficult point is
proving that the walk does return to an opposite pair every two steps.
A missed pair forces an imbalance in the contact forces. Estimates
from the chord sums exclude this imbalance in \S\ref{sec:CONE}.

The leading term in the comparison among signs is a quadratic form.
For large \(n\) its two largest distinct values differ by a quantity
between \(8/n^2\) and \(13/n^2\) (\S\ref{sec:BOX}).
A uniform approximation with error \(O(n^{-2})\) therefore need not
choose the right graph. We keep the displacement of the diameter
midpoints forced by the signs in the comparison. This selects the
graph. A second variation on a small neighborhood gives uniqueness
of its realization (\S\ref{sec:FROZEN}).

We give the basic identities in \S\ref{sec:CORE}. The two finite
ranges require different arguments. At \(6\le n\le14\) we compare
all possible graphs using the directions of the diameters
(\S\ref{sec:SINE}). For \(16\le n\le126\) we first prove the
opposite-pair property, then use a quadratic upper bound separately
on each remaining class of signs (\S\ref{sec:SECANT}).
The ranges meet at explicit inequalities. There is no appeal to an
unspecified sufficiently large order.

The last three sections give error bounds for numerical evaluation,
a bound for the degree of a common field of coordinates and the
calculation at \(n=12\). They are independent of the proof of the classification.
The finite inequalities, their input data and their verifiers are
available in \cite{cert}. A separate formalization \cite{Lean} proves
the classification for every order, including the finite cases. The two
arguments differ in some of the estimates and finite comparisons.
The \hyperref[verification]{final note} specifies what has been formalized.
\section{Recovering the extremal polygon from its diameters}\label{sec:ROOT}
We first assume the geometric part of the argument. Throughout this
section \(n=2m\ge6\). Put \(b=\lfloor(m+1)/3\rfloor\) and form the list
\[
  (\sigma_0,\ldots,\sigma_{m-1})=
       (\underbrace{+,\ldots,+}_{b},
        \underbrace{-,\ldots,-}_{m-2b},
        \underbrace{+,\ldots,+}_{b}),\qquad
  \sigma_{j+m}=-\sigma_j ,
\]
where the signs have values \(1,-1\). Use cyclic subscripts.

\subsection{The order of the partners}\label{sec-ROOT-1}
\begin{prop}[Ordered diameters]\label{p:pattern}
A maximizing set can be listed in counterclockwise order so that its
diameters are precisely the \(m\) pairs \((j,j+m)\) and the \(m\) pairs
\[
  \begin{cases}
   (j+1,j+m) &\text{if }\sigma_j=1,\\
   (j,j+m+1) &\text{if }\sigma_j=-1
  \end{cases}
  \qquad (0\le j<m).
\]
Any two maximizing lists with these contacts coincide after the
normalization \(Z_0=1,\ Z_m=-1\).
\end{prop}

This is a statement about the global maximum. No uniqueness assertion
for arbitrary stationary points is needed.
It follows for \(6\le n\le14\) from \S\ref{sec:SINE}, including
\sectionlink{SINE}{10}{sec-SINE-14}, for \(16\le n\le126\) from
\S\S\ref{sec:CONE}--\ref{sec:SECANT}, and for \(n\ge128\)
from \S\S\ref{sec:BOX}, \ref{sec:CONE} and \ref{sec:FROZEN}.
The change from signs to cycle lengths is proved in
\sectionlink{CORE}{1}{sec-CORE-1}.

\begin{proof}[Deduction of Theorem~\ref{th:shape}\,\textup{(ii)}]
The degree of \(j\) is
\(1+\mathbf1_{\{\sigma_{j-1}=1\}}+\mathbf1_{\{\sigma_j=-1\}}\).
Thus a leaf occurs exactly where a minus is followed by a plus.
The three positions are \(0,m-b,m+b\).
Since \(\sigma_{-1-j}=-\sigma_j\), the list
\((\overline{Z_{-j}})_j\) is another normalized maximizing list with
the same diameters. Consequently \(Z_{-j}=\overline{Z_j}\).
In particular, even a reflected maximizer is directly congruent to the
original one.

A rotation preserving the set acts by a cyclic shift of the boundary
and must permute the three leaves. A nonidentity shift fixes no vertex,
so it must cycle the three. This requires equal gaps, that is, \(3\mid m\).
Conversely, in that case a shift by \(2m/3\) preserves the signs, hence
is realized by a direct isometry of the maximizing set, necessarily a
rotation of order three. Composing the reflection found above with
the rotations gives all reversing symmetries. This proves the assertion.
\end{proof}

\subsection{Simplex coordinates}\label{sec-ROOT-2}
There is a convenient way to draw a polygon with the required
partners. Begin with one horizontal diameter. Swing it about one end
and then about the other, always turning counterclockwise.
The signs tell us which end to hold fixed first. The problem is to
choose the angles so that the walk closes. In the following coordinates
this is a linear condition.

Orient the diameters in increasing order of argument, starting with the
one from \(-1\) to \(1\), and divide their vectors by two. Write the
result as \(U_k\), where
\[
 U_0=1,\qquad U_{k+n}=-U_k,\qquad
  0=\arg U_0<\arg U_1<\cdots<\arg U_n=\pi .
\]
The walk in \sectionlink{CORE}{1}{sec-CORE-1} puts the opposite pairs
at the even positions. Write \(C_j=(Z_j+Z_{j+m})/2\).
The intervening diameter gives the recursion
\displaymathblock{ROOT-5}{1}{
\begin{aligned}
 C_0&=0, & C_{j+1}-C_j&=\sigma_j(2U_{2j+1}-U_{2j}-U_{2j+2}),\\
 Z_j&=C_j+U_{2j}, & Z_{j+m}&=C_j-U_{2j}\qquad(0\le j<m).
\end{aligned}
}
For instance, in the plus case \(Z_{j+1}-Z_{j+m}=2U_{2j+1}\).
Subtracting the two known half-diameters gives the first line of
\equationlink{ROOT}{1}{ROOT-5}. Since \(U_n=-U_0\), the two moving
ends finish exactly where the other began if and only if \(C_m=0\).

By reflection \(U_{n-k}=-\overline{U_k}\), so \(U_m=\ii\).
Put \(x_j=\Im U_j\) for \(0\le j\le m\), and set
\[
 t_k=x_{k+1}-x_k,\qquad
 a_{2j}=\sigma_j,\quad a_{2j+1}=-\sigma_j .
\]
The identity \(a_{n-1-k}=-a_k\) pairs the summands in the closure equation as follows.
\[
 C_m=\sum_{k=0}^{n-1} a_k(U_{k+1}-U_k)
     =2\ii\sum_{k=0}^{m-1}a_kt_k .
\]
Thus the \(t_k\) are positive, and the condition
\(\sum_{k<m}t_k=1\) together with closure becomes
\begin{equation}\tag{2.2}\label{gaps}
    \sum_{\substack{0\le k<m\\a_k=1}}t_k
    =\sum_{\substack{0\le k<m\\a_k=-1}}t_k=\frac12 .
\end{equation}
Here and below an open simplex means its relative interior.
There are \(\lfloor m/2\rfloor\) terms in the first sum and
\(\lceil m/2\rceil\) in the second. In fact the signs occur in opposite
pairs, with an additional minus if \(m\) is odd.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.65cm,y=1.65cm,line cap=round,line join=round,
                       every node/.style={font=\small}]
\pgfmathsetmacro{\xa}{sqrt(15)/2-1}
\pgfmathsetmacro{\xb}{\xa-sqrt(3)}
\pgfmathsetmacro{\xc}{\xa-sqrt(7)/2}
\coordinate (v0) at (1,0);
\coordinate (v1) at (\xa,.5);
\coordinate (v2) at (\xc,1);
\coordinate (v3) at (\xb,.5);
\coordinate (v4) at (-1,0);
\coordinate (v5) at (\xb,-.5);
\coordinate (v6) at (\xc,-1);
\coordinate (v7) at (\xa,-.5);
\draw[black!42] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--cycle;
\foreach \i/\j in {4/0,5/1,6/2}
 \draw[diameter,line width=.83pt,-{Stealth[length=1.65mm]},shorten >=1.5pt]
 (v\i)--(v\j);
\foreach \i/\j in {4/1,6/1}
 \draw[leaf,line width=1.04pt,-{Stealth[length=1.65mm]},shorten >=1.5pt]
 (v\i)--(v\j);
\foreach \i/\pos in {0/right,1/right,2/above,3/left,4/left,5/left,6/below,7/right}
 \fill[blueblack] (v\i) circle (1.45pt) node[\pos=2pt] {\(\i\)};
\begin{scope}[shift={(2.60,-.85)},scale=1.7]
\draw[black!28] (1.12,0)--(0,0)--(0,1.09);
\draw[black!43] (1,0) arc (0:90:1);
\foreach \i in {0,...,4}{
  \pgfmathsetmacro{\xx}{sqrt(1-\i*\i/16)}
  \coordinate (d\i) at (\xx,\i/4);
  \ifnum\i>0 \draw[black!28,dashed] (0,\i/4)--(d\i);\fi
  \draw[black!55] (-.02,\i/4)--(.02,\i/4);
}
\foreach \i/\lab in {0/0,1/{1/4},2/{1/2},3/{3/4},4/1}
 \node[left=2pt] at (0,\i/4) {\(\lab\)};
\foreach \i in {0,2,4}
 \draw[diameter,line width=.83pt,-{Stealth[length=1.65mm]}] (0,0)--(d\i);
\foreach \i in {1,3}
 \draw[leaf,line width=1.04pt,-{Stealth[length=1.65mm]}] (0,0)--(d\i);
\foreach \i/\pos in {0/right,1/right,2/above right,3/above right,4/above}
 \node[\pos=1.5pt] at (d\i) {\(U_{\i}\)};
\end{scope}
\end{tikzpicture}
\caption{Five consecutive diameters of an octagon, first in place and
then halved and drawn from a common origin. The head moves at the
first step, the tail at the second. For the next two steps the order
is reversed. The four equal increments in height give unequal
increments in angle.}\label{fig:ends}
\end{figure}

At eight points the signs are \(+,-,-,+\).
The first four entries of \(a\) are \(+,-,-,+\), so
\(t_0+t_3=t_1+t_2=1/2\). The parameter domain is the open square
\(0<t_0,t_1<1/2\). Figure~\ref{fig:ends} shows the polygon at
its center. We have specified the partners without having to know
the optimum.

If \(6\nmid n\), use all of \eqref{gaps}. Take partial sums from
\(x_0=0\), put \(U_j=y_j+\ii x_j\), where \(y_j=\sqrt{1-x_j^2}\)
for \(0\le j\le m\), and complete the list by reflection.

If \(n=6r\), we can do better. Shifting a vertex by \(2r\) steps
shifts the directions by \(4r\) steps. The rotation proved above has
positive angle \(2\pi/3\), since \(0<\arg U_{4r}<\pi\). Taking antipodes gives
\[
 U_{k+2r}=\zeta U_k,\qquad
 \zeta=(1+\ii\sqrt3)/2,\qquad U_r=(\sqrt3+\ii)/2,
\]
where the last identity uses reflection.
Take \(t_0,\ldots,t_{r-1}>0\) with sum \(1/2\). Recover \(x_j,y_j,U_j\)
through \(j=r\) as before, set \(U_{2r-j}=\zeta\overline{U_j}\),
and continue by the displayed rotation. Closure is automatic. Indeed
\(a_{k+2r}=-a_k\), so the three contributions differ by the successive
factors \(1,-\zeta,\zeta^2\), whose sum is zero.

\begin{lemma}\label{l:realize}
Every choice of increments just described gives, by~\equationlink{ROOT}{1}{ROOT-5}, a strictly
convex polygon of diameter two with precisely the prescribed partners.
No pairwise distance tests are necessary.
\end{lemma}
\begin{proof}
Consider the polygon with the \(2n\) vertices \(2U_k\) in their circular
order. The two edges from \(2U_{2j}\) to \(2U_{2j+2}\) through \(2U_{2j+1}\)
are, as vectors,
\[
       Z_{j+1}-Z_j,\qquad -(Z_{j+m+1}-Z_{j+m}),
\]
in this order for a plus sign, in reverse order for a minus sign.
The second half of the polygon gives their negatives. Thus the edges
of the list \(Z\) appear in cyclic order among strictly turning vectors,
and sum to zero. They form the boundary of a strictly convex polygon \(P\).
Indeed, projection on the left normal to any one edge first increases
and then decreases to its initial value in a traversal of the other edges.

The edge list of \(P-P\) is the angular merge of those of \(P\) and
\(-P\). There are no ties. We have just found this list, so the two
centrally symmetric polygons \(P-P\) and \(\operatorname{conv}\{2U_k\}\)
coincide, since both have center zero. Hence all distances are at most
two. Each difference of length two is a vertex of \(P-P\), represented
by a unique ordered pair by strict exposure in its own direction.
The \(n\) prescribed pairs already account for all \(2n\) vertices.
\end{proof}

The parametrization extends continuously to the closed simplices.
If any increment is zero, then two consecutive directions coincide.
By the edge correspondence in the proof, two consecutive sites of
the polygon then coincide as well. Thus the product vanishes on the
relative boundary. In particular the positive maximum within this
family is attained in its relative interior.

\subsection{The algebraic rule}\label{sec-ROOT-3}
In the case \(6\nmid n\) put \(d=m-1\), and in the case \(6\mid n\)
put \(d=n/6-1\). Use as variables the \(d\) pairs \(x_j,y_j\) with
\(x_j^2+y_j^2=1\), \(y_j>0\). The \(x_j\) are strictly increasing
between zero and the fixed right endpoint \(1\) or \(1/2\), respectively.
In particular, with \(j=1,\ldots,d\) there are \(d\) free coordinates
before imposing closure.
For \(6\nmid n\) the additional linear equation in \eqref{gaps} is
\[
 \sum_{j=1}^d c_jx_j=-c_m/2,\qquad
 c_{2j}=-(\sigma_{j-1}+\sigma_j),\quad c_{2j+1}=2\sigma_j .
\]
Indeed \(c_j=a_{j-1}-a_j\) and \(c_m=2a_{m-1}\).

Complete the directions as above and use \equationlink{ROOT}{1}{ROOT-5} formally, before imposing
the circle equations. Form the polynomials over \(\mathbb Q(\sqrt3)\)
\displaymathblock{ROOT-6}{3}{
 F=\prod_{0\le i<j<n}|Z_i-Z_j|^2,\qquad
 P_j=y_j\frac{\partial F}{\partial x_j}-x_j\frac{\partial F}{\partial y_j}.
}
Use \(T=F\) together with
\displaymathblock{ROOT-7}{4}{
 \begin{cases}
 P_j=\lambda c_j y_j\quad(1\le j\le d)\ \text{for some }\lambda\in\R,
      & 6\nmid n,\\
 P_j=0\quad(1\le j\le d), &6\mid n.
 \end{cases}
}
\emph{Take the largest real \(T\) for which these equations and the
preceding strict inequalities hold.} Recover the maximizing polygon from
the same solution by~\equationlink{ROOT}{1}{ROOT-5}. At six points there are no variables.
Substitution gives \(2^{33}(2-\sqrt3)^9\).

\subsection{Finiteness and correctness}\label{sec-ROOT-4}
\begin{proof}[Proof of Theorem~\ref{th:value}]
At the maximizing polygon all inequalities on the parameters are
strict. The derivative along the \(j\)th sine coordinate is \(P_j/y_j\).
In the first case the hyperplane has \(c_1=2\), so Lagrange multipliers
give \equationlink{ROOT}{4}{ROOT-7}. In the second case the derivatives vanish. Thus \(M_n\)
occurs, and every other candidate is at most \(M_n\) by
Lemma~\ref{l:realize}.

For completeness we show why the critical \emph{values} form a finite
set even if the equations have a positive-dimensional component. Append
\(p\prod_j y_j=1\) with one new indeterminate \(p\). If the ideal of
the equations contained no nonzero polynomial in \(T\) alone, it would
be proper over \(\mathbb Q(\sqrt3)(T)\), by clearing denominators.
Pass to the residue field at a maximal ideal. The derivation sending
\(T\) to \(1\) extends to this field. One can give the other elements of
a transcendence basis derivative zero and then differentiate minimal
polynomials, since the characteristic is zero. The circles give
\(\dot y_j=-x_j\dot x_j/y_j\). Consequently
\[
       1=\dot T=\sum_j(P_j/y_j)\dot x_j=0,
\]
using the derivative of the linear equation in the first case.
This contradiction proves finiteness. Elimination, real root isolation
and real quantifier elimination for the remaining sign conditions
now implement the rule.
\end{proof}

\begin{remark}[Failure of log concavity in the increments]\label{r:concavity}
Although the domain in~\eqref{gaps} is convex, the logarithm of the
product need not be concave. Already for \(n=16\) put
\[
 t(v)=\frac1{2000}\,(2,994,2,2,996-v,2,2,v),
      \qquad v=1,2,3 .
\]
The plus positions are \(0,2,4,7\). Write \(F_v\) for the
resulting product. Log concavity would give \(F_1 F_3\le F_2^2\).
In fact \(1.0278<F_1F_3/F_2^2<1.028\).

Here is a short integer check. Set \(B=10^{14}\) and compute \equationlink{ROOT}{1}{ROOT-5} in
units of \(1/B\), replacing each \(By_j\) by
\(\lfloor\sqrt{B^2-(Bx_j)^2}\rfloor\). Write \(D_{ij}\) for the
squared length in integer units. Each site moves by at most \(29/B\)
in the original scale by \equationlink{ROOT}{1}{ROOT-5}. Hence
\(\big|D_{ij}-B^2|Z_i-Z_j|^2\big|\le 232B+58^2<240B\).
Put \(A_v^\pm=\prod_{i<j}(D_{ij}\pm240B)\).
All factors are positive, and integer multiplication gives
\[
 10000 A_1^-A_3^->10278(A_2^+)^2,\qquad
 1000 A_1^+A_3^+<1028(A_2^-)^2.
\]
Thus even on the correct ordered graph the convexity of the parameter
domain alone will not give uniqueness by a global second variation.
\end{remark}
\section{The number of diameters at a local maximum}\label{sec:SATURATION}
\begin{theorem}\label{th:contacts}For every \(n\ge3\), at every local maximum with nonzero distance product under the planar diameter bound, there are exactly \(n\) diameter pairs. They form a connected graph consisting of one odd cycle with any remaining vertices attached directly to that cycle as leaves. The multipliers of all diameter pairs are strictly positive.\end{theorem}

Davis~\cite{Davis} proved the diameter count and strict positivity for
global maxima with \(n\ge1600\). We use his graph argument and his test
with two motions. The point that allows us to treat \emph{local}
maxima of arbitrary size is a second polygon. Its sides are the contact
forces. We prove that this polygon is convex by interpreting the
equilibrium equations as a Dirichlet problem and proving strict
monotonicity of its solution on a boundary arc.

\begin{theorem}[Stress inequality]\label{th:stress}Let \(p_1,\ldots,p_n\) be distinct planar sites of diameter one, with \(n\ge3\), every site incident to a unit pair. Suppose \(\lambda_{ij}=\lambda_{ji}\ge0\) vanish off the unit pairs and
\displaymathblock{SATURATION-1}{1}{
\sum_{j\ne i}\frac{p_i-p_j}{|p_i-p_j|^2}
=\sum_{j\ne i}\lambda_{ij}(p_i-p_j) \qquad\text{for each } i.
}
Then for every real list \(y\),
\displaymathblock{SATURATION-2}{2}{
\sum_{i<j}\lambda_{ij}(y_i-y_j)^2
\ \le\
\sum_{i<j}\frac{(y_i-y_j)^2}{|p_i-p_j|^2}.
}
Equality holds exactly for \(y_i=a+b\cdot p_i\) with \(a\in\mathbb R,\ b\in\mathbb R^2\).\end{theorem}

The term stress refers here to a real symmetric matrix that kills constants and the two lists of Cartesian coordinates. Theorem~\ref{th:stress} says that the difference of the two graph Laplacians in \equationlink{SATURATION}{2}{SATURATION-2} is a positive semidefinite stress of rank \(n-3\). Only the equality case for squared radii will be needed for Theorem~\ref{th:contacts}.

\subsection{Geometric and variational preliminaries}\label{sec-SATURATION-1}

Scale the diameter bound to one. Work with the logarithm \(F=\sum_{i<j}\log|p_i-p_j|\) of the unordered product, which has the same positive local maxima. A local maximum has diameter one by dilation. Its graph of unit pairs is connected. Otherwise one component could translate freely in a neighborhood of zero. The varying part of the product would be the modulus of a nonconstant complex polynomial in the translation, contradicting the maximum modulus principle.

At any configuration where each site has a unit partner, the disk of radius one about that partner strictly exposes the site. Thus all sites are vertices of their convex hull \(P\), listed henceforth counterclockwise, and no three are collinear. There are at most \(n\) unit pairs. Indeed \(P-P\) has at most \(2n\) sides, since the exposed face of a Minkowski sum is the sum of exposed faces and each of its edge normals occurs in a summand. Every oriented unit difference is an exposed vertex of \(P-P\) by the unit disk bound. Its representing ordered pair is unique by exposure at both sites.

Two disjoint unit pairs cross in their interiors. Otherwise they would be opposite sides of a convex quadrilateral. Adding strict triangle inequalities at the diagonal intersection makes the sum of the diagonals larger than two. In a simple cycle, remove one edge \(uv\) and consider the remaining path from \(u\) to \(v\). The internal vertices alternate sides of the line \(uv\) because each edge between them crosses \(uv\). The first and last internal vertices are on the same side, as they either coincide or the end edges of the path must cross. Hence the cycle is odd. A connected graph with at most \(n\) edges has at most one cycle. If a cycle exists, an edge disjoint from its vertices would have to cross every cycle edge, inducing an impossible two-coloring by the sides of its line. This proves the stated description in the cyclic case.

The differentials of the active functions \(\log|p_i-p_j|\) are linearly independent. In a dependence, a leaf forces its edge coefficient to vanish. Peeling leaves reduces to the empty graph or a cycle, where the two incident directions at a vertex are independent. Completing these functions to local smooth coordinates gives the first-order conditions \equationlink{SATURATION}{1}{SATURATION-1}, with unique nonnegative multipliers. Dilation gives \(\sum_{i<j}\lambda_{ij}=\binom n2\). Also, under the contact hypothesis of Theorem~\ref{th:stress}, \equationlink{SATURATION}{1}{SATURATION-1} alone forces some positive multiplier at each site, since the left side has positive component along any strictly exposing normal there.

Every bridge at a local maximum has positive multiplier. Translate one component of its deletion as above. If the multiplier were zero the log modulus of the cross polynomial would have zero differential. In a local holomorphic logarithm the leading nonconstant term would have degree \(h\ge2\). Its real part takes some positive value in every open half-plane of directions through zero, in particular the one strictly shortening the bridge. Small motions along such a ray are feasible and improve the product, a contradiction.

\subsection{A four-point inequality}\label{sec-SATURATION-2}

For sites all having unit partners and distinct \(a,b,c,d\) in boundary order, write \(d_{ij}=|p_i-p_j|\). We claim
\displaymathblock{SATURATION-3}{3}{
d_{ac}d_{bd}>\max(d_{ab}d_{cd},d_{ad}d_{bc}).
}
We include the geometric details, since mere convex position would be insufficient.

Enlarge the sites to a maximal compact convex set \(C\) of diameter one. This exists by the chain upper bound given by closure of the union, with every set in the chain containing the original sites. Every boundary point \(x\) has a unit partner, for otherwise one could adjoin an outside point close to \(x\), contradicting maximality. More precisely \textbf{any one} point at distance at most one from all of \(C\) is in \(C\), by taking the convex hull after adjoining it. Thus \(C\) is the intersection of unit disks centered on \(C\) and is strictly convex. For example, the midpoint of any chord of positive length lies uniformly inside every disk by the parallelogram identity. All original sites lie on its boundary.

For any unit outer normal \(v\) at \(x\in\partial C\), we have \(x-v\in C\). Indeed \(v\) lies in the cone of contact normals \(x-z\) with \(z\in C,\ |x-z|=1\). This cone is closed since the compact generating set has projection bounded below by a positive constant onto \(x-o\) for an interior point \(o\). If \(v\) were outside, separation followed by a small perturbation towards \(o-x\) would give a direction \(h\) with \(h\cdot v>0\) and \(h\cdot(x-z)<0\) for all contacts. Compactness gives a uniform strict decrease for near contacts, and slack elsewhere, so \(x+\epsilon h\) would belong to \(C\) for small positive \(\epsilon\), a contradiction. In a positive combination giving the unit vector \(v\) the coefficients sum to at least one. Each contact normal \(v_0\) satisfies
\((x-y)\cdot v_0\ge |x-y|^2/2\) for all \(y\in C\), by \(|x-v_0-y|\le1\). The same inequality follows for \(v\), proving the claim.

For two distinct boundary points rotate so \(x-y=d>0\) in complex coordinates. Write their unit outer normals as \(v=e^{i\alpha},\ w=-e^{i\beta}\), with angles in \([-\pi,\pi]\). Put
\displaymathblock{SATURATION-4}{}{
\gamma=\arcsin(d/2),\qquad s=|\alpha+\beta|/2,\quad t=|\alpha-\beta|/2.
}
The unit partner inequalities give \(s+t=\max(|\alpha|,|\beta|)\le\pi/2-\gamma\). Consequently
\displaymathblock{SATURATION-5}{}{
1\ge |(x-v)-(y-w)|^2
=(2\cos t-d\cos s)^2+d^2\sin^2s
\ge 4\sin^2s,
}
where \(2\cos t-d\cos s\ge 2\sin(\gamma+s)-d\cos s=2\cos\gamma\sin s\).
Thus \(|\alpha+\beta|\le\pi/3\). With counterclockwise arclength parameters \(r,u\), the derivatives of the boundary positions are \(iv,iw\) almost everywhere. Therefore
\displaymathblock{SATURATION-6}{}{
\partial_r\partial_u\log|x(r)-y(u)|
=-\Re\frac{v w}{(x-y)^2}\ge \frac1{2|x-y|^2}.
}
Integrate on the disjoint closed arcs \([a,b]\) and \([c,d]\), whose images have positive separation. Iterated integration is valid by absolute continuity of the positions and smoothness of the kernel away from coincidence. This gives \(\log(d_{ac}d_{bd}/(d_{ad}d_{bc}))>0\). Cycling the labels once gives \equationlink{SATURATION}{3}{SATURATION-3}.

\subsection{Strict monotonicity of a boundary voltage}\label{sec-SATURATION-3}

Set \(K_{ij}=d_{ij}^{-2}\) off the diagonal, \(L\) its weighted Laplacian, and \(D f_i=f_{i+1}-f_i\) with cyclic indices. Let \(L^+\) denote the inverse on the orthogonal complement of constants, extended by zero on constants.

\textbf{Lemma.} The matrix \(G=D^\top L^+D\) has zero row sums and strictly negative off-diagonal entries. This holds for any symmetric positive off-diagonal weights satisfying
\displaymathblock{SATURATION-7}{4}{
K_{ac}K_{bd}<\min(K_{ab}K_{cd},K_{ad}K_{bc})
\quad\text{for every cyclic quadruple }a,b,c,d.
}
Condition \equationlink{SATURATION}{4}{SATURATION-7} follows here from \equationlink{SATURATION}{3}{SATURATION-3}.

\textbf{Proof.} A column of \(D\), say column \(i\), injects one unit at \(i-1\) and takes one out at \(i\). The potential \(L^+D e_i\) is harmonic at the other sites, and its drop from \(i-1\) to \(i\) is positive by the positivity of \(L^+\) on nonconstant mean-zero vectors. Normalize by adding a constant and multiplying by a positive factor to set these endpoints at 1 and 0. Read the boundary \textbf{backwards} from \(i-1\) to \(i\), and temporarily label it \(0,\ldots,n-1\). We show the potential is strictly decreasing in this order.

For consecutive interior indices \(j,j+1\), choose positive rates \(c_j\) successively, starting with \(c_1=1\), such that
\displaymathblock{SATURATION-8}{5}{
\max_{b>j+1}\frac{K_{jb}}{K_{j+1,b}}
<\frac{c_{j+1}}{c_j}<
\min_{a<j}\frac{K_{ja}}{K_{j+1,a}}.
}
The strict gap follows from \equationlink{SATURATION}{4}{SATURATION-7} on \(a,j,j+1,b\), valid also in reverse order. For \(n=3\) there is just one interior site. Keep the endpoints fixed and iterate the simultaneous update
\displaymathblock{SATURATION-9}{}{
f_j\longmapsto f_j+\epsilon c_j\sum_{\ell\ne j} K_{j\ell}(f_\ell-f_j)
}
on all interior rows with \(\epsilon>0\) small enough for every diagonal entry of this stochastic matrix to be at least \(3/4\).

For two consecutive interior rows, \equationlink{SATURATION}{5}{SATURATION-8} gives greater mass in row \(j\) than row \(j+1\) at each \(a<j\), and less at each \(b>j+1\). At the cut between \(j\) and \(j+1\), the respective masses on the left are at least \(3/4\) and at most \(1/4\). It follows that \emph{every} proper nonempty initial segment has strictly greater mass in the earlier row. Summing by parts, any nonincreasing list with the fixed endpoints is sent to a strictly decreasing list. Endpoint comparisons are strict by the positive interior weights to both endpoints. Iterating from a nonincreasing list converges to the harmonic extension, since the interior submatrix has maximum row sum strictly less than one. The limit is nonincreasing, hence strictly decreasing by applying the update again.

In the original order, the entries of \(D^\top f\) are \(f_{j-1}-f_j\), all strictly negative except at \(i\). The normalization preserves their signs. This proves the off-diagonal claim, and \(D\mathbf1=0\) proves the row sums. \(\square\)

\subsection{A polygon stress fact}\label{sec-SATURATION-4}

The stress argument is due to Connelly \cite[Theorem~16.11]{Connelly}. We give the needed version to specify all signs and the strictness condition.

Let \(q_0,\ldots,q_{h-1}\) be the vertices of a strictly convex polygon in cyclic order. Let \(B\) be real symmetric with \(B\mathbf1=Bq^x=Bq^y=0\), and \(B_{rs}\ge0\) for distinct nonneighbors. Then \(B\succeq0\). If every diagonal is crossed in its relative interior by some chord \(rs\) with \(B_{rs}>0\) and endpoints strictly on opposite sides of its line, the kernel consists exactly of affine heights on the polygon.

To prove this, prescribe arbitrary heights \(H_r\). The lower hull of the lifted vertices gives a continuous convex piecewise affine interpolation, using every vertex by strict convexity of the base polygon. Triangulate its planar faces, using no extra vertices. Modulo an affine function, the interpolant is a nonnegative linear combination of the functions \(h_e\) given by positive parts of signed distances to the interior diagonals \(e\) of the triangulation. Indeed the gradient jump from negative side to positive side across each diagonal is a nonnegative multiple of its corresponding unit normal. The line of that diagonal cuts the polygon exactly in that diagonal, so the other hinge functions have no jumps across its open segment. Subtract the corresponding multiples and all triangular gradients agree.

Within a bilinear pairing \(h_e^\top B h_f\) one may independently reverse the sign convention for each hinge, since this changes it by an affine function. For distinct \(e,f\) take the two open sides pointing away from the other diagonal, possible since the diagonals do not cross. The supports at the vertices are disjoint and contain no neighboring pair between them. Indeed the endpoints of \(e\) are omitted on its selected arc and the endpoints of \(f\) on its selected arc, even if a vertex is shared. For \(e=f\), choose the opposite open arcs. Thus every such pairing is nonnegative, and each self-pairing is positive under the crossing hypothesis. This proves the assertion.

\subsection{The contact force polygon}\label{sec-SATURATION-5}

Assume \equationlink{SATURATION}{1}{SATURATION-1} and the hypotheses of Theorem~\ref{th:stress}. Write \(m\) for the number of \textbf{positive} multipliers. We have \(2\le m\le n\). Take both orientations of each positive pair \(ij\), using the vector \(p_i-p_j\) for source \(i\) and target \(j\). List these vectors \(u_r\) in increasing angular order around the circle, starting at any gap. The vectors are distinct by the uniqueness in \sectionlink{SATURATION}{1}{sec-SATURATION-1}. Opposite vectors occur exactly \(m\) places apart. Write \(\lambda_r>0\) for the corresponding multipliers, repeated with period \(m\). Let \(U\) be the \(m\times n\) matrix of the first half of the list, with a \(+1\) at each source and a \(-1\) at each target. Set \(\Lambda=\operatorname{diag}(\lambda_0,\ldots,\lambda_{m-1})\). Thus
\displaymathblock{SATURATION-10}{6}{
Lp=U^\top\Lambda U p.
}

Define \(q_r\), with indices modulo \(2m\), by
\displaymathblock{SATURATION-11}{7}{
q_{r+1}-q_r=\lambda_r u_r,\qquad q_{r+m}=-q_r.
}
The opposite sides ensure closure and central symmetry after an appropriate translation. They make a strictly convex polygon. For example, project the chain after any side onto the left normal of that side. The increments after the given side are positive, then zero at the opposite side, then negative until closure, so every other vertex is strictly to the left.

Since each vector \(p_i-p_j\) strictly exposes \(p_i\), all directed sides with source \(i\) occur in a single cyclic run, and these runs are in the boundary order of the sites. This follows by rotating the exposing normal on the convex hull. Every source occurs by \equationlink{SATURATION}{1}{SATURATION-1} and \sectionlink{SATURATION}{1}{sec-SATURATION-1}. Let \(t_i\) index the first side in run \(i\), so its sides start at vertices \(t_i,\ldots,t_{i+1}-1\) cyclically. Put
\displaymathblock{SATURATION-12}{}{
S=\{t_i\},\qquad S'=S+m\pmod{2m}.
}
The first set records source changes, the second target changes. Every transition changes at least one of the two labels. Hence \(S\cup S'\) is the full vertex set and \(|S\cap S'|=2(n-m)\).

For a real height list \(H\) on the polygon, write \(H_S=(H_{t_i})_i\) and \(H_{S'}=(H_{t_i+m})_i\), with these exact site labels. A height list satisfying \(H_{r+m}=-H_r\) is called antiperiodic. Such lists are in linear bijection with arbitrary vectors \(g\in\mathbb R^m\) by setting \(g_r=H_{r+1}-H_r\) on the first half. The initial height is \(-\tfrac12\sum_r g_r\). For antiperiodic lists, summing differences over each source run gives
\displaymathblock{SATURATION-13}{8}{
U^\top g=D H_S.
}
Indeed the second half uses the opposite differences and reverses the orientations.

Define the following symmetric form on \textbf{all} height lists:
\displaymathblock{SATURATION-14}{9}{
H^\top B H=
\frac12\sum_{r=0}^{2m-1}\frac{(H_{r+1}-H_r)^2}{\lambda_r}
-\frac12\left(H_S^\top G H_S+H_{S'}^\top G H_{S'}\right).
}
It kills constants, and its matrix is invariant under the half turn. For distinct nonneighbors the entries are nonnegative, and strictly positive whenever both vertices are in \(S\) or both in \(S'\), by \sectionlink{SATURATION}{3}{sec-SATURATION-3}. On antiperiodic lists \equationlink{SATURATION}{8}{SATURATION-13} turns \equationlink{SATURATION}{9}{SATURATION-14} into
\displaymathblock{SATURATION-15}{10}{
g^\top T g,\qquad T=\Lambda^{-1}-U L^+ U^\top.
}
The coordinate heights of \(q\) are antiperiodic and correspond to the two columns of \(\Lambda U p\). These columns are killed by \(T\) since \equationlink{SATURATION}{6}{SATURATION-10} gives \(UL^+U^\top\Lambda Up=UL^+Lp=Up\). Thus both coordinate heights pair to zero against every antiperiodic list. They also pair to zero against every periodic list by half-turn symmetry. Hence \(B\) kills both coordinates on the full space.

We now check the strict crossing hypothesis of \sectionlink{SATURATION}{4}{sec-SATURATION-4}. Suppose there were a diagonal with no such crossing. Every vertex strictly on either side of it belongs to \(S\) or \(S'\). A vertex on one open arc cannot share either membership with any vertex on the other open arc. Both open arcs are nonempty. Thus one consists only of vertices in \(S\setminus S'\), the other only of vertices in \(S'\setminus S\), and every shared vertex is an endpoint of the diagonal.

\begin{itemize}
\item If \(m\le n-2\), there are at least four shared vertices, impossible.
\item If \(m=n-1\), the only shared vertices are the endpoints. They are antipodal by invariance of \(S\cap S'\). On one open semicircle there are no source changes, so all \(m\) consecutive sides from one shared vertex to its antipode have one source. These \(m\) sides represent every positive undirected pair once. This would be a full star. At its center, the unit vectors to the leaves have pairwise angular separations at most \(\pi/3\), and so lie on a single arc of length at most \(\pi/3\) (unwrap about any one of them). At an extreme leaf, the other leaves contribute strictly same-sign nonzero tangential components to the left of \equationlink{SATURATION}{1}{SATURATION-1}, while the center contributes zero and the right side is radial. This is impossible.
\item If \(m=n\), membership is a partition. The two monochromatic open arcs have opposite colors. Whichever colors are assigned to their endpoints, each color then occupies a single cyclic block. There would be \(n\) consecutive vertices without a source change, giving \(n+1\) consecutive sides with one source, whereas a site has at most \(n-1\) partners.
\end{itemize}

Consequently \(B\succeq0\) with kernel exactly the affine heights, whose antiperiodic subspace has dimension two. Equations \equationlink{SATURATION}{9}{SATURATION-14}--\equationlink{SATURATION}{10}{SATURATION-15} imply \(T\succeq0\) with nullity two. For \(W=\Lambda^{1/2}U(L^+)^{1/2}\), this says \(I-WW^\top\succeq0\) with nullity two. By singular values, \(I-W^\top W\succeq0\) with the same nullity, lying in \(\mathbf1^\perp\). Congruence with \(L^{1/2}\) on this subspace shows that
\displaymathblock{SATURATION-16}{11}{
P_*=L-U^\top\Lambda U\succeq0,\qquad \ker P_*=\operatorname{span}\{\mathbf1,p^x,p^y\}.
}
The last identification uses \equationlink{SATURATION}{6}{SATURATION-10} and noncollinearity. This proves Theorem~\ref{th:stress}.

\subsection{Two tree motions and the contradiction}\label{sec-SATURATION-6}

Return to the local maximum. Suppose the contact graph is a tree, or some multiplier vanishes. In the latter case the zero edge belongs to the unique cycle by bridge positivity. Delete \textbf{one} zero edge if necessary, leaving a spanning tree containing all positive pairs.

Write \(b_{ij}=1-\lambda_{ij}\) for every pair, including noncontacts. By unit lengths on the multiplier support, \equationlink{SATURATION}{1}{SATURATION-1} in conjugate complex coordinates gives
\displaymathblock{SATURATION-17}{12}{
\sum_{j\ne i}\frac{b_{ij}}{p_i-p_j}=0.
}
For every complex velocity \(v\) preserving the tree lengths to first order we have
\displaymathblock{SATURATION-18}{13}{
H(v)=-\Re\sum_{i<j} b_{ij}
\left(\frac{v_i-v_j}{p_i-p_j}\right)^2\le0.
}
Indeed choose \(v\) or \(-v\) so the deleted edge, if present, has nonpositive first derivative. In the smooth coordinates from \sectionlink{SATURATION}{1}{sec-SATURATION-1} keep the tree lengths fixed, and if needed vary the deleted log length linearly with that derivative, keeping it fixed when the derivative is zero. Vary the remaining coordinates with the prescribed derivatives. This produces a feasible path for small nonnegative time with all positive-multiplier constraints fixed. The Lagrangian \(\sum_{i<j} b_{ij}\log|p_i-p_j|\) agrees with \(F\) along it and has zero gradient. Its ordinary second derivative on this velocity therefore gives \equationlink{SATURATION}{13}{SATURATION-18}, unchanged by the sign choice.

We apply \href{https://itsdavis.com/solved-conjectures/results/erdos-1045-even/trace/}{Davis's two motions}, prescribing edge differences along the tree by
\displaymathblock{SATURATION-19}{}{
v_i^1-v_j^1=\mathrm i(p_i-p_j)\Re(p_i+p_j),\qquad
v_i^2-v_j^2=\mathrm i(p_i-p_j)\Im(p_i+p_j).
}
They exist by integration along the tree and have zero first length derivatives. Choose additive constants so
\displaymathblock{SATURATION-20}{}{
(v^1+\mathrm i v^2)/\mathrm i=p^2,\qquad
Q=(v^1-\mathrm i v^2)/\mathrm i,\qquad \Re Q_i=y_i=|p_i|^2.
}
Indeed the first list has differences \(p_i^2-p_j^2\) on tree edges, and the real parts of \((p_i-p_j)\overline{(p_i+p_j)}\) are \(y_i-y_j\). The two complex constants can be chosen independently in these transformed lists.

Let \(s_i=\sum_{j\ne i}\lambda_{ij}\). Factoring the sum of two squares and using \equationlink{SATURATION}{12}{SATURATION-17} gives
\displaymathblock{SATURATION-21}{14}{
\begin{aligned}
0&\ge H(v^1)+H(v^2)\\
&=\Re\sum_{i<j} b_{ij}(p_i+p_j)\frac{Q_i-Q_j}{p_i-p_j}\\
&=\sum_i(s_i-(n-1))y_i=y^\top P_*y.
\end{aligned}
}
For the penultimate equality the coefficient at \(Q_i\) is \(\sum_{j\ne i} b_{ij}(2p_i/(p_i-p_j)-1)=s_i-(n-1)\). For the last equality use \(P_* y\) at \(i\), replacing \(y_i-y_j\) by \(2p_i\cdot(p_i-p_j)-|p_i-p_j|^2\) and applying \equationlink{SATURATION}{1}{SATURATION-1}.

By \equationlink{SATURATION}{11}{SATURATION-16}, equality must hold. Thus \(y_i=a+b\cdot p_i\), putting all sites on a circle, and \(s_i=n-1\) for every \(i\). Each site has at most two unit partners by circle intersection. A connected tree must then be a path. Its first edge has multiplier \(n-1\), forcing the second edge to have zero multiplier, contrary to bridge positivity. In the cyclic case the graph is a single odd cycle, so the successive equations for \(s_i\) force every multiplier to be \((n-1)/2\), likewise impossible under the assumption. This proves Theorem~\ref{th:contacts}. \(\square\)

The number of leaves therefore has parity opposite to that of \(n\).
It remains to determine the length of the odd cycle, the positions of
the leaves and the geometry of the graph so obtained.

\subsection*{A second proof and a sharp example}\label{sec-SATURATION-8}

To prove the sign in \sectionlink{SATURATION}{3}{sec-SATURATION-3} by a deformation, keep the backward order and normalized endpoints fixed. Replace \(K_{ab}\) off the diagonal by \(K_{ab}^{\,t}\) for \(0\le t\le1\), and call the interior potential \(f(t)\). This is analytic in \(t\) by the positive definite Dirichlet matrix. At zero all interior entries are \(1/2\). Differentiating the equations and taking the difference between two consecutive interior rows \(j,j+1\) gives
\displaymathblock{SATURATION-22}{}{
n(f'_j(0)-f'_{j+1}(0))
=\frac12\log\frac{K_{j0}K_{j+1,n-1}}{K_{j+1,0}K_{j,n-1}}>0 .
}
Thus the order is strict at small positive \(t\). A first loss of strictness at some positive \(t\) would give two equal consecutive interior entries. They remain strictly between the endpoints by the maximum principle. At their common value \(v\), harmonicity says that each row's positive weighted sum of \(f_a-v\) over earlier sites equals the negative of its sum over later ones. In passing from the later row to the earlier, every ratio of weights on the left is strictly larger than every ratio on the right by \equationlink{SATURATION}{4}{SATURATION-7} raised to power \(t\). Both sums have nonzero magnitude since the endpoints are fixed. Equality of the sums cannot hold for both rows, a contradiction.

\textbf{The sharp case in \equationlink{SATURATION}{14}{SATURATION-21}.} In boundary order take \((3/4,-\sqrt7/4),(1,0),(0,0),(1/4,-\sqrt7/4)\). This is a stationary unit tree with multipliers 3 on both diagonals and 0 on the middle edge joining the second and third sites. It is cocircular. Equation \equationlink{SATURATION}{14}{SATURATION-21} vanishes, and the individual motions give \(-7/8,7/8\). Thus it would be incorrect to assume that the trace is strictly positive on every stationary tree. The local bridge argument handles this issue.

\subsection{The case of four points}\label{sec-SATURATION-7}
A convex quadrilateral with four diameters of length one has an
equilateral triangle as its cycle. Its fourth point is on the unit
arc joining two vertices and centered at the third. If its angular
position along the arc is \(0<t<\pi/3\), the two nonunit lengths
are \(2\sin(t/2)\) and \(2\sin((\pi/3-t)/2)\). Their product has a
unique maximum at \(t=\pi/6\). Doubling yields \(M_4=2^{12}(7-4\sqrt3)\).

\section{The perimeter inequality and the odd case}\label{sec:BRIDGE}
The odd and even cases have a common starting point. We estimate the
gain in log product over the regular polygon in terms of the gain in
perimeter. For odd \(n\) the latter is nonpositive. For even \(n\)
we shall need two of the positive terms discarded in this estimate.
In this section the unit of length is chosen so that the comparison
polygon has circumradius one.
Let \(z_0,\ldots,z_{n-1}\), \(n\ge4\), be the vertices of a strictly convex polygon in positive cyclic order. Suppose its diameter is at most \(2\sin(m\pi/n)\), where \(m=\lfloor n/2\rfloor\). Put \(a=\pi/n,\ S_j=\sin(ja),\ C_j=\cos(ja)\), \(w_i=\exp(2\mathrm i ia)\), and
\displaymathblock{BRIDGE-1}{}{
\ell=\frac{\operatorname{perimeter}(z)}{2n S_1},\qquad
\mu=\log\frac{\prod_{i\ne j}|z_i-z_j|}{n^n}.
}
Define the weights by
\displaymathblock{BRIDGE-2}{}{
r=\lfloor n/4\rfloor,\quad
\omega_j=1+c_j S_j^2 \ (1\le j\le r),\qquad
\omega_j=0\ (j>r),\quad \bar\omega=\frac2n\sum_{j=1}^r\omega_j .
}
Normally \(c_j=3/2\). Use the following exceptions, each on its indicated range.

\begin{itemize}
\item At \(n\equiv3\bmod4,\ n<128\) use \(3/2+13/(2n)\), and at \(n\equiv3\bmod4,\ n\ge128\) use 1.51.
\item At \(4\mid n,\ 44\le n<128\) use 1.43, and at \(4\mid n,\ 24\le n\le40\) use 1.31.
\item At \(4\mid n,\ n\ge128\) take \(c_r=0\) in the last prefix layer only.
\item For the remaining multiples of four the coefficients are
\[
\begin{array}{c@{\qquad}rrrrr}
 n&c_1&c_2&c_3&c_4&c_5\\ \hline
 4 & .50\\
 8 &1.58&.21\\
12 &1.41&1.67&.17\\
16 &1.28&1.89&1.82&0\\
20 &1.12&1.83&2&1.75&0
\end{array}
\]
\end{itemize}

\begin{theorem}[Perimeter inequality]\label{th:perim}For both parities,
\displaymathblock{BRIDGE-3}{1}{
\mu\le n^2\bar\omega(\ell-1),
}
with equality precisely at the reference regular polygon up to isometry. In particular every improvement on a regular polygon must have larger perimeter.

For even \(n\ge128\), rotate to make \(\rho=\langle z_i/w_i\rangle\) real nonnegative and write \(D=n^2(1-\rho),\ U=\sum_i\Phi(|z_{i+1}-z_i|/(2S_1))\), where \(\Phi(t)=t-1-\log t\). Then
\displaymathblock{BRIDGE-4}{2}{
\bar\omega<.64,\qquad
\mu\le n^2\bar\omega(\ell-1)-.66U-.052(D-D^2/(2n^2)).
}\end{theorem}
The two deficit terms in \equationlink{BRIDGE}{2}{BRIDGE-4} give the starting estimates for \chapterref{CONE} at every even order from 128. The additional input for \equationlink{BRIDGE}{2}{BRIDGE-4} is an orthogonal projection using the two first harmonics.

\minorhead{sec-BRIDGE-1}{Consequences}

A global maximum at positive product exists by compactness after fixing one site. It is a strictly convex polygon by \sectionlink{SATURATION}{1}{sec-SATURATION-1}, or simply by translating one unattached vertex and applying the maximum modulus principle. At odd \(n\) the regular polygon has perimeter as large as possible. In fact the difference polygon has at most \(2n\) sides, lies in the disk of radius \(2 S_m\) about the origin, and has twice the original perimeter. Its perimeter is at most \(8 n S_m\sin(a/2)\), by moving vertices onto the boundary of the disk and applying Jensen to the inscribed polygon. One justification for the move is that the perimeter of a hull is convex in each site separately by the integral-of-widths formula. Replacing a site by a boundary point thus need never decrease the perimeter. The side count of the difference polygon follows by taking the union of the sets of outer normals of the two summands, and perimeter is additive by the same widths formula. Hence \(\ell\le S_m/\cos(a/2)\), which equals one at odd \(n\). It follows that at diameter two the odd answer is
\displaymathblock{BRIDGE-5}{}{
M_n=n^n\sec^{\,n(n-1)}(\pi/(2n)),
}
with the stated equality case. This includes \(n=3\) directly by the three diameter bounds. The product at \(w\) is \(n^n\) by differentiating \(x^n-1\).

For even \(n\) the perimeter argument gives \(\ell\le\sec(a/2)\). At \(n\ge128\), \(n^2(\ell-1)<1.235\). At a global maximum \sectionlink{CONE}{8}{sec-CONE-8} gives \(\mu>.224\) from an explicit feasible construction. Thus \equationlink{BRIDGE}{2}{BRIDGE-4} gives \(U<.87\) and first \(D<22\), then \(D<11\). This is exactly the input needed from \sectionlink{CONE}{7}{sec-CONE-7}.

The odd conclusion is already known, including \href{https://aixiv.online/abs/2612.04400}{Zhou} and \href{https://github.com/Puniru01/erdos-1045-note/tree/52b7221ac5943e292fd88cf5100aac5f829e3bb0}{Puniru}. We use Puniru's paired projection idea. The difference in \equationlink{BRIDGE}{1}{BRIDGE-3} is that we allow a term at the longest chord layer to control the vertex Fourier coefficients and transfer only the short chord layers. This gives a common proof independent of external computer-assisted estimates.

\subsection{Layer variables and transfer}\label{sec-BRIDGE-2}

Use normalized means over \(i\), cyclic indices, and \(1\le j\le m\). Rotate as in the theorem in either parity. Put
\displaymathblock{BRIDGE-6}{}{
u_i^j=\frac{z_{i+j}-z_i}{w_{i+j}-w_i},\qquad
Y_j=\frac{n^2}2\langle |u_i^j|-1\rangle,\quad
T_j=\frac{n^2}2\langle\Phi(|u_i^j|)\rangle,\quad
P_j=\frac{n^2}2\langle(|u_i^j|-1)^2\rangle.
}
The layer weights \(t_j\) are \(2/n\), except \(t_m=1/n\) for even \(n\). Then
\(\mu=2\sum_j t_j(Y_j-T_j)\), \(Y_1=n^2(\ell-1)/2\), and \(\langle u_i^j\rangle=\rho\) for every \(j\). In particular \(0\le\rho\le1\).

For \(h+l=k\le r\) use
\displaymathblock{BRIDGE-7}{3}{
Y_k\le \frac{S_h}{S_k}(C_l Y_h+M_l T_h)
+\frac{S_l}{S_k}(C_h Y_l+M_h T_l),
}
where \(M_l=S_l b( l/n)\). Here \(b(x)>0\) is the smallest number satisfying
\displaymathblock{BRIDGE-8}{}{
b\ge\tan(\pi x),\qquad b\log(1+\cot(\pi x)/b)\ge\pi/2-\pi x .
}
Such a number exists for \(0<x\le1/4\), since the left side increases in \(b\) to \(\cot(\pi x)>\pi/2-\pi x\). An upper bound at \(x\) works at every smaller positive argument. Indeed the derivative in \(v\) of \(b\log(1+\cot v/b)+v\) is nonpositive when \(b\ge\tan v\).

Here are details of \equationlink{BRIDGE}{3}{BRIDGE-7}. In the two decompositions of a \(k\)-chord project onto that chord's unit direction. On summing and averaging, an \(h\)-chord is projected onto the average of the two unit \(k\)-chord directions beginning there and \(l\) steps earlier. The norm of this average is \(\cos v\), where \(v\) is half their positive turn and \(0<v<\pi/2,\ \langle v\rangle=la\). To see this, lift the edge angles to increasing real values turning once and lift the \(k\)-chord angle from each initial edge by a turn in \((0,\pi)\). Successive \(k\)-chords cross and give a positive turn less than \(\pi\) modulo \(2\pi\). Their lifted difference lies between \(-\pi\) and \(2\pi\), so the same holds without reduction. The lifts thus increase with total turn \(2\pi\). For any shift \(l\) strictly below \(k\) the two chords also cross, giving the same conclusion. Now apply
\displaymathblock{BRIDGE-9}{}{
s(\cos v-C_l)+S_l(v-la)\le M_l\Phi(s) \quad(s>0).
}
Minimizing the difference in \(s\) reduces it to \(M_l\log(1+(C_l-\cos v)/M_l)-S_l(v-la)\ge0\). This expression and its derivative vanish at \(la\). The second derivative has the sign of \((M_l+C_l)\cos v-1\), nonnegative up to \(la\) by the first price condition, and changing at most once thereafter. At \(\pi/2\) use the second condition. The other decomposition term follows by exchanging \(h\) and \(l\). The constant terms cancel by the addition formula for \(S_k\).

Give each ordered split of \(k\) weight \(S_hS_l/Z_k\), where
\displaymathblock{BRIDGE-10}{}{
Z_k=\sum_{h=1}^{k-1}S_h S_{k-h}=(S_k\cot a-k C_k)/2.
}
In decreasing order from \(r\) calculate
\displaymathblock{BRIDGE-11}{}{
U_j=\sum_{k>j}b_k S_{k-j} C_{k-j},\quad R_j=\omega_j+S_j^2U_j,\quad
b_j=\frac{2R_j}{S_j Z_j}\ (j\ge2),\quad
P'_j=S_j^2\sum_{k>j} b_k S_{k-j}^2 b((k-j)/n) .
}
The subscripted \(b_k\) is distinct from the price function \(b\). Sums stop at \(r\). Substituting \equationlink{BRIDGE}{3}{BRIDGE-7} gives
\displaymathblock{BRIDGE-12}{4}{
\sum_{j\le r}\omega_jY_j\le \left(\sum_{j\le r}\omega_j\right)Y_1+
\sum_{j\le r}P'_j T_j.
}
In fact the two split contributions to the new coefficient at \(j\) give exactly \(S_j^2 b_k S_{k-j} C_{k-j}\). The sum of the coefficients on the \(Y\) variables is conserved.

By integrating \(\Phi(s)/(s-1)^2=\int_0^1 v/(1+v(s-1))\,dv\) and using Jensen, \(\Phi(s)\ge3(s-1)^2/(2(1+2s))\). Since \(|u_i^j|\le1/S_j\), the loss term \((\omega_j-1)P_j\) on the prefix is bounded by \(2c_j S_j(2+S_j) T_j/3\). Write
\displaymathblock{BRIDGE-13}{}{
\eta_j=P'_j+c_j S_j(2+S_j)/3\quad(j\le r),\qquad \eta_j=0\quad(j>r).
}
We will show \(\eta_j<1\) throughout and \(\eta_1<.67\) at even \(n\ge128\).

\subsection{Using the diameter constraint in frequency space}\label{sec-BRIDGE-3}

Use vertex coefficients \(\widehat z_l=\langle z_i w_i^{-l}\rangle\), and put
\displaymathblock{BRIDGE-14}{}{
w'_1=D^2/(2n^2),\qquad w'_l=(n^2/2)|\widehat z_l|^2\quad(2\le l<n),
\qquad Q_{jl}=S_{jl}^2/S_j^2 .
}
The translation coefficient drops out. Parseval on the list \(u_i^j-1\) gives
\displaymathblock{BRIDGE-15}{5}{
2Y_j=-P_j-D+\sum_{l=1}^{n-1}Q_{jl}w'_l,\qquad
\sum_l Q_{ml}w'_l\le D .
}
For the second use \(|u_i^m|\le1\), bounding the mean square of \(u_i^m-1\) by \(2(1-\rho)\). For the first, expand the mean square and use \(\langle\Re u_i^j\rangle=\rho\).

Define
\displaymathblock{BRIDGE-16}{}{
H_l=\sum_j t_j(1-\omega_j)Q_{jl}.
}
Substituting \equationlink{BRIDGE}{4}{BRIDGE-12} for the part \(2\omega_jY_j\) and using \equationlink{BRIDGE}{5}{BRIDGE-15} on the rest gives
\displaymathblock{BRIDGE-17}{6}{
\mu\le2\bar\omega Y_1-H_1 D+\sum_l H_l w'_l
-2\sum_j t_j(1-\eta_j)T_j.
}
Indeed \(H_1=1-1/n-\bar\omega\), and the terms \(-P_j\) beyond \(r\) can be dropped. The required spectral conditions are
\displaymathblock{BRIDGE-18}{7}{
H_1>0,\qquad H_l<H_1 Q_{ml}\quad(2\le l\le m).
}
By reflection of the frequency \(l\) to \(n-l\) and \equationlink{BRIDGE}{5}{BRIDGE-15}, \equationlink{BRIDGE}{6}{BRIDGE-17} proves \equationlink{BRIDGE}{1}{BRIDGE-3}. At equality every entropy \(T_j\) vanishes, so all distances equal those of \(w\), giving congruence.

For \equationlink{BRIDGE}{2}{BRIDGE-4} we also use the following stronger conditions at even \(n\ge128\):
\displaymathblock{BRIDGE-19}{}{
\bar\omega<.64,\quad H_1>.28,\quad H_l<H_1-.28\quad(3\le l\le m,\ l\ \text{odd}).
}
The remaining exceptional frequency \(n-1\) has \(H_{n-1}=H_1\). It cannot consume the full allowance from the diameter constraint. Specifically,
\displaymathblock{BRIDGE-20}{8}{
w'_{n-1}\le .81(D-w'_1).
}
Here is a direct proof. Write \(z_i=x_i+\mathrm i y_i,\ w_i=u_i+\mathrm i v_i\). Project \(d_i=(z_i-z_{i+m})/2\) onto frequencies \(1,-1\), obtaining \(g_i=A w_i+B\overline w_i\) with \(A=\rho,\ B=\widehat z_{n-1}\). Put \(\alpha=|A|,\ \beta=|B|,\ s^2=1-\alpha^2\). We have \(\alpha\ge\beta\). Indeed
\displaymathblock{BRIDGE-21}{}{
\det\left(\frac1n\sum_i(x_i,y_i,1)^\top(u_i,v_i,1)\right)
=(\alpha^2-\beta^2)/4>0 .
}
The identity follows by expanding the upper two by two block since the last row is \((0,0,1)\). For the sign use Cauchy--Binet. Each term is the product of the signed doubled areas on the same ordered triple of vertices on two counterclockwise convex polygons, divided by \(n^3\).

Put \(e=d-g\) and \(v=s^2-\beta^2\), so that \(\|e\|_2^2\le v\) by \(|d_i|\le1\). With normalized means choose a unit complex \(q\) giving \(\langle t|g|^2\rangle=\alpha\beta\), \(t_i=\Re(qw_i^2)\). One may take \(q=A\overline B/(\alpha\beta)\) if the product is positive. In \(\langle(1+t)|d|^2\rangle\le1\), drop the nonnegative term in \(|e|^2\) and use orthogonality of \(g\) and \(e\). Only the frequencies \(3,-3\) of \(tg\) can pair with \(e\). Their combined squared norm is \((\alpha^2+\beta^2)/4\le1/4\). Cauchy--Schwarz therefore gives
\displaymathblock{BRIDGE-22}{}{
\alpha\beta\le v+\sqrt v .
}
If \(\beta>.9s\), then \(\alpha\ge\beta\) implies \(\alpha>2/3,\ s<.75\). This gives \(\alpha\beta>.60s\), whereas \(v+\sqrt v<(.19\cdot.75+.436)s<.58s\), a contradiction. Since \(w'_{n-1}=n^2\beta^2/2,\ D-w'_1=n^2s^2/2\), this proves \equationlink{BRIDGE}{8}{BRIDGE-20}.

Now \(Q_{ml}\) is one for odd \(l\) and zero for even \(l\). By \equationlink{BRIDGE}{5}{BRIDGE-15} and the strengthened gaps,
\displaymathblock{BRIDGE-23}{}{
-H_1D+\sum_l H_lw'_l\le-.28(D-w'_1-w'_{n-1})
\le-.0532(D-w'_1).
}
Keep the entropy at the first layer in \equationlink{BRIDGE}{6}{BRIDGE-17} to obtain \equationlink{BRIDGE}{2}{BRIDGE-4}.

\subsection{Exact checks below 128 and uniform Fourier bounds}\label{sec-BRIDGE-4}

The finite calculation for \(4\le n<128\) is \code{finite()} of \filelink{bridge_integer.py}{\code{bridge\_integer.py}}. Compute \(Z_j,U_j,P'_j,H_l\) by their defining sums, with \(\sin^2(jla)\) obtained by reducing \(jl\bmod n\) and reflecting. For \(H_l\) the summand before the weight \(t_j\) is \(-c_j S_{jl}^2\) throughout the prefix and \(Q_{jl}\) thereafter. The minimum lower bound on \(H_1\) is .125, the minimum gap in \equationlink{BRIDGE}{7}{BRIDGE-18} exceeds .0063, and every \(\eta_j<.992\). All price evaluations, here and in \sectionlink{BRIDGE}{5}{sec-BRIDGE-6}, use the rational upper bounds described at the end.

For \(n\ge128\), put \(t=1/n,\ u=(2r+1)t=1/2+et\), where \(e=1,1/2,0,-1/2\) for residues \(0,1,2,3\bmod4\), respectively. Put \(c=1.51\) at residue 3, \(1.5\) otherwise. Extend the even grid function \(f(j/n)=(1-\omega_j)/S_j^2\) to zero by \(-c\), so that \(H_l=(\widehat f_0-\Re\widehat f_l)/2\). By convexity of the cosecant square, the tail sum with weights \(1/n\) is bounded by its integral over the cells centered at its grid points, from \(u/2\) to \(1-u/2\). Therefore
\displaymathblock{BRIDGE-24}{}{
\widehat f_0\le -c(u-2t{\bf1}_{e=1})+\frac2\pi\cot(\pi u/2)<-.099 .
}
For the last comparison use the minimum of each linear argument over \(0\le t\le1/128\), separately at each \(e\). The cyclic total variation is at most \(2(c+2)+2\le9.02\), since the tail ranges from one to at most two, and replacing a last prefix value by zero is intermediate in the jump. By differencing,
\displaymathblock{BRIDGE-25}{}{
|\widehat f_l|\le 9.02/(2nS_l)\le 9.02/(4l)\qquad(1\le l\le m).
}
This proves \(H_l<0\) for \(l\ge24\) through \(m\).

For \(1\le l\le23\), put \(D_h=t\sin(\pi h u)/\sin(\pi h t)\). Then
\displaymathblock{BRIDGE-26}{}{
H_l=l(1-u)-2\sum_{h=1}^{l-1}(l-h)D_h-\frac c2(u-D_l)
+2ct{\bf1}_{e=1}\sin^2(\pi l/4).
}
Indeed \(Q_{jl}\) is the squared modulus of a sum of \(l\) consecutive powers of \(w_j\), with full-grid mean \(l\). Subtract its contribution on the prefix including zero, then add back the prefix term \(-c S_{jl}^2\) and the endpoint correction.

Write \(D_h=\sin(\pi h/2)/(\pi h)+et\cos(\pi h/2)+\delta_h\). We claim
\displaymathblock{BRIDGE-27}{}{
|\delta_k|,\quad \left|\sum_{h=1}^k\delta_h\right|\le1.12 k t^2,\qquad k\le23.
}
For \(z=\pi ht<.565\) one has the increasing, nonnegative differences
\displaymathblock{BRIDGE-28}{}{
1/z-\cot z\le\frac z{3(1-z^2/6)},\qquad
\csc z-1/z\le\frac z{6(1-z^2/6)} .
}
For the first use \(\sin z-z\cos z=\int_0^z v\sin v\,dv\) and \(\sin z\le z\) for monotonicity. For the second use \(\sin z\ge z(1-z^2/6)\) and \(\sin^2 z\ge z^2\cos z\) by the same lower bound and \(\cos z\le1-z^2/2+z^4/24\). At \(e=1\) the error is the first difference times \(-t\sin(\pi h/2)\), and at \(e=0\) the second times \(t\sin(\pi h/2)\). At \(e=\pm1/2\) use the second difference at \(z/2\) times \((t/2)\sin(\pi h/2)\), plus \(et(\sec(z/2)-1)\cos(\pi h/2)\). This last amplitude is increasing and at most \(tz^2/(16(1-z^2/8))<.12 ht^2\). On each parity the signs alternate and the sum is bounded by the last amplitude. This proves the claim, with room at \(e=\pm1/2\) since the first amplitude there is at most \(.14 ht^2\).

Consequently, with \(A=-e(2+c)+2c{\bf1}_{e=1}\),
\displaymathblock{BRIDGE-29}{}{
\begin{aligned}
J_l&=l/2-c/4-\frac2\pi\sum_{h=1}^{l-1}(l-h)\frac{\sin(\pi h/2)}h
+\frac{c}{2\pi l}\sin(\pi l/2),\\
|H_l-J_l-At\sin^2(\pi l/4)|&\le 1.12\,l^2 t^2 .
\end{aligned}
}
Use \(l+2\sum_{h<l}(l-h)\cos(\pi h/2)=2\sin^2(\pi l/4)\) by a geometric sum, and sum the error bounds on partial sums through \(l-1\), counting the last \(\delta_l\) with factor \(c/2\). In \code{support()} of \filelink{bridge_integer.py}{\code{bridge\_integer.py}} take the extrema of the affine term at \(t=0,1/128\) and add the worst quadratic error. This gives \(H_1>.35,\ 1-t-H_1<.64,\ H_l<0\) at even \(l\) and \(H_l<.06\) at odd \(l\ge3\) in this range. For the latter, \(Q_{ml}\ge\cos^2(23\pi/256)>.91\) in either parity. This proves \equationlink{BRIDGE}{7}{BRIDGE-18} and all required margins.

\subsection{A polynomial comparison for the transfer}\label{sec-BRIDGE-5}

It remains to prove the price bound for all \(n\ge128\) simultaneously. Write \(t=1/n,\ x=j/n,\ p=1/j^2,\ y=4x\), and \(s(z)=\sin z/z\) with its continuous extension at zero. For \(j\ge2\) the sine kernel gives the recurrence
\displaymathblock{BRIDGE-30}{9}{
U_{j-1}-2\cos(2a)U_j+U_{j+1}=S_1 C_1 b_j,\qquad U_r=U_{r+1}=0.
}
Use the polynomial
\displaymathblock{BRIDGE-31}{}{
H(y)=10^{-6}(56910-50711y+16451y^2-43367y^3+24822y^4-63410y^5+59331y^6).
}
This univariate \(H\) is separate from the Fourier values \(H_l\). We prove \(U_j\le H(4x)/x^3\) and
\displaymathblock{BRIDGE-32}{10}{
b_j\le\frac{t\,B(x)}{x^5(1-p)},\qquad
B(x)=.0046+\max\{.2132-.365x+.425x^2,\ .166,\ .76x+.012\}.
}

Let \(M(x)=1+\pi^2 x^2/15\), \(J(x)=1/(\pi s(\pi x))^2+1.51x^2\). The basic denominator estimate is
\displaymathblock{BRIDGE-33}{}{
\pi t\cot(\pi t)-\pi x\cot(\pi x)
\ge(\pi x)^2(1-p) M(x)/3.
}
To see this, \(f(z)=1-z\cot z\) is increasing from zero by \(\sin z\cos z\le z\). Since \((zf)'=z^2+f^2\),
\displaymathblock{BRIDGE-34}{}{
f(z)=z^2/3+\int_0^1 f(uz)^2\,du .
}
For \(z\ge v\ge0\) up to \(\pi/4\) this gives \(f(z)-f(v)\ge(z^2-v^2)/3\). Apply it again to the difference of squares in the integral using also \(f(z)\ge z^2/3\). This adds \((z^4-v^4)/45\), which gives the asserted estimate. Consequently putting \(\widetilde U_j=H(4x)/x^3\) in the formula for \(b_j\) gives
\displaymathblock{BRIDGE-35}{}{
\widetilde b_j\le\frac{t}{x^5(1-p)}
\frac{12(H(y)+xJ(x))}{\pi M(x)}.
}
The fraction on the right is at most \(B(x)\), as checked below.

For the supersolution to \equationlink{BRIDGE}{9}{BRIDGE-30}, define \(A_p H\) on the monomial \(y^d\) by multiplying it by
\displaymathblock{BRIDGE-36}{}{
\frac{(1-\sqrt p)^{d-3}+(1+\sqrt p)^{d-3}-2}{p},
}
equal at zero to \((d-3)(d-4)\). The left side of \equationlink{BRIDGE}{9}{BRIDGE-30} at \(\widetilde U\), multiplied by \(x^5/t^2\), is
\displaymathblock{BRIDGE-37}{}{
A_p H+4\pi^2 x^2 s(\pi t)^2 H .
}
It suffices, since \(S_1 C_1\le\pi t\), to have
\displaymathblock{BRIDGE-38}{}{
(1-p)M(x)\left(A_p H+4\pi^2 x^2 s(\pi t)^2 H\right)\ge12(H+xJ).
}
The check at \(p=0\) uses \(s(\pi/128)\) in place of \(s(\pi t)\). Divide through by \(x\) after cancellation of the constant. With \(h_i\) the monomial coefficients of \(H\), the increment for positive \(p\) is controlled by
\displaymathblock{BRIDGE-39}{}{
\frac{(1-p)A_p H-A_0 H}{p}
=\frac{18-10p}{(1-p)^2}h_0+\frac{4h_1 y}{1-p}
-2h_5 y^5-6h_6 y^6>.30 .
}
Use \(p\le1/4,\ 0\le y\le1\). The other term costs at most \(4\pi^2 x^2 H<.144\).

For the terminal values let \(a_0=n\bmod4,\ y=1-a_0t,\ z=1+(4-a_0)t\). Then \(H(y)>0\) and \(H(y)z^3-H(z)y^3\ge0\), checked after cancelling \(t\). Thus \(\widetilde U_r>0\) and \(\widetilde U_r\ge\widetilde U_{r+1}\). Write \(d_j=\widetilde U_j-U_j\). The terminal data contribute
\displaymathblock{BRIDGE-40}{}{
d_r\,\frac{\sin(2a(r+1-j))}{\sin(2a)}
-d_{r+1}\,\frac{\sin(2a(r-j))}{\sin(2a)}\ge0
}
at \(1\le j\le r\), since the sines are increasing up to \(\pi/2\). Each source difference at \(k>j\) is multiplied by \(\sin(2a(k-j))/\sin(2a)\ge0\), as follows by solving \equationlink{BRIDGE}{9}{BRIDGE-30} or by direct substitution. Induct backwards, using the increase of \(b_k\) as a function of \(U_k\). This proves \equationlink{BRIDGE}{10}{BRIDGE-32}.

Here are the exact polynomial tests in \filelink{bridge_polynomial.py}{\code{bridge\_polynomial.py}}. Use \(L(z)=1-z^2/6+z^4/120-z^6/5040\le s(z)\) on \([0,\pi/4]\), and \(\pi_-,\pi_+\) the 24-place truncation of \(\pi\) and the next increment. Set \(S=\pi_-^2 L(\pi_+ x)^2\), \(M_-=1+\pi_-^2x^2/15\), and \(R=12[H S+x(1+1.51x^2 S)]\). Verify the following on \(0\le y\le1\), using \(x=y/4\).

\begin{itemize}
\item \(L(\pi_+x)>0,\ 0<H<.058\), and the four terminal inequalities above on \(0\le t\le1/128\) after cancelling \(t\).
\item \(\big[M_- S(A_0H+4\pi_-^2x^2 L(\pi_+/128)^2H)-R\big]/y>0\) on 32 equal parts.
\item \(\pi_- B M_- S-R>0\) using just the successive single branches of \(B\) on intervals with endpoints \(0,5/8,13/16,1\) in \(y\), each split in two.
\end{itemize}

In each case rescale the interval to \([0,1]\). For \(P(v)=\sum_{i=0}^d a_i v^i\), check positivity of the Bernstein coefficients \(\sum_{i\le k} a_i\binom{k}{i}/\binom{d}{i}\) for \(0\le k\le d\). This suffices by expanding in the nonnegative basis \(\binom dk v^k(1-v)^{d-k}\). The comparison with the original inequalities follows from \(J\le 1/S+1.51x^2\), \(M\ge M_-\) and the decrease of sinc on this interval.

\subsection{A uniform price estimate}\label{sec-BRIDGE-6}

Set \(g(v)=(v-1)^2/v^5\) for \(v\ge1\). Substitution of \equationlink{BRIDGE}{10}{BRIDGE-32} in the price formula gives
\displaymathblock{BRIDGE-41}{11}{
P'_j\le\pi^4 s(\pi x)^2
\frac1j\sum_{k=j+1}^r g(k/j)
\frac{B(k/n)}{1-k^{-2}} s(\pi(k-j)/n)^2 b((k-j)/n).
}
To obtain \(\eta_j\), add at most \(1.51 S_j(2+S_j)/3\).

For \(1\le j\le15\) enclose \(t=1/n\) in \([T,Z]\subset[0,1/128]\). In each term up to \(K=128\) use
\displaymathblock{BRIDGE-42}{}{
k/n\in[kT,\min(kZ,1/4)],\qquad
(k-j)/n\in[(k-j)T,\min((k-j)Z,1/4-jT)] .
}
Skip empty intervals. Use the lower endpoint for the decreasing branch of \(B\) and the sinc, and the upper for the increasing branch and the price. Keep the constant branch. In the outer factors use \(s(\pi jT)^2\) and \(S_j\le\sin(\pi jZ)\). Beyond \(K\) use \(B\le.2178,\ b(1/4)\) and sinc at most one, with
\displaymathblock{BRIDGE-43}{}{
\frac1j\sum_{K<k\le1/(4T)}\frac{g(k/j)}{1-k^{-2}}
\le \frac{j^2}{1-K^{-2}}\int_K^{1/(4T)} v^{-3}\,dv
= \frac{j^2(1-(4KT)^2)}{2(K^2-1)}.
}
Include this tail only if \(4(K+1)T\le1\), taking the upper limit to be infinite when \(T=0\).

For the stronger first-layer bound at even orders, use \(R_1=\sum_{j\le r}\omega_j=n\bar\omega/2\) by conservation in \equationlink{BRIDGE}{4}{BRIDGE-12}. Subtract \(.98t(R_1-\omega_1)\) from \(P'_1\) and restore at most \(.98(.32-T)\). The subtraction changes the price in the defining sum to \(b((k-1)t)-.98t\cot(\pi(k-1)t)\). Use its positive part before applying \equationlink{BRIDGE}{10}{BRIDGE-32}. Bound the subtracted quantity from below up through \(K\) by
\displaymathblock{BRIDGE-44}{}{
\frac{.98(1-z^2/2)}{\pi(k-1)},\qquad
z=\min(\pi(k-1) Z,\pi/4),
}
using \(\sin v\le v\) and \(\cos v\ge1-v^2/2\).

For \(j\ge16\), replace each term \(g(k/j)/j\) by an integral over the interval of radius \(w=1/(2j)\) about \(v=k/j\). With \(p=(w/v)^2=1/(4k^2)\) the average value of \(g\) is
\displaymathblock{BRIDGE-45}{}{
G=\frac{v^{-3}}{(1-p)^2}-2v^{-4}\frac{1+p/3}{(1-p)^3}
+v^{-5}\frac{1+p}{(1-p)^4}.
}
This is at least \((1-4p)g(v)\). In fact the difference times \(v^5(1-p)^4/p\) is
\displaymathblock{BRIDGE-46}{}{
(1-p)^2(6-9p+4p^2)(v-1)^2-\tfrac83(1-p)(v-1)+(1+5p)/3 .
}
As \(k\ge17\), the leading coefficient exceeds 5.9 and the discriminant is negative. Thus \(g(v)/(j(1-k^{-2}))\) is at most the integral times \(\beta=(289/288)^2\).

These intervals have disjoint interiors. At an integration point \(v'\) put \(u=1/v'\), so that \(g(v')\,dv'\) becomes \(u(1-u)^2\,du\) with endpoints reversed. The ratio \(v=k/j\) is within \(1/32\) of \(1/u\). Enclose \(x=j/n\) in \([X,Z]\subset[0,1/4]\), allow all \(0\le u\le1\), and bound \equationlink{BRIDGE}{11}{BRIDGE-41} as follows.

\begin{itemize}
\item For each of 192 equal subintervals \(u\in[A,C]\), set \(l=\max(1,1/C-1/32),\ h=1/A+1/32\), allowing \(+\infty\). If \(Xl>1/4\), this cell contributes zero. Else \(k/n\) lies between \(Xl\) and \(\min(1/4,Zh)\). Bound \(B\) by the endpoints as before.
\item The difference \((k-j)/n\) lies between \(X(l-1)\) and \(\min(1/4-X,Z(h-1))\). Use the first for its sinc and the second for the price. Multiply the resulting bounds by \(\int_A^C u(1-u)^2\,du\), using the primitive \(u^2/2-2u^3/3+u^4/4\).
\item Multiply the sum by \(\pi^4 s(\pi X)^2\beta\). In the additional cost use \(S_j\le\sin(\pi Z)\).
\end{itemize}

The script \filelink{bridge_slots.py}{\code{bridge\_slots.py}} starts with the full \(t\) or \(x\) interval in each calculation and bisects until the upper bound is below the target. It verifies the 15 small indices and the stronger first-layer bound in 238 intervals altogether, with \(\eta_1<.66655\) at even orders. The large indices use 95 intervals in \(x\), with maximum certified cost below .99994.

\minorhead{sec-BRIDGE-7}{Exact arithmetic and reproduction}

All three scripts require only the Python standard library. Integer bounds are rounded outwards at scale \(10^{24}\). For the sinc square use the decreasing upper polynomial \(1-z^2/6+z^4/120\) at a lower bound for the argument, then square. For other trigonometric factors \filelink{bridge_integer.py}{\code{bridge\_integer.py}} uses Machin's formula \(\pi=16\arctan(1/5)-4\arctan(1/239)\) and 48 alternating terms with the next term bounding the error. At scale \(W=10^{54}\), truncate \(z=k\pi/n\) for \(0\le k/n\le1/2\) using the lower bound for \(\pi\) at that scale. The angle error is \(<2/W\). Sum the Taylor series for sine and cosine through degrees 35 and 34, flooring the term recurrence at scale \(W\). Each signed term incurs at most one new unit of error, and previous errors are multiplied by at most \(1.571^2/(j(j-1))\) in even step \(j=2,4,\dots,34\). This bounds total rounding and angle errors by \(100/W\), while the first omitted terms are \(<10^{-30}\). An allowance of two units on either side at scale \(10^{24}\) suffices.

For the price at \(x\) round \(x\) up to \(q=\lceil2048x\rceil/2048\). Use bisection for a positive rational \(b\) of denominator \(10^7\), verifying both \(b\cos(\pi q)>\sin(\pi q)\) and
\displaymathblock{BRIDGE-47}{}{
(e^X-1)b\sin(\pi q)<\cos(\pi q),\qquad X=(\pi/2-\pi q)/b .
}
For the exponential use \((1-X/2^{48})^{-2^{48}}\) as an upper bound with \(0<X<16\), rounding up the reciprocal and its 48 successive squares at scale \(W\). These checks prove the price inequalities in \sectionlink{BRIDGE}{1}{sec-BRIDGE-2}. Floating point serves only to display results.

\section{The diameter walk and the Fourier variables}\label{sec:CORE}
The Fourier model, coordinates and sign kernel used below were introduced by Hu \cite{Hu}.

\subsection{Contacts, labels and cuts}\label{sec-CORE-1}

Use \(n=2m\), diameter two. For the sites \(z_i\) in boundary order at a positive maximum, \chapterref{SATURATION} gives exactly \(n\) diameters. Both orientations of each are exposed vertices of the difference polygon. Increasing the argument of \(z_i-z_j\) cycles through the source labels \(i\) in forward order, since the vector strictly exposes the source. The target labels \(j\) do the same, with the opposite exposing normal. Every label occurs. Therefore among the \(2n\) steps there is exactly one unit advance in one label at each step. In particular the forward difference from source to target changes by one at every step, and the antipodal orientations replace that difference by its complement to \(n\).

Take an orientation \(i,j\) with the smallest forward difference \(k\). Color the \(k\)-step arc from \(i\) through \(j\), including the endpoints, by \(+1\), and its complement by \(-1\). Write \(\eta\) for the resulting list. Every other diameter crosses this cut. This follows for disjoint pairs from the crossing property in \chapterref{SATURATION}. A pair sharing an endpoint could not stay on the same closed arc without having a smaller forward difference in one orientation. Set
\displaymathblock{CORE-1}{}{
F_i=2\sum_{j\ne i}\frac{z_i-z_j}{|z_i-z_j|^2}
=\tfrac12\sum_j\lambda_{ij}(z_i-z_j),\quad
s_i=\sum_j\lambda_{ij},\qquad \delta_i=s_i-(n-1).
}
These are the equations of \chapterref{SATURATION} after rescaling, with positive multipliers on all contacts and zero elsewhere. Thus
\displaymathblock{CORE-2}{A}{
2\lambda_{ij}=(n-1)(2(k+1)-n)+\sum_h\eta_h\delta_h.
}
If \(k\le m-2\), this requires \(|\sum_h\eta_h\delta_h|/n\) at least \(2(n-1)/n\) for \(k=m-2\) and at least \(4(n-1)/n\) otherwise. In this case the walk also visits the difference \(m+2\). If \(k\ge m-1\), the walk must hit \(m\) every other step. This accounts for all \(n\) oriented opposite pairs, and between \(j,j+m\) and \(j+1,j+m+1\) one sees exactly one of \(j+1,j+m\) or \(j,j+m+1\). These choices give the signs \(+1,-1\), respectively, with antiperiodic extension. Conversely if every opposite pair occurs, the walk exhausts its \(n\) occurrences of \(m\) in alternating positions.

Under an index shift by \(h\) the signs shift by \(h\). Reflecting and reversing the cyclic labeling maps \(\sigma_j\) to \(-\sigma_{-1-j}\). The degree of \(j\) is \(1+{\bf1}_{\sigma_{j-1}=1}+{\bf1}_{\sigma_j=-1}\). Each pair of antipodal transitions gives a leaf matched to the vertex of degree three. A run of length \(r\) gives \(r\) crossing edges and \(r-1\) matching edges along the cycle between consecutive attachments. This yields lengths \(2r-1\) along the cycle. When a fixed labeled word has a unique maximizer after centering and fixing orientation, every symmetry of that word is consequently realized on the geometry. See also \sectionlink{ROOT}{4}{sec-ROOT-4}.

\subsection{Chord energy}\label{sec-CORE-2}

Set \(a=\pi/n,\ w_j=e^{2\mathrm i ja},\ u_l=\sin(la)/\sin a,\ \nu_j=e^{\mathrm i(2j+1)a}\). Both site and edge norms use normalized means over \(n\) indices. Chord sums always count unordered pairs without normalization. For any complex list \(h\) put
\displaymathblock{CORE-3}{}{
[h]_{ij}=(h_i-h_j)/(w_i-w_j),\qquad
\|h\|_A^2=\sum_{i<j}|[h]_{ij}|^2,\qquad
P(h)=-\Re\sum_{i<j}[h]_{ij}^2 .
}
Take vertex coefficients in the basis \(w_j^l\), edge coefficients in the basis \(\nu_j^l\). For real edge fields \(x\) one has \(\widehat x_{n-l}=-\overline{\widehat x_l}\) at nonzero frequencies. Write
\displaymathblock{CORE-4}{}{
z_j=\rho w_j+\sum_{k=2}^{n-1}b_k w_j^k,\qquad
[z]_{j,j+1}=\rho+x_j+\mathrm i y_j
}
after centering and rotating so \(\rho\) is nonnegative real. Then \(x,y\) are real with mean zero, and
\displaymathblock{CORE-5}{}{
\alpha_l=\widehat x_l+\mathrm i\widehat y_l
=u_{l+1}b_{l+1}\quad(1\le l\le n-2),\qquad \alpha_{n-1}=0.
}
This is the edge increment of each monomial. Let \(N=n(n-1)/2,\ t=n^2/2\) and
\displaymathblock{CORE-6}{}{
b'_k=\frac{k(n-k)}{n u_k^2},\quad
g_l=\frac{(l-1)(n-l-1)}{n u_{l-1}u_{l+1}}\quad(2\le l\le n-2),\quad
g_0=g_1=g_{n-1}=0,\quad V_x=t\sum_l g_l|\widehat x_l|^2
}
with \(V_y\) defined similarly. Let \(X\),\(I\) be the sums of squared real and imaginary parts of \([z]-1\). Then
\displaymathblock{CORE-7}{B}{
\begin{aligned}
\|h\|_A^2&=\tfrac n2\sum_l l(n-l)|\widehat h_l|^2,\\
X+I&=N(\rho-1)^2+t\sum_{k=2}^{n-1} b'_k|\alpha_{k-1}|^2,\\
I-X&=P(z-w)=-N(\rho-1)^2+V_y-V_x .
\end{aligned}
}
For the proof, on a chord starting at \(i\) with offset \(j\) the monomial \(w_i^k\) contributes \(w_i^{k-1}D_k(w_j)\), \(D_k(q)=1+q+\cdots+q^{k-1}\). Sum first over \(i\), then over \(1\le j<n\), dividing by two. For the absolute square compute \(\sum_j|D_k(w_j)|^2=k(n-k)\) by adding and removing the term at 1. In the square without conjugation the two frequencies must satisfy \(k+k'=n+2\), apart from constants. Then \(\sum_jD_k(w_j)D_{k'}(w_j)=2n-kk'=-(k-2)(n-k)\), by the coefficients at powers zero and \(n\). Taking negative real parts and using the midpoint minus sign gives (\(B\)). In particular one can take a single conjugate pair of frequencies in these formulas.

For \(0\le x\le1\),
\displaymathblock{CORE-8}{}{
\pi x(1-x)\le\sin(\pi x)\le4x(1-x).
}
The lower inequality follows by integrating a chord bound for cosine on \([0,\pi/2]\) and reflecting. For the upper one use \(\sin(\pi t/2)\ge\sqrt2\,t\) on \(0\le t\le1/2\) and write \(t=|x-1/2|\). Thus \(u_k\ge k(n-k)/n\). It follows that
\displaymathblock{CORE-9}{}{
g_l\le n/((l+1)(n-l+1)),\quad
\frac{b'_{l+1}}{g_l}=\frac{(l+1)u_{l-1}}{(l-1)u_{l+1}}\ge1,\quad
\frac{b'_{l+1}b'_{n-l+1}}{g_l^2}=1+\frac{2n}{(l-1)(n-l-1)} .
}
The middle inequality uses decreasing \(\sin x/x\). Consequently \(X+I\ge V_x+V_y\), using the conjugate pairing. Also \(2b'_2=(n-2)/(n\cos^2 a)\le1\) for \(n\ge4\), by \(n\sin^2 a\le2\). We use \(b'_k\le1\) for \(2\le k<n,\ n\ge6\), immediate from the lower bound for \(u_k\) except at \(n-1\), where it is direct.

\subsection{Center coordinates}\label{sec-CORE-3}

Any mean-zero half-periodic list \(C\) has real antiperiodic edge fields \(q,p\) given by
\displaymathblock{CORE-10}{}{
\Delta C_j=\epsilon\nu_j(q_j+\mathrm i p_j),\qquad
[C]_{j,j+1}=(p_j-\mathrm i q_j)/n,\qquad
\epsilon=2\sin a/n .
}
Here \(\Delta\) is the next minus the current entry. Closure requires exactly \(\widehat p_1=-\mathrm i\widehat q_1\). For an arbitrary \(q\) take \(p=\mathsf J q\), with
\displaymathblock{CORE-11}{}{
(\mathsf J q)_j=2\Im(\widehat q_1\nu_j),
}
and integrate to get the unique mean-zero list \(C^0(q)\). Half-periodicity follows by closure of the identical two halves of its increments. In general \(C=C^0(q)+v,\ p=\mathsf J q+p_v,\ q(v)=0\), where \(v\) is mean zero and half-periodic. This gives \(\|\mathsf J q\|_2\le\|q\|_2\), \(\|\mathsf J q\|_\infty\le\sqrt2\|q\|_2\) by Parseval. The first harmonic is absent in \(p_v\). With \(T_n\) and \(V(q)=\langle q,T_n q\rangle/2\) of \chapterref{BOX}, using \(g_l\) on the odd indices only, (\(B\)) gives
\displaymathblock{CORE-12}{}{
P(C)=V(q)-V(p_v),\qquad \Re\sum[v][C^0(q)]=0 .
}
The mixed term is the coefficient linear in \(v\). Define \(c_n=1+n/(2(n-4))\). The two ratios in \sectionlink{CORE}{2}{sec-CORE-2} are at least one with product at most \(1+n/(n-4)\) at odd \(3\le l\le n-3\). Thus their average is at most \(c_n\). Applying (\(B\)) to each real field yields
\displaymathblock{CORE-13}{}{
\|v\|_A^2\le c_n V(p_v),\qquad
\|C^0(q)\|_A^2\le\min\{c_n V(q)+\|\mathsf Jq\|_2^2/2,\ \|q\|_2^2/2\}.
}
Indeed the two first frequencies contribute \(2b'_2|\widehat q_1|^2\) by closure, and for the second upper bound use \(b'_k\le1\) elsewhere.

Also \(n|[C]|_\infty\le\|p\|_\infty+\|q\|_\infty\). On chords of offset \(k\le m\), sum the \(k\) consecutive increments. A sum of \(k\) consecutive nth roots with real coefficients of absolute value at most one has modulus at most \(u_k\). Maximize at signs by convexity. Flipping individual roots to their antipodes leaves them distinct. Project on the resultant direction and bound by the \(k\) largest projections of all nth roots, attained by consecutive ones. Their sum has modulus \(u_k\). Apply this argument separately to \(p\) and \(q\).

After matching, write \(d_j=(z_j-z_{j+m})/2=w_j e^{\mathrm i\theta_j}\), \(C_j=(z_j+z_{j+m})/2\). The contact \(j+1,j+m\) or \(j,j+m+1\) has oriented vector \(d_j+d_{j+1}+\sigma_j\Delta C_j\). Put \(a_j=a+\Delta\theta_j/2,\ h_j=(\theta_j+\theta_{j+1})/2\). Its length condition is
\displaymathblock{CORE-14}{}{
|2\cos a_j\,e^{\mathrm i h_j}+\sigma_j\epsilon(q_j+\mathrm i p_j)|=2 .
}
The positive real branch gives the fixed-point equation written explicitly in \sectionlink{FROZEN}{8}{sec-FROZEN-8}.

Finally let \(S=\|\theta\|_A,\ \Omega=n\Delta\theta/2\) for any real angle list. For an edge potential \(g\) and the normalized standard deviation \(D_g\) of \(|g|\), Cauchy--Schwarz using (\(B\)) gives
\displaymathblock{CORE-15}{C}{
|\langle |g|,\Omega\rangle|
\le S\sqrt{2n\sum_{l=1}^{n-1}\frac{\sin^2(la)}{l(n-l)}
|\widehat{|g|}_l|^2}
\le \frac{2S}{\sqrt n}\sqrt{D_g\|\Delta g\|_2}.
}
For the second use \(\sin(la)/(l(n-l))\le4/n^2\) and
\(\sum_{l\ne0}\sin(la)|\widehat{|g|}_l|^2\le D_g\|\Delta |g|\|_2/2\). The first half of (\(C\)) also applies with the \(t\) list in \equationlink{CONE}{9}{CONE-22}.

\subsection{The entropy multiplier bound}\label{sec-CORE-4}

Write \(r_j=|[z]_{j,j+1}|\), \(U=\sum_j\Phi(r_j)\), \(H=n^2(\langle r\rangle-\rho)\). Then \(t\langle y^2/r\rangle\le H\), since \(\sin^2\beta\le2(1-\cos\beta)\) for the edge angle. If \(J\) is an edge multiplier with nonnegative real eigenvalues \(J_l\), then
\displaymathblock{CORE-16}{}{
t\langle y,J y\rangle\le H\left(\max_l J_l+\frac U n\sum_l J_l+
\sqrt{\frac{2U}n\sum_l J_l^2}\right).
}
By duality and weighted Cauchy--Schwarz it suffices to bound \(\langle r|h|^2\rangle\) for \(h=J^{1/2}w,\ \|w\|_2=1\). We have \(\|h\|_2^2\le\max J_l,\ \|h\|_\infty^2\le\sum J_l,\ \|h\|_4^4\le\sum J_l^2\). For the last bound, the squared modulus of each Fourier coefficient of \(h^2\) is bounded by
\displaymathblock{CORE-17}{}{
\left(\sum_l J_lJ_{k-l}\right)
\left(\sum_l|\widehat w_l|^2|\widehat w_{k-l}|^2\right).
}
The first factor is at most \(\sum J_l^2\) and the sum of the second factors is one. For \(b>\sum J_l\), apply
\displaymathblock{CORE-18}{}{
(r-1)|h|^2\le b\Phi(r)+\frac{|h|^4}{2(b-\sum J_l)} .
}
Maximize the left side minus \(b\Phi(r)\) over \(r\), then bound the log series. Average and minimize over \(b\), taking a limit if necessary.

\subsection{The cut expansion}\label{sec-CORE-5}

Let \(c_{ij}=[z]_{ij}=r_{ij}e^{\mathrm i\beta_{ij}}\) and \(d_i=s_i-\Re(\overline w_i F_i)\ge0\), the latter by the positive multipliers and diameter two. Then \(\delta_i=d_i+B_i+E_i\) using
\displaymathblock{CORE-19}{}{
B_i=-2\Re\sum_{j\ne i}\frac{w_i}{w_i-w_j}(c_{ij}-1),\qquad
E_i= 2\Re\sum_{j\ne i}\frac{w_i}{w_i-w_j}\frac{(c_{ij}-1)^2}{c_{ij}} .
}
This expands \(1/c=1-(c-1)+(c-1)^2/c\), pairing inverse roots for the constant. Since \(\sum_i\delta_i=0\) and opposite directed coefficients add to one,
\displaymathblock{CORE-20}{}{
\sum B_i=n(n-1)(1-\rho),\qquad
0\le\sum d_i\le-\sum E_i\le 2\sum_{i<j}|c_{ij}-1|^2/r_{ij}.
}
The mean of \(B\) is at most \(D/n\) for \(D=n^2(1-\rho)\). Its first harmonics vanish. For \(2\le l\le n-2\) put
\displaymathblock{CORE-21}{}{
P_l=\frac{(l-1)(n-l-1)}{n u_{l+1}},\qquad
D_l=(P_l-P_{n-l})/2=-g_l\cos(la),\qquad C_l=(P_l+P_{n-l})/2 .
}
Then in vertex coefficients
\displaymathblock{CORE-22}{}{
\widehat B_l=n(D_l\widehat x_l+\mathrm i C_l\widehat y_l).
}
In fact the monomial of degree \(k\) before taking the real part has multiplier
\displaymathblock{CORE-23}{}{
-2\sum_{h=1}^{n-1}\frac{D_k(w_h)}{1-w_h}=(k-2)(n-k) .
}
At \(k=1\) this is \(-(n-1)\) by pairing inverse roots. The increment from \(k\) to \(k+1\) is \(n+1-2k\) by subtracting the finite geometric sum. At \(k=2\) the multiplier vanishes. Combining opposite frequencies by the midpoint relation gives the result. The bounds \(P_l\le(l-1)/(l+1),\ P_{n-l}\le1\) follow from \(u_{l+1}\ge(l+1)(n-l-1)/n\).

For the nonlinear cut term the pair coefficient in \(\sum\eta_i E_i\) before twice the real part is
\displaymathblock{CORE-24}{}{
\frac{\eta_i+\eta_j}2+
\frac{\eta_i-\eta_j}2\,\frac{w_i+w_j}{w_i-w_j}.
}
The first part has modulus at most one. The second part is purely imaginary of modulus at most \(|\cot((i-j)a)|\), so use
\displaymathblock{CORE-25}{}{
\left|\Im\frac{(c-1)^2}{c}\right|
=|\sin\beta|\frac{|r-1|}{\sqrt r}\left(\sqrt r+\frac1{\sqrt r}\right).
}
These are precisely the identities used for \equationlink{CONE}{17}{CONE-46}.

\subsection{Kernel and support identities}\label{sec-CORE-6}

Use \chapterref{BOX} notation \(b=2\pi/n\). The continuous convolution kernel is
\displaymathblock{CORE-26}{}{
K(x)=\sum_{k=2}^\infty\frac{\cos((2k-1)x)}{2k}
=-\tfrac12\cos x(1+\log(2\sin x))+\tfrac12(\pi/2-x)\sin x
\quad(0<x<\pi).
}
The identity follows by taking the real part of \(-e^{-\mathrm i x}\log(1-e^{2\mathrm i x})/2\) and removing the \(k\) equal to one term. Use radial limits. In particular the eigenvalues of convolution by \(2K\) are exactly those used in \chapterref{BOX}.

The first recurrence of \equationlink{BOX}{15}{BOX-29} follows by multiplying each multiplier by \(2(\cos(lb)-\cos b)\). This cancels the sine denominators and gives \(-4\sin^2 a(l(n-l)-(n-1))/n\) on odd indices. At the grid points in question the constant has zero sum. For the other term use the twice differentiated geometric sum
\displaymathblock{CORE-27}{}{
\sum_{l=0}^{n-1}l(n-l)e^{\mathrm i lbj}=-n/(2\sin^2(\pi j/n))
\quad(1\le j<n)
}
and take half the difference with the sum at \(j+m\) to retain the odd frequencies. The second recurrence follows by multiplying the first by \(\cos(bj)\) and telescoping. The upper boundary term at \(R=\lfloor(m-1)/2\rfloor\) vanishes by antisymmetry of \(K\) and cosine about the quarter turn.

The two integral estimates required by \chapterref{BOX} are evaluated in \filelink{sign_constants.py}{\code{sign\_constants.py}} by reflection and antiperiodicity:
\displaymathblock{CORE-28}{}{
J_u=\tfrac12\int_0^{\pi/2}(|H_+(x)|+|H_-(x)|)\,dx,\qquad
H_\pm(x)=\cos(3x)\pm u\sin(3x)-2K(x),\quad u=1/2,1 .
}
The integrand after division by two is the maximum of \(|\cos(3x)-2K(x)|\) and \(|u\sin(3x)|\). With \(p=3.141592653589793<\pi<p+10^{-15}\), use \(x_j=(p/2)(j/512)^2\). On the first interval \(|H_\pm(x)|\le6-\log x\), giving an integral below \(20x_1\) since \(\log x_1>-13\). The omitted end costs below \(10^{-12}\). On each remaining interval \([l,r]\),
\displaymathblock{CORE-29}{}{
|H_\pm''|\le36+(\pi/(2l))^2
}
by \(K''+K=\cos x/(2\sin^2 x)\) and \(|\log(2\sin x)|<14\). Interpolate the two \(H\) functions linearly first, then apply the triangle inequality for the absolute value. Add \((r-l)^3\sup |H_\pm''|/12\) for integrated interpolation error.

The script uses rational arithmetic, Machin's formula with alternating series, the first 22 sine and cosine terms with remainders, and dyadic scaling into \([1,2]\) followed by the first 25 terms of \(2\operatorname{artanh}((x-1)/(x+1))\) for logarithms. Truncations on the \(10^{-22}\) grid are included. Trigonometric errors are below \(2\cdot10^{-22}\), logarithm inputs exceed \(10^{-6}\), and the pointwise allowance \(10^{-12}\) covers the effect of these errors and replacing \(\pi\) by \(p\). Each truncation of a running sum is charged \(10^{-21}\). The resulting upper bounds rounded upward are .87176841 and 1.20743777, strictly below .9 and 1.2075 as required.

\section{Small even polygons}\label{sec:SINE}
\phantomsection\label{sec-SINE-1}
We prove Proposition~\ref{p:pattern} for the five even orders from six
to fourteen. In this range we can afford to treat each graph from
Theorem~\ref{th:contacts} separately. The continuous comparison is the
more delicate issue. We shall give a single upper bound on the entire
region of angles belonging to a graph. We explain the argument at
ten points, where there are 33 graphs to compare.

\begin{prop}\label{p:ten}The maximum at \(n=10\) and diameter two is achieved by a unique configuration up to isometry and labels. Its diameter graph is a seven-cycle with three pendant edges. The three paths along the cycle between successive attachment sites have lengths \(3,3,1\). The configuration has a reflection. Its ordered product satisfies
\displaymathblock{SINE-1}{}{
\begin{aligned}
|\log(M_{10}/10^{10})-0.22474582660431496137862648323404|&<3\cdot10^{-32},\\
|M_{10}-12520044495.237696740862134541194|&<10^{-20}.
\end{aligned}
}
\end{prop}The stationary point specifying the value exactly is isolated in \sectionlink{SINE}{7}{sec-SINE-11}.

The bounds use scalar log-sine inequalities and one positive definite
matrix test per graph. The inputs for ten points are
\filelink{sine10.json}{\code{sine10.json}}. The verifier
\filelink{verify_sine.py}{\code{verify\_sine.py}} uses interval
arithmetic in python-flint.

Sections~6.8--6.10 treat the other four orders and give the labels for
all five winners. The method is independent of the spanning-tree
coordinates of Liu~\cite{Liu} and the eventual theorem of Hu~\cite{Hu}.

\subsection{Coordinates and the domains covered}\label{sec-SINE-2}

Normalize the diameter to one, writing \(p_i\) for the sites. The product is then restored to diameter two by
\displaymathblock{SINE-2}{1}{
\mu=\log(\Delta/n^n)=2F+n(n-1)\log2-n\log n,\qquad
F=\sum_{i<j}\log|p_i-p_j| .
}
At a maximum the sites are distinct and exactly \(n\) unordered pairs are contacts of length one. The contact graph is an odd cycle with pendant edges. We recall why an abstract graph fixes all the ordering data needed here.

Write the directed unit differences around the unit circle, in increasing argument. They are the vertices of the difference polygon. Indeed, there are \(2n\) exposed unit vectors, each with unique endpoints, and at most \(2n\) sides in that polygon. As the supporting direction turns, the source and target each go around the strictly convex vertex list once in boundary order. At every transition exactly one endpoint advances one site, since there are only \(2n\) advances altogether. A half-turn interchanges source and target. Between successive changes of which endpoint advances, one vertex stays fixed. Each maximal block of advances with a fixed center sweeps all the contacts of that center, from its first to its last partner. Nonleaf vertices are precisely the centers of such blocks, once as source and once as target in a full turn. Indeed the support directions of one vertex form an interval, so its appearances are consecutive. A contact at a change of blocks joins two nonleaf vertices, hence is a cycle edge. Conversely at a cycle edge the preceding and following changes must be different. If the same endpoint advanced both times, its intermediate site would have only one partner.

Choose a half-turn beginning at a change of blocks. There are \(h\) blocks, where \(h\) is the cycle length. Their lengths \(c_0,\ldots,c_{h-1}\) are positive, have sum \(n\), and a block of length \(c_j\) contains \(c_j-1\) leaves. The consecutive centers follow the cycle. Choosing the start and possibly reflecting lets us use just one list \(c\) per dihedral orbit. If necessary start on the opposite half-turn to choose the initial sign. This argument includes \(h=3\). No assumption about a perfect matching is being made.

Set \(J_j=\sum_{r<j}c_r\), \(I_j=\{J_j,\ldots,J_{j+1}-1\}\), and
\displaymathblock{SINE-3}{}{
t_0=0<t_1<\cdots<t_{n-1}<t_n=\pi,\quad
q_l=t_{l+1}-t_l,\quad u_l=e^{it_l},\quad
A_{J_j}=(-1)^j,\quad A_l=0\text{ otherwise}.
}
Extend \(u_{l+n}=-u_l\) and extend \(q\) periodically. Label the cycle vertices by \(P_j\), with \(P_0=0\) and
\displaymathblock{SINE-4}{2}{
P_{j+1}=P_j+(-1)^j u_{J_j},\qquad
\sum_{l=0}^{n-1} A_l u_l=0.
}
The sites of block \(j\) in order are \(P_{j+1}-(-1)^j u_l\), \(l\in I_j\). The first is \(P_j\). Continuing to \(J_{j+1}\) would give \(P_{j+2}\). Thus the boundary list is the blocks of sites taken with \(j\) advancing by two modulo \(h\), beginning at 0. Each boundary edge corresponds to one gap \(q_l\), and its vector is an increment \(u_{l+1}-u_l\) up to sign. The sum of the \(q\) in any block is at most \(\pi/3\), by the chord between the first and last partner of its center. When \(h=3\), each block sum is exactly \(\pi/3\).

Call a set of consecutive boundary edges usable if their gap indices in order, starting at the first index, increase strictly modulo \(n\) within one length-\(n\) list. Use these consecutive lifts of the indices. The edge vectors on such an arc are a \textbf{common sign} times the selected \(u_{l+1}-u_l\). This follows from the half-turn order. For the finite check the verifier also tests the individual integer linear identities up to that common sign modulo \equationlink{SINE}{2}{SINE-4}. For a usable set of slots \(K\) put
\displaymathblock{SINE-5}{}{
S_K=\frac12\sum_{i\in K}q_i .
}
An individual contiguous interval inside one block gives \(S_K\le\pi/6\). For any usable arc one has \(S_K\le\pi/3\). To see this let \(T\) be the total angular span from the beginning of its first gap through the end of its last gap, so \(T\le\pi\). The vector sum over all these slots has length \(2\sin(T/2)\). The omitted slots have sum of length at most \(2\sin((T-2S_K)/2)\). Indeed they are integrals of \(ie^{it}\) on a set of that measure, and projection on the resultant direction is maximized on a centered interval. Consequently the chord length is at least
\displaymathblock{SINE-6}{}{
2\sin(T/2)-2\sin((T-2S_K)/2)\ \ge\ 2-2\cos S_K .
}
It is also at most one, as required. These upper bounds are used only on true feasible configurations.

\subsection{Ways to bound a chord}\label{sec-SINE-3}

A main point of the certificate is the choice between two \textbf{exact} formulas for a chord length \(d\). Write
\displaymathblock{SINE-7}{}{
d^2=D^2(1-T),\qquad T=\sum_l t_l' .
}
Here \(t_l'\) denotes a loss term, unrelated to the direction coordinates \(t_l\). Each loss term in a nonempty sum is positive and \(T<1\). We may also use the bound \(\log d\le0\) directly.

\minorhead{sec-SINE-4}{A. Inserting skipped gaps}

Let \(K\) be the selected slots of a usable arc for the chord. Start by placing the selected gaps consecutively, taking \(D=2\sin S_K\). Then insert the skipped angular gaps in any order. A gap here means a maximal missing interval between consecutive selected slots, with half-length \(G\). To insert it, rotate everything to its right by \(2G\). Just before insertion, consider the consecutive blocks of selected slots, cut at every earlier insertion and now also at the new insertion. Each is a circular arc of unit radius before taking its chord.

Take every pair of such blocks with one to the left of the insertion and one to the right. Let \(X\),\(Y\) be their respective half-lengths, and let \(H\) be the angle between the directions of their chords before the rotation, plus \(G\). Equivalently \(H\) is \(X\) plus \(Y\) plus \(G\) plus the full lengths of all intervening selected slots and all earlier inserted gaps between the two blocks. Thus \(0<H<\pi\). In the squared length of the vector sum this pair loses
\displaymathblock{SINE-8}{}{
2(2\sin X)(2\sin Y)\big(\cos(H-G)-\cos(H+G)\big)
=16\sin X\sin Y\sin G\sin H .
}
These are all changes at this insertion. Telescoping gives the formula above with one term per such pair at each insertion,
\displaymathblock{SINE-9}{3}{
t_l'=\frac{4\sin X\sin Y\sin G\sin H}{\sin^2 S_K}.
}
There is no loss term if no gaps are skipped. The verifier checks that every \(X\),\(Y\),\(G\) and every half-length used in \(H\) is a usable \(S_L\). In particular the decomposition of \(H\) is a linear form with coefficients \(0,1/2,1\) in \(q\).

\minorhead{sec-SINE-5}{B. Three unit segments}

Suppose, using lifts as above, that the chord vector is
\(\pm(u_a-u_b+u_c)\) for \(a<b<c<a+n\). Both intervening slot ranges must each be contained in a single block modulo \(n\). With \(X\),\(Y\) their half-lengths, direct expansion gives
\displaymathblock{SINE-10}{4}{
D=1,\qquad T=t_1'=8\sin X\sin Y\cos(X+Y).
}
Here \(X,Y\le\pi/6\). This is especially useful for a chord close to being a diameter. It replaces the accumulated cost of many skipped intervals by that of a single small loss. All three-vector identities used are checked with integer coefficients modulo the closure vector \(A\).

\minorhead{sec-SINE-6}{Q. Smooth bound from an arbitrary path}

One additional option saves the sine terms on chords close to a diameter. It is used in the fourteen-point extension. Let \(d\) be the distance from boundary vertex \(i\) to boundary vertex \(i+k\), taking labels modulo \(n\). Use their difference in that order, end minus start, formed by \equationlink{SINE}{2}{SINE-4} and the site formula of \sectionlink{SINE}{1}{sec-SINE-2} as \(\sum D_j u_j\). To the vector \(D\) add any rational multiple of \(A\). This does not affect the chord for a closed configuration. Denote the new vector by \(E\) and put \(d_*^2=|\sum E_j u_j^*|^2>0\). Apply
\displaymathblock{SINE-11}{}{
\log d\le \log d_*+\frac{d^2-d_*^2}{2d_*^2},\qquad
d^2=\sum_j E_j^2+2\sum_{j<l} E_jE_l\cos(t_l-t_j).
}
For \(j<l\) put \(a=t_l^*-t_j^*\), \(z=t_l-t_j\), \(p=E_jE_l/d_*^2\). Ignore a zero \(p\). Bound \(p(\cos z-\cos a)\) above by
\displaymathblock{SINE-12}{}{
-p\sin a\,(z-a)+p\,\frac{\cos b-\cos a+(b-a)\sin a}{(b-a)^2}(z-a)^2.
}
Use \(b=\pi/3\) times the lesser of three and the number of blocks meeting \([j,l)\) if \(p>0\). If \(p<0\) use \(b=\pi/3\) times the greater of zero and three minus the number of blocks meeting the complementary interval. These are an upper and a lower bound on \(z\) respectively. Indeed the second derivative \(-\cos z\) is increasing on \([0,\pi]\), so the second divided difference increases with its endpoint. Near coincident arguments one can use half the second derivative at the larger argument for \(p>0\), the smaller for \(p<0\). This gives the constant, gradient and quadratic terms of a global upper bound directly. In \equationlink{SINE}{7}{SINE-18} below, the quadratic term in this display is subtracted from \(M\) and no \(W_K\) is used. Both steps have exact first-order agreement at the reference.

\subsection{Turning the formulas into global bounds}\label{sec-SINE-7}

Fix a positive reference vector \(q^*\) summing to \(\pi\). It need not close for a graph whose maximum is being excluded. Use a star to denote reference values and put \(x=q-q^*\). For any occurrence of \equationlink{SINE}{3}{SINE-9} or \equationlink{SINE}{4}{SINE-10} choose a rational \(r\ge0\). At \(r=0\) simply use \(\log d\le\log D\). For \(r>0\), check \(T^*<1\), let
\displaymathblock{SINE-13}{}{
R=1+(r-1)T^*,\qquad b_l=\frac{r(t_l')^*}{2(1-T^*)}.
}
The following bound is used globally:
\displaymathblock{SINE-14}{5}{
\log d\ \le\
\log D+\frac12\log\frac{1-T^*}{R}
+\sum_l b_l\log\frac rR
-\sum_l b_l\log\frac{t_l'}{(t_l')^*}.
}
Indeed the function \(\log(1-\sum_l e^{y_l})/2\) is concave on its convex domain, by composition or differentiation. Use its tangent at \(e^{y_l}=r(t_l')^*/R\). At \(r=1\) both value and first derivative agree with the original chord expression at the reference. At an empty sum use the exact \(\log D\).

Here and throughout a bound on an expression is required only where the original chord and the formulas in use are defined. These conditions hold for any feasible configuration in the graph. For a contact we may add \textbf{any nonnegative multiple} of its log length, equal to zero, and apply \equationlink{SINE}{5}{SINE-14}. For each noncontact the method uses a convex combination of the bounds, including the optional bound zero. This provides flexibility to control all first and second order terms at once.

\subsection{The scalar inequalities}\label{sec-SINE-8}

For \(a,z>0\) and, where needed, both less than \(\pi\), write
\displaymathblock{SINE-15}{}{
\Phi(y)=y-1-\log y,\quad
B(a,z)=\log\frac{\sin a}{\sin z}+(z-a)\cot a,\quad
C(a,z)=\log\frac{\cos a}{\cos z}-(z-a)\tan a .
}
Use \(C\) only at angles below \(\pi/2\). Define
\displaymathblock{SINE-16}{}{
\begin{aligned}
L(a,b)&=\frac{B(a,b)}{(b-a)^2},\\
U(a,b)&=\frac{B(a,b)-\Phi(b/a)}{(b-a)^2},\\
V(a,b)&=\frac{C(a,b)}{(b-a)^2}.
\end{aligned}
}
Use continuous values at coincident arguments. The following bounds hold:
\displaymathblock{SINE-17}{6}{
\begin{array}{@{}l@{\enspace}l@{}}
B(a,z)\ge L(a,b)(z-a)^2 & (0<z\le b,\ \max(a,b)<\pi/2),\\
\Phi(z/a)+(z-a)^2/6\le B(a,z)
\le \Phi(z/a)+U(a,b)(z-a)^2 & (0<z\le b,\ \max(a,b)<\pi),\\
C(a,z)\le V(a,b)(z-a)^2 & (0<z\le b,\ \max(a,b)<\pi/2),\\
B(a,z)\le \Phi(z/a)+\Phi((\pi-z)/(\pi-a))
+0.117(z-a)^2 & (0<a,z<\pi).
\end{array}
}
For the first three, the divided differences are integrals of the corresponding second derivative at \(a+t(z-a)\) with weight \(1-t\) on \([0,1]\). The derivatives are \(\csc^2 u,\ \csc^2 u-1/u^2,\ \sec^2 u\), respectively decreasing, increasing, increasing on the indicated domains. The second has minimum limiting value \(1/3\), by the partial fraction expansion of \(\csc^2 u\), pairing denominators \(k\pi\pm u\). In the last line remove both endpoint poles. The remaining series has positive second derivative as a sum of reciprocal squares, is symmetric about \(\pi/2\), and attains its maximum on the closed interval at either endpoint. This maximum is \(1/3-1/\pi^2<0.234\). This proves \equationlink{SINE}{6}{SINE-17}. When the arguments of \(L\), \(U\), \(V\) nearly coincide the verifier uses the weaker endpoint value of half the corresponding second derivative, evaluated at the larger argument. The monotonicities justify this replacement.

Write \(B_K=B(S_K^*,S_K)\) and \(s_K=\nabla S_K\) in gap coordinates. The final form of the summed upper bound before the matrix test is
\displaymathblock{SINE-18}{7}{
F\le c+g\cdot x - x^\top Mx -\sum_K W_K B_K.
}
Here \(c\) in \equationlink{SINE}{7}{SINE-18} is a scalar, distinct from the list of block lengths. The following accounting describes precisely how the bound is formed. The weights assigned to a whole chord term multiply every entry it contributes.

\begin{itemize}
\item Record the reference value of \equationlink{SINE}{5}{SINE-14} in \(c\), and its gradient in \(g\). A term \(w\log\sin S_K\) contributes \(w\cot(S_K^*)s_K\) to \(g\) and \(w\) to \(W_K\), by exact expansion. This applies to either sign of \(w\). It handles \(\log D\), and the \(X\),\(Y\),\(G\) and denominator terms in \equationlink{SINE}{3}{SINE-9}, as well as \(X\) and \(Y\) in \equationlink{SINE}{4}{SINE-10}.
\item In \equationlink{SINE}{4}{SINE-10}, for \(H\) equal to \(X+Y\), the remaining expression has a term \(-w\log\cos H\), \(w\ge0\). Its gradient contribution is \(w\tan H^*\,\nabla H\). Subtract \(w V(H^*,\pi/3)\nabla H\nabla H^\top\) from \(M\) by \equationlink{SINE}{6}{SINE-17}.
\item In \equationlink{SINE}{3}{SINE-9}, the remaining term \(-w\log\sin H\), \(w\ge0\), contributes gradient \(-w\cot H^*\,\nabla H\). To pay for the positive remainder \(w B(H^*,H)\), write \(H=\sum a_K S_K\) with the coefficients 1 and 2 described in \sectionlink{SINE}{2}{sec-SINE-3}. By convexity,
\displaymathblock{SINE-19}{8}{
\Phi(H/H^*)\le\sum_K \frac{a_K S_K^*}{H^*}
\left(B_K-\frac{(s_K\cdot x)^2}{6}\right).
}
Deduct the corresponding coefficients times \(w\) from \(W_K\) and add the corresponding quadratic rebates to \(M\). For \(H=\sum_i v_i q_i/2\), \(v_i\in\{0,1,2\}\), its upper bound \(b\) is \(\pi/6\) times the sum of the three largest block maxima of \(v\), since every block sum is at most \(\pi/3\) and the total is \(\pi\). If \(b<\pi\), subtract \(w U(H^*,b)\nabla H\nabla H^\top\) from \(M\). If \(b=\pi\), instead subtract \(0.117w\nabla H\nabla H^\top\) and also use \equationlink{SINE}{8}{SINE-19} on \(\pi-H=\sum(2-v_i)q_i/2\) with singleton slots.
\item We can transfer the cost of one \(B_K\) to smaller sets. If \(K\) is the disjoint union of usable sets \(X\) and \(Y\), apply the upper bound in \equationlink{SINE}{6}{SINE-17} with \(a=S_K^*\), \(b\) the upper bound of \sectionlink{SINE}{1}{sec-SINE-2} and \(z=S_K\), then \equationlink{SINE}{8}{SINE-19} with \(H=S_K\) and \(S_K=S_X+S_Y\). This pays for any nonnegative multiple of \(B_K\). In \equationlink{SINE}{7}{SINE-18} it increases \(W_K\), subtracts the indicated proportions from \(W_X,W_Y\), and changes \(M\) by both the upper error and the two rebates. The operation is valid irrespective of the current signs of the weights.
\item For a losing graph only, one may use a different origin of the quadratic lower bound on part of the positive sine cost. Choose \(w>0\) and \(0<z<\pi/2\). Write \(a=S_K^*, b\) for its upper bound on configurations, \(L=L(z,b)\). Withdraw \(w\) from \(W_K\). Add \(w(B(z,a)-L(a-z)^2)\) to \(c\), \(w(\cot z-\cot a-2L(a-z))s_K\) to \(g\) and \(wL s_K s_K^\top\) to \(M\). Indeed, apply \(\log\sin S_K\le\log\sin z+\cot z(S_K-z)-L(S_K-z)^2\) in place of the original sine term. Subtract the old constant and gradient contributions that had been included in \equationlink{SINE}{7}{SINE-18}.
\item At the end every \(W_K\) must be nonnegative, except that on a fixed block in a triangle case \(B_K\) is identically zero. The three block sums at the reference in that case are also fixed at \(\pi/3\). Apply the first bound in \equationlink{SINE}{6}{SINE-17} to put the remaining costs into \(M\), adding \(W_K L(S_K^*,b)s_Ks_K^\top\).
\end{itemize}

\subsection{Using closure}\label{sec-SINE-9}

The following additional terms vanish exactly on every feasible vector. Choose any pivot, either a cycle corner or the average of the \(h\) corner directions in angle coordinates. Put \(d_i=t_{J_i}-t^*_{J_i}\) and let \(d_p\) be the chosen pivot of these differences. Write \(y_i=d_i-d_p=r_i\cdot x\). For any angle \(\theta\), put \(v_i=(-1)^i e^{i(t^*_{J_i}+\theta)}\). Closure gives
\displaymathblock{SINE-20}{9}{
\sum_i \Re(v_i e^{iy_i})=0.
}
Each summand is bounded above by \(\Re v_i-(\Im v_i)y_i+E_i y_i^2\), where for \(|y_i|\le b_i\)
\displaymathblock{SINE-21}{}{
E_i=\min\left\{\frac12,-\frac{\Re v_i}{2}
+\frac{|\Im v_i|b_i}{6}+\frac{(\Re v_i)_+ b_i^2}{24}\right\}.
}
This follows from Taylor's theorem and \(0\le \cos y-1+y^2/2\le y^4/24\). To bound \(|d_i-d_j|\) set \(l=|i-j|\). The angle of the \(l\) intervening blocks lies between
\(\pi\max(0,1-(h-l)/3)\) and \(\pi\min(1,l/3)\). Use the larger endpoint deviation from the reference angle, then average the bounds for a mean pivot. Add any nonnegative multiple of the right hand upper bound in \equationlink{SINE}{9}{SINE-20} to \equationlink{SINE}{7}{SINE-18}, accounting for its constant, linear and quadratic terms. The data use \(\theta=a\pi/6\) for integers \(a\).

For a losing graph at order ten, let \(\mu_0=22469/100000\) and \(F_0=(\mu_0+n\log n-n(n-1)\log2)/2\). It suffices to check
\displaymathblock{SINE-22}{10}{
\begin{pmatrix}B^\top M B&-B^\top g/2\\
-g^\top B/2 & F_0-c\end{pmatrix}\succ0,
}
where \(B\) has columns spanning gap changes with total zero. At \(h=3\) also fix the three block sums. Indeed \equationlink{SINE}{7}{SINE-18}, after the final costs have been put into \(M\), gives \(F<F_0\) on that whole graph.

For the winning graph take a rigorously enclosed closed stationary reference and use \(r=1\) everywhere with no displacement of the quadratic lower bound and no direct zero bound on noncontacts. Thus \equationlink{SINE}{7}{SINE-18} attains equality there. The differential \(g\) restricted to the closure manifold vanishes there, since \equationlink{SINE}{5}{SINE-14} has first-order agreement for every representation used. The transfer errors and the quadratic estimates vanish to second order. In the variables \(t_1,\ldots,t_{n-1}\) the closure derivative has rank two because any two distinct nonzero corner indices give independent unit vectors. Thus, on the space of changes with total gap zero, the linear part can be written as
\displaymathblock{SINE-23}{}{
g\cdot x=\Re\left[\beta\sum_j(-i) A_j u_j^*(t_j-t_j^*)\right]
}
where the real part applies to the \textbf{whole product}. Solve the two real equations in \(\beta\) given by \(j=J_1,J_2\), with left sides \(g_{j-1}-g_j\), using the enclosure of the stationary point. By \equationlink{SINE}{2}{SINE-4} at both configurations and the exponential Taylor remainder, this linear expression is at most
\displaymathblock{SINE-24}{}{
\frac{|\beta|}{2}\sum_{j:A_j\ne0}(t_j-t_j^*)^2 .
}
Deduct the corresponding matrix from \(M\) and check
\displaymathblock{SINE-25}{11}{
B^\top M B\succ0.
}
It proves the \textbf{strict global bound on the whole winning graph} away from \(q^*\).

\subsection{Certificate specification and evidence}\label{sec-SINE-10}

The data are integer JSON. Each graph row contains the list of block sizes, a positive denominator \(\text{\ttfamily den}\), numerators of \(t_1^*,\ldots,t_{n-1}^*\), and a list of weights. At \(h=3\) use the exact corner angles \(j\pi/3\) instead of their tabulated approximations. In the winning graph the row gives a seed for the enclosure in \sectionlink{SINE}{7}{sec-SINE-11}. In each record the first integer is the numerator of a positive weight with the same denominator. The remaining entries are as follows.

\begin{itemize}
\item \(A\) has a boundary start \(i\), a number \(k\) of edges, \(100r\) and the zero-based index of the permutation of missing intervals, in lexicographic order from the arc start, to use in \equationlink{SINE}{3}{SINE-9}.
\item \(B\) has \(i\), \(k\), \(100r\) and the two slot ranges in \equationlink{SINE}{4}{SINE-10}.
\item \(Q\) has \(i\) and \(k\) followed by the numerator and positive denominator of the multiple of \(A\).
\item \(F\) has \(i\) and \(k\) and uses only \(\log d\le0\).
\item \(T\) has the three slot sets \(K,X,Y\) for a transfer in \sectionlink{SINE}{4}{sec-SINE-8}.
\item \(Z\) has the slot set \(K\) and the integer \(j\) for a displaced quadratic bound with \(z=jS_K^*/100\).
\item \(C\) has the pivot index (\(h\) means average) and \(a\) for \equationlink{SINE}{9}{SINE-20}.
\end{itemize}

Each label or slot index starts at zero. The verifier enumerates the graph lists independently, by all masks of \(n-1\) breaks of \(n\) into positive parts and dihedral reduction. It checks the pairs, unit relations and required angular orders by integer operations. The total coefficients of the bounds on each noncontact must be exactly one. For the winning case every noncontact uses only a first-order tight bound, and all added contact estimates are also tight to first order. The verifier works with Arb real and complex balls at 200-bit precision. Its positive definiteness test is elimination with positive pivots after subtracting \(10^{-6}\) times the identity in the displayed basis. The gap basis uses differences of coordinate unit vectors from the last unit vector, or from the last unit vector in each block if \(h=3\). The code verifies the winning correction \(|\beta|<10^{-6}\) and uses its actual upper bound, about \(8.28\cdot10^{-11}\), in \equationlink{SINE}{11}{SINE-25}.

For the ten-point file the graph count is 33. The totals are 984 uses of \(A\), 284 of \(B\), 40 of \(C\), 489 of \(T\) and 18 of \(F\).

\subsection{Exact stationary root and conclusion}\label{sec-SINE-11}

The winning graph has
\displaymathblock{SINE-26}{}{
c=(1,1,2,1,1,2,2).
}
Use \equationlink{SINE}{2}{SINE-4} and the site formulas in \sectionlink{SINE}{1}{sec-SINE-2}, continuing those formulas off closure by the indicated successive sums. Write every noncontact difference in a fixed orientation as \(D_e=\sum b_{ej}u_j\). Use its derivative ratios \(r_{ej}=b_{ej}u_j/D_e\). In the pinned coordinates solve \equationlink{SINE}{2}{SINE-4} and
\displaymathblock{SINE-27}{12}{
-\Im\left(\sum_e r_{ej}-\lambda A_j u_j\right)=0
\quad(1\le j<n),\qquad
\lambda=\lambda_1-i\lambda_2 .
}
These are precisely the two closure equations and the stationarity equations for the unordered log objective on closure. The reference is obtained as follows. Start at the decimal input angles and estimate the two real multiplier variables using the equations at \(J_1,J_2\). Refine by three ordinary Newton iterations, taking dyadic ball midpoints each time. Denote the last point by \(y\). Use the closed cube of sup radius \(10^{-36}\) about \(y\). The verifier supplies an exact dyadic specification of the center at its stated arithmetic precision and proves existence and uniqueness in this cube.

Indeed let \(f\) be this system, \(J\) its Jacobian and \(D=J(y)^{-1}\). The code checks
\displaymathblock{SINE-28}{}{
\|D f(y)\|_\infty<10^{-37},\qquad
\sup_{\text{cube}}\|I-DJ\|_{\infty\to\infty}<1/10 .
}
The Jacobian of the nine angle equations in the angle variables is the real part of
\(\sum_e r_e r_e^\top-\operatorname{diag}(\sum_e r_e-\lambda A u)\)
on those coordinates. The other two columns are \(\Im(Au),-\Re(Au)\), and the last two rows differentiate closure. Thus the Newton map with \(D\) fixed maps the cube into itself and is a contraction. The enclosed solution has all turns positive and all noncontact distances strictly between zero and one. Its \(\mu\) in \equationlink{SINE}{1}{SINE-2} is strictly above \(\mu_0\). The numerical starting point and the Newton iterations construct the cube only. All claims about it are verified afresh by interval arithmetic.

The exact value is \(2^{90}\prod_{e\ {\rm noncontact}}|D_e|^2\) evaluated at this root. For identification, its angles starting after zero are approximately
\displaymathblock{SINE-29}{}{
\begin{aligned}
&0.296730079060564,\quad 0.631749726001694,\quad 0.925079855549305,\\
&1.218409985096917,\quad 1.553429632038047,\quad 1.850159711098611,\\
&2.173183393848258,\quad 2.495876182344202,\quad 2.818568970840147 .
\end{aligned}
}
By \equationlink{SINE}{10}{SINE-22} every other graph is strictly worse. By \equationlink{SINE}{11}{SINE-25} every different angle list on this graph in the canonical orientation is strictly worse as well. These angle data reconstruct all positions up to isometry. The cycle with these attached leaves has a reversal preserving the attachment pattern. Reflecting and relabeling by that reversal gives another optimizer with the same oriented pattern, hence the same normalized configuration. The resulting nonidentity orientation-reversing isometry of the finite set is a reflection. This proves the theorem.

\subsection{The fourteen-point maximum}\label{sec-SINE-12}

\begin{prop}\label{p:fourteen} At \(n=14\) the unique maximizer up to isometry and labeling has an eleven-cycle of diameters with three leaves. Between successive attachment sites the path lengths along the cycle are \(5,3,3\). There is a reflection, and the ordered product at diameter two satisfies
\displaymathblock{SINE-30}{}{
\begin{aligned}
|\log(M_{14}/14^{14})-0.23589097319761237642144226186948|&<3\cdot10^{-32},\\
|M_{14}-14068203682041483.1114060247209934|&<2\cdot10^{-16}.
\end{aligned}
}\end{prop}

Use the proof of \S\S\ref{sec-SINE-2}--\ref{sec-SINE-11} at \(n\) equal to 14 with thirteen variable angles in \equationlink{SINE}{12}{SINE-27}, \(\mu_0=23588/100000\), and the winning list
\displaymathblock{SINE-31}{}{
(1,1,1,1,2,1,1,2,1,1,2).
}
The exact maximum is \(2^{182}\prod_{e\ {\rm noncontact}} |D_e|^2\) at the unique root of \equationlink{SINE}{12}{SINE-27} in the certified cube determined by the winning row. For identification, its first three nonzero angles are approximately \(0.225719546375809,\ 0.449973812151338,\ 0.674228077926868\). The dihedral reversal of the pattern gives a reflection by the same uniqueness argument as for ten. The unique path of length five precludes an additional rotation.

The independent numerical proof uses \filelink{verify_sine.py}{\code{verify\_sine.py}} with \filelink{sine14.json}{\code{sine14.json}}.
The \filelink{proof-2106.log}{verification log} records all 324 dihedral graph classes, 20510 \(A\) terms, 4475 \(B\), 396 \(C\), 10617 \(T\), 691 \(F\), 5562 \(Z\) and 1051 \(Q\). In particular the script checks that every noncontact coefficient sum is exactly one, and on the winning row there is no \(F\) or \(Z\) and every \(A\) or \(B\) term has \(r=1\). A \(Q\) term is automatically tangent on the closed reference. The closure correction is below \(1.04\cdot10^{-10}\).

The result is a direct application of the quadratic comparison on each graph, with the new smooth cosine bound \(Q\) handling some chords whose insertion estimates were too costly.

\subsection{Independent base cases and the triangular chamber}\label{sec-SINE-13}

The same proof and verifier now also cover the previously known maxima at six and eight. This tests the triangular winning chamber, including a constraint that simplifies there. The four and eleven graph classes use respectively
\displaymathblock{SINE-32}{}{
(n,c,\mu_0)=(6,(2,2,2),27066/100000),
\quad (8,(1,1,2,2,2),22351/100000).
}
Use \equationlink{SINE}{12}{SINE-27} on the \(n-1\) free angles and the corresponding winning row in \filelink{sine6.json}{\code{sine6.json}} or \filelink{sine8.json}{\code{sine8.json}}. For a triangular winner \(t_{J_1}=\pi/3,\ t_{J_2}=2\pi/3\) by closure and monotonicity. Every allowed displacement of the \(q\) gaps has sum zero on each of the three blocks. Thus \textbf{the exact linear term already vanishes on the whole affine chamber} by the first-order stationarity argument. The extra closure-curvature payment is identically zero, regardless of the magnitude of the two coefficients representing that linear term. The verifier checks the cumulative sums on the block basis, then uses zero correction in this case alone. In the other winning chambers it checks the original correction bound.

At six symmetry and uniqueness force the leaves to be the three arc midpoints. There are six unit distances, six with square \(2-\sqrt3\) and three with square \(2(2-\sqrt3)\). Hence \(M_6=2^{33}(2-\sqrt3)^9\). At eight the exact answer is \(2^{56}\) times the product of the nonedge squared distances at the enclosed stationary point. Its normalized log is \(0.223520960260768526178067509028407\ldots\).

The program \filelink{verify_even.py}{\code{verify\_even.py}} checks every even order from 6 to 14. All 473 graphs passed in \filelink{proof-2106.log}{the verification record}. The graph counting, exact winner tangencies, stationary enclosures and uniqueness tests share the same code for all five orders. These cases require no appeal to earlier computer-assisted proofs.

\subsection{The five winning lists in the common labeling}\label{sec-SINE-14}

For completeness the order-twelve input in \filelink{verify_even.py}{\code{verify\_even.py}} is
\displaymathblock{SINE-33}{}{
(n,c,\mu_0)=(12,(1,1,2,1,1,2,1,1,2),25473/100000).
}
It uses the same verification as \sectionlink{SINE}{7}{sec-SINE-11} with eleven free angles and the data \filelink{sine12.json}{\code{sine12.json}}. The root procedure there and inequalities \equationlink{SINE}{10}{SINE-22} and \equationlink{SINE}{11}{SINE-25} prove existence and strict uniqueness in the normalized chamber. The separate scalar equation for this case is optional.

Here is the explicit correspondence of all five winning lists with \chapterref{ROOT} and \chapterref{CORE}. In the walk of \sectionlink{CORE}{1}{sec-CORE-1}, starting at an oriented opposite pair, a plus slot advances source then target, a minus slot target then source. Thus there are two consecutive advances of the same label exactly at sign changes. There is never a block longer than two. Between changes separated by \(r\) slots, the two blocks of length two have \(2r-2\) singleton blocks between them. For the three balanced lengths \(b,m-2b,b\) of \chapterref{ROOT} these are precisely the five winning lists \(c\) above, up to the choice of start and direction. Conversely the ordered sequence of blocks reconstructs the full list of advances once the starting label to advance is specified. The other choice is obtained by going to the antipodal half-turn because there are an odd number of blocks. This fixes the contact pattern in cyclic labeling, including all the opposite pairs. In comparing two optimizers with the same labeled pattern one may start at the very same labeled contact in both, using the same reindexing and any required reversal for both. Their normalized ordered gap lists coincide by \equationlink{SINE}{11}{SINE-25}. Undoing this common choice proves uniqueness at fixed cyclic labels up to translation and rotation.

\section{The first two values of the quadratic form on signs}\label{sec:BOX}
\phantomsection\label{sec-BOX-1}
We next consider the discrete problem that governs the choice of
diameters once opposite vertices have been paired. In this problem
the signs are the only variables. To transfer the answer to polygons
we shall need to distinguish the \emph{second} value from both the
first and the third.

We use the quadratic form of Hu~\cite{Hu}. Write \(n=2m\), \(a=\pi/n\), \(b=2a\), \(A_n=n\tan(a/2)\), \(A=\pi/2\). Let the real signs satisfy \(\sigma_{j+m}=-\sigma_j\) and put \(f=A_n\sigma\). The self-adjoint operator \(T_n\) on the cyclic grid has multipliers
\displaymathblock{BOX-1}{}{
\gamma_l=\frac{(l-1)(n-l-1)\sin^2 a}{n\sin((l-1)a)\sin((l+1)a)}
\quad(l=3,5,\ldots,n-3),
}
zero elsewhere. Define the energy and kernel by
\displaymathblock{BOX-2}{}{
V(f)=\tfrac12\langle f,T_n f\rangle,\qquad
K_n(j)=\tfrac12\sum_{l=0}^{n-1}\gamma_l\cos(blj),\qquad
(T_n f)_j=\frac2n\sum_k K_n(j-k) f_k .
}
Brackets are normalized means. Let \(B_n\) be the maximum over signs. It is also the maximum on the full antiperiodic box \(|f|\le A_n\) by convexity. At \(n\ge6\) every maximum on the box is a sign word, since each independent coordinate has strictly positive second derivative.

\begin{theorem}[The two highest sign energies]\label{th:signs} For every even \(n\ge6\), \(B_n\) is attained exactly by the balanced words. In one half-period starting at a transition their sign runs have three positive lengths summing to \(m\) and differing by at most one. Up to cyclic shift and reflection they form one class. The same conventions are used for the runner-up.

\begin{itemize}
\item At every even \(n\ge16\), the second-best sign word has three run lengths with largest minus smallest exactly two. This determines the three lengths up to permutation. Put \(h=\lfloor (m+1)/3\rfloor\). The gap is exactly
\displaymathblock{BOX-3}{1}{
\frac{D_n}{n^2},\qquad D_n=-32 A_n^2 K_n(h),\qquad 8<D_n<13.
}
\item At every even \(n\ge18\), these are the only two classes within \(13/n^2\) of the maximum.
\item For \(n=6,8,10,12,14\), respectively, the second-best lists are \((3),\allowbreak(4),\allowbreak(1,1,1,1,1),\allowbreak(1,1,1,1,2),\allowbreak(1,1,1,2,2)\), including reversals and cyclic shifts. The gap exceeds \(8/n^2\) except at 10, where it lies between \(1.20037/n^2\) and \(1.20039/n^2\). At \(n=4\) the energy is identically zero.
\end{itemize}\end{theorem}

This theorem concerns the finite model. The comparison with the actual planar product requires additional geometric control, as in \chapterref{FROZEN} and \chapterref{SECANT}. It extends the large-\(n\) finite selection of \href{https://github.com/Rogerhu12/Erdos1045/blob/278303faeaad3d74b9e6eac8a82e2fe51e390a28/paper/Erdos1045.tex}{Hu} and uses his six-arc argument and moves. The proof adds a grid-specific support test, a uniform alias estimate and a sharp enough separation to determine the runner-up. Numerical constants in the proof are rational bounds. The only finite checks are integer computations in \filelink{finite_box.py}{\code{finite\_box.py}}, \filelink{box_tail.py}{\code{box\_tail.py}} and \filelink{sign_constants.py}{\code{sign\_constants.py}}.

\subsection{A localization criterion on the grid}\label{sec-BOX-2}

Assume for now \(n\ge30\) and
\displaymathblock{BOX-4}{2}{
B_n-V(A_n\sigma)\le13/n^2.
}
Use edge positions \(\mu_j=(j+1/2)b\), and hats for Fourier coefficients at these positions. Choose the phase \(\phi\) of the third harmonic so that the projection on \(\cos(3t-\phi)\) is \(R=|\widehat f_3|\), with zero projection on the sine. In particular, the real and imaginary parts in the following comparisons are taken after that phase choice.

We will prove that
\displaymathblock{BOX-5}{3}{
\sigma_j=\operatorname{sgn}\cos(3\mu_j-\phi)
\quad\text{at all sites of distance at least }\pi/24
\text{ from the six zeros of the cosine}.
}
Here distance is in \(t\), not in \(3t\). Put
\displaymathblock{BOX-6}{}{
J_n(p,q)=A_n\,n^{-1}\sum_j
|p\cos(3bj)+q\sin(3bj)-2K_n(j)|,\quad
\zeta=\frac{4A_n K_n(0)}n-\frac{13}{4n A_n}.
}
For a site at phase angle \(\theta=3\mu_j-\phi\) the potential obeys
\displaymathblock{BOX-7}{}{
(T_nf)_j\ge R(p\cos\theta+q\sin\theta)-J_n(p,q).
}
This follows by expanding the convolution and the two Fourier pairings. The value of \(J_n\) is unchanged when \(q\) changes sign. Reversing the whole sign word handles the negative cosine.

If \(\sigma_j=-1\), flipping the slot and its antipode gains exactly \(4 A_n(T_nf)_j/n+16 A_n^2 K_n(0)/n^2\). Thus \equationlink{BOX}{2}{BOX-4} implies \((T_nf)_j\le-\zeta\) at this site. For \equationlink{BOX}{3}{BOX-5} it suffices to have
\displaymathblock{BOX-8}{4}{
R>\max_{i=1,2}\frac{J_n(p_i,q_i)-\zeta}{t_i} .
}
Here \(p_i\cos\theta+q_i\sin\theta\ge t_i\) on \([0,\pi/4]\) for \(i=1\) and on \([\pi/4,3\pi/8]\) for \(i=2\). The endpoints suffice by concavity. The following choices work in the finite check.
\displaymathblock{BOX-9}{}{
\begin{array}{c|cc}
& (p_1,q_1,t_1)&(p_2,q_2,t_2)\\\hline
30\le n<80&(0.5,0.23,0.5)&(0.45,0.37,0.5139)\\
80\le n<4096&(1,0.5,1)&(1,1,1.3065)
\end{array}
}
At larger orders we use the continuous version of the support test with an explicit error.

\minorhead{sec-BOX-3}{Concentration bounds for the third harmonic}

Write \(F(t)=A\sigma_j\) on the cell \([jb,(j+1)b)\) and \(C_l=2l A_n/(n\sin(la))\) for \(1\le l\le m\). By integration \(|\widehat f_l|=C_l|\widehat F(l)|\). Put
\displaymathblock{BOX-10}{}{
r=R/C_3,\qquad d=1-r,\qquad c=|\widehat F(1)|.
}
All continuous coefficients have modulus at most one by projection on a phase-shifted cosine. We use two inequalities from Hu's third-harmonic argument.
\displaymathblock{BOX-11}{5}{
d\ge c^2-c^3/3,\qquad
|\widehat F(5)|,\ |\widehat F(7)|\le c+2d.
}
Indeed after translation take \(\widehat F(3)=r\). The real part of \(\sum_{p>0}\widehat F(p)z^p\) is in \((-\pi/4,\pi/4)\) on the disk by Poisson extension. Its tangent is an odd disk map, hence \(z\varphi(z^2)\) for a disk map \(\varphi\) by Schwarz's lemma. Schwarz--Pick bounds the cubic coefficient by \(1-c^2\), proving the first inequality. Multiply \((A\operatorname{sgn}\cos3t-F)\cos3t\ge0\), of mean \(d\), by \(e^{-4it}\) and \(e^{-2it}\) to get the other two. If \(d\le4/25\) then \(c^2\le3d/2\le0.24\), hence \(c<1/2\) and \(c^2\le6d/5\).

The \(\gamma_l\) decrease on positive odd \(3\le l\le m\). In fact \(\gamma_l\) is proportional to the product of \(x/\sin(ax)\) at \(x=l-1,n-l-1\), and the logarithm of this function is convex. Parseval, with half weight on the possible middle mode, yields
\displaymathblock{BOX-12}{6}{
V(f)\le U(r):=\gamma_5 A_n^2/2+(\gamma_3-\gamma_5)C_3^2r^2.
}
Costing frequencies from 9 onward at \(\gamma_9\), and using \equationlink{BOX}{5}{BOX-11}, also gives
\displaymathblock{BOX-13}{7}{
\begin{aligned}
V(f)&\le\gamma_9 A_n^2/2+(\gamma_3-\gamma_9)C_3^2(1-d)^2
+(H-I)c^2+4Hcd+4Hd^2,\\
H&=(\gamma_5-\gamma_9)C_5^2+(\gamma_7-\gamma_9)C_7^2,\qquad I=\gamma_9 C_1^2 .
\end{aligned}
}
In this section \(H\) and \(I\) are scalar prices.

\minorhead{sec-BOX-4}{Using the criterion through 4094}

Let \(V_0\) be the balanced trial value and let \(r_*\) be an upper bound on the right side of \equationlink{BOX}{4}{BOX-8} divided by \(C_3\). The script verifies that \(r\le r_*\) would give \(V(f)<V_0-13/n^2\). First try \equationlink{BOX}{6}{BOX-12} at \(r_*\). If that test is inconclusive, \equationlink{BOX}{6}{BOX-12} at \(21/25\) deals with \(r\le21/25\). For \(1-r_*\le d\le4/25\), the right side of \equationlink{BOX}{7}{BOX-13} is increasing in \(c\) up to \(\sqrt{6d/5}\) when
\displaymathblock{BOX-14}{}{
I\le H\quad\text{or}\quad 4H^2(1-r_*)\ge(6/5)(I-H)^2.
}
Use this test with the upper coefficient \(H\) and lower coefficient \(I\). After substitution the resulting bound is convex in \(d\), as is seen by expanding the linear, quadratic and \(d^{3/2}\) terms. The two endpoints suffice. \sectionlink{BOX}{5}{sec-BOX-12} gives the full verification details.

\subsection{\texorpdfstring{Localization for \(n\ge4096\)}{Localization for n >= 4096}}\label{sec-BOX-5}

\minorhead{sec-BOX-6}{A useful multiplier bound}

For \(\operatorname{sinc} x=\sin x/x\) put
\displaymathblock{BOX-15}{}{
S(p)=\frac{\operatorname{sinc}^2 a}{\operatorname{sinc}((p-1)a)\operatorname{sinc}((p+1)a)} ,
\qquad \gamma_p=\left(\frac1{p+1}-\frac1n\right) S(p)
}
on the positive odd frequencies at least three up to \(m\). For \(0\le x=p/n\le1/2\) we have
\displaymathblock{BOX-16}{8}{
3.28 x^2\le S(p)-1\le6x^2,\qquad
(S(p)-1)/p^2\ \text{nondecreasing for }p>0.
}
Indeed the series of \(-\log\operatorname{sinc} t\) at zero has positive even coefficients, starting at \(t^2/6\). To see it write \(1/t-\cot t=\sum_{k\ge1}a_k t^{2k-1}\). Then \((2k+1)a_k=\mathbf1_{k=1}+\sum_{i+j=k}a_i a_j\) by differentiation. The series converges for \(|t|<\pi\). In \(\log S\) the constant cancels and the other coefficients in \(p^2\) are nonnegative. The first one is at least \(a^2/3\). Exponentiate and use \(S(m)<2.5\) from the exact sine formula. In particular the four multipliers at 3, 5, 7 and 9 are bounded above by \(1/(p+1)\).

\minorhead{sec-BOX-7}{Energy of a balanced trial}

If a word has three runs of lengths \(r_i\) in a half-period, transform the six jumps to obtain
\displaymathblock{BOX-17}{9}{
|\widehat f_p|^2=\frac{4 A_n^2}{n^2\sin^2(pa)}
\left(3-2\sum_{i=1}^3\cos(bpr_i)\right)
\qquad (p\text{ odd}).
}
In detail, the transform of the forward difference has modulus \(4A_n/n\) times \(|1-e^{-ibpr_1}+e^{-ibp(r_1+r_2)}|\). Divide by \(2|\sin(pa)|\) and use \(r_1+r_2=m-r_3\).

For the balanced list, \(\sum_i(r_i-n/6)^2\le2/3\), so at \(p=3j\), \(j\) odd from 1 to 17, the parentheses are at least \(9-27p^2/n^2\). Consequently
\displaymathblock{BOX-18}{10}{
V_0\ge\sum_{j=1,3,\ldots,17}\frac1{j^2(3j+1)}
-\frac{1.234}{n}-\frac{27}{n^2},
\qquad V_0-13/n^2>0.2652 .
}
Here \(\gamma_p\ge1/(p+1)-1/n\), \(\sum_{j=1,3,\ldots,17}1/(3j+1)<1\) and \(\sum_{j\ {\rm odd}>0}1/j^2=\pi^2/8\).

In \equationlink{BOX}{6}{BOX-12} and \equationlink{BOX}{7}{BOX-13} we may first replace the multipliers by the upper bounds \(1/(p+1)\) at \(p=3,5,7,9\), charging all higher ones at \(1/10\) in \equationlink{BOX}{7}{BOX-13}. This increases the prices on the nonnegative squared Fourier coefficients before applying Parseval. We have \(1\le C_l^2<1.00002\) for \(1\le l\le7\), \(A_n^2/2<\pi^2/8+0.000001\). Thus \equationlink{BOX}{6}{BOX-12} gives \(V(f)<0.2645\) at \(r\le21/25\). On \(1/20\le d\le4/25\), \equationlink{BOX}{7}{BOX-13} gives
\displaymathblock{BOX-19}{}{
V(f)\le0.00002+\frac{\pi^2}{80}
+\frac3{20}(1-d)^2-\frac{c^2}{120}+\frac{11}{30}(cd+d^2).
}
This increases in \(c\) up to \(\sqrt{6d/5}\). Substitution gives a convex upper bound below \(0.264\) at the two endpoints. It follows from \equationlink{BOX}{2}{BOX-4}, \equationlink{BOX}{10}{BOX-18} that \(r>0.95\).

\minorhead{sec-BOX-8}{Comparing the potentials at grid midpoints}

Let \(T\) be the continuous operator with multipliers \(1/(|p|+1)\) at odd \(|p|\ge3\), and zero elsewhere. We claim
\displaymathblock{BOX-20}{11}{
\max_j |(T_nf)_j-(TF)(\mu_j)|<0.025 .
}
The expression for the latter at grid midpoints is a multiplier on the discrete coefficients, with eigenvalue
\displaymathblock{BOX-21}{}{
\widetilde\gamma_p=
\frac{A}{A_n}\sum_{\substack{k\in\mathbb Z\\|p+kn|\ge3}}
\frac{\operatorname{sinc}((p+kn)a)}{|p+kn|+1}
}
at each odd frequency \(p\), \(1\le p\le m\), and by even reflection at the remaining odd frequencies. In fact the midpoint factor \((-1)^k\) from the basis cancels the same factor in the Fourier coefficient, leaving the sign of the sinc itself. Absolute convergence allows regrouping, including the possible self-paired mode.

Write \(x=p/n,\ \delta=1/n,\ \alpha=A/A_n\). In \(n\widetilde\gamma_p\), the terms \(k\ne0\) together are nonnegative and contribute at most
\displaymathblock{BOX-22}{12}{
\frac{\sin(\pi x)}{\pi}\left(\frac1{(1-x)^2}-\frac1{(1+x)^2}\right)
=\frac{4x^2\operatorname{sinc}(\pi x)}{(1-x^2)^2}\le5x^2.
}
Indeed pair \(k=\pm j\) for \(j\ge1\). Apart from a common positive factor the terms alternate, starting positive, with magnitudes given by the differences of \(1/(t(t+\delta))\) at \(t=j-x,j+x\). These decrease by convexity and are bounded above by the differences for \(\delta=0\) by integration of the derivatives. The last bound in \equationlink{BOX}{12}{BOX-22} uses \(\operatorname{sinc}(\pi x)\le1-1.4x^2\) from the sine series. This treats \(p=1\) already.

For \(p\ge3\), subtract the \(k=0\) term from \(n\gamma_p\), calling the result \(M\). Then
\displaymathblock{BOX-23}{}{
M+1=\frac{(1-x-\delta)(S(p)-1)+1-\alpha\operatorname{sinc}(\pi x)}{x+\delta}.
}
By \equationlink{BOX}{8}{BOX-16}, \(0\le1-\alpha\le a^2\) and the sine series,
\displaymathblock{BOX-24}{}{
6x^2\le M+1\le (6(1-x)+1.645)x+\pi^2/n <2.4 .
}
For the lower estimate use \((3.28(1/2-\delta)+1.4)/(1/2+\delta)>6\). These estimates and \equationlink{BOX}{12}{BOX-22} imply \(|\gamma_p-\widetilde\gamma_p|\le1.4/n\). Cauchy--Schwarz over the \(n/2\) odd indices gives \equationlink{BOX}{11}{BOX-20}, since \(1.4 A_n/\sqrt{2n}<0.025\).

\minorhead{sec-BOX-9}{Conclusion of localization}

The continuous support estimates from \sectionlink{CORE}{6}{sec-CORE-6} are
\displaymathblock{BOX-25}{}{
\begin{gathered}
A\langle|\cos(3t)+u\sin(3t)-2K(t)|\rangle
<\begin{cases}0.9&u=1/2,\\1.2075&u=1,\end{cases}\\[2pt]
K(t)=-\tfrac12\cos t(1+\log(2\sin t))+
\tfrac12(\pi/2-t)\sin t\quad (0<t<\pi).
\end{gathered}
}
Here \(K\) extends evenly and antiperiodically, with convolution \(TF=2K*F\) for normalized circle measure. The second bound uses the actual verified upper value \(1.20743777\) in \filelink{sign_constants.py}{\code{sign\_constants.py}}. As in \sectionlink{BOX}{1}{sec-BOX-2}, project on \(\cos(3t-\phi)\) and use these two support functions. The phase is the same since \(C_3>0\). At the prescribed positive sites the continuous potential is at least
\(\min(0.95-0.9,\,0.95\cdot1.3065-1.2075)\).
Thus the discrete potential is greater than \(0.008\) there by \equationlink{BOX}{11}{BOX-20}. Flipping a wrong sign would gain more than \(4A_n\cdot0.008/n>13/n^2\). Negating the word deals with the other sites. This establishes \equationlink{BOX}{3}{BOX-5}.

\subsection{Kernel inequalities}\label{sec-BOX-10}

The precise ranges needed for \(n\ge30\) are
\displaymathblock{BOX-26}{13}{
\begin{array}{ll}
0\le j<n/24 &:K_n(j)>0,\ \text{strictly decreasing},\\
n/8<j<5n/24 &:K_n(j)<-0.083,\ \text{strictly increasing},\\
h=\lfloor(m+1)/3\rfloor &:8<-32 A_n^2 K_n(h)<13 .
\end{array}
}
For \(30\le n<4096\) these are verified directly in \sectionlink{BOX}{5}{sec-BOX-12}. We treat \(n\ge4096\).

At grid points \(t=bj\) strictly between 0 and \(\pi\) one has
\displaymathblock{BOX-27}{14}{
|K_n(j)-K(t)|\le\frac{3.5}{n\sin t}.
}
Use the odd cosine series of \(K\), which has coefficients \(1/(p+1)\) for odd \(p\ge3\). The coefficient difference up to but excluding \(m\) is
\displaymathblock{BOX-28}{}{
-1/n+(S(p)-1)\left(\frac1{p+1}-\frac1n\right).
}
It increases and lies between \(-1/n\) and \(0.5/n\). Indeed in the second term the factor \((S(p)-1)/p^2\) is nondecreasing by \equationlink{BOX}{8}{BOX-16}, and \(F(p)=p^2(1/(p+1)-1/n)\) increases on the integers from 3 through \(m\). In fact \(F'(p)=1-1/(p+1)^2-2p/n\) is concave and positive at 3 and \(m-1\), while \(F(m)-F(m-1)=1/n-1/(m(m+1))>0\). The upper bound uses \(6x^2(1/(x+\delta)-1)\le1.5\) with \(x=p/n\), \(\delta=1/n\). The tail from just beyond \(m\) has coefficients \(-1/(p+1)\), increasing to zero. For odd \(m\) the coefficient at \(m\) is halfway between the two expressions at \(m\). The total variation, including the initial jump from zero, is at most \((1+1.5+2.5+2)/n\). Multiplying the exponential series by \(1-e^{2it}\) proves \equationlink{BOX}{14}{BOX-27}.

Use Hu's kernel identities, derived in \sectionlink{CORE}{6}{sec-CORE-6}.
\displaymathblock{BOX-29}{15}{
\begin{aligned}
K_n(j+1)-2\cos b\,K_n(j)+K_n(j-1)
&=2\sin^2 a\,\frac{\cos(bj)}{\sin^2(bj)},\\
\cos(bj)K_n(j+1)-\cos(b(j+1))K_n(j)
&=-2\sin^2 a \sum_{s=j+1}^{\lfloor (m-1)/2\rfloor}\cot^2(bs).
\end{aligned}
}
The first holds for \(1\le j<m\). The second holds up to the indicated upper index, starting at zero. The ratio \(K_n(j)/\cos(bj)\) decreases before the quarter turn. At the last near index in \equationlink{BOX}{13}{BOX-26}, \(t\in[\pi/12-b,\pi/12]\) and \(K(t)>0.0044\), so \equationlink{BOX}{14}{BOX-27} gives positivity. The ratio inequality propagates it and strict decrease back through zero.

At the first far index, \(t\in[\pi/4,\pi/4+b]\), so \equationlink{BOX}{14}{BOX-27} gives \(K_n(j)<-0.19\). It stays negative to the quarter turn by the ratio inequality. At this first index
\displaymathblock{BOX-30}{}{
2\sin^2 a\sum_{s=j+1}^{\lfloor(m-1)/2\rfloor}\cot^2(bs)
\le \tfrac b2\int_{\pi/4}^{\pi/2}\cot^2 t\,dt
=\tfrac b2(1-\pi/4).
}
Since \(\cos t-\cos(t+b)\ge b\sin t\), \equationlink{BOX}{15}{BOX-29} gives \(K_n(j+1)>K_n(j)\). The first recurrence in \equationlink{BOX}{15}{BOX-29} implies positive ordinary second differences throughout the negative range before the quarter turn. The last far index has \(t\in[5\pi/12-b,5\pi/12]\) and \(K(t)<-0.087\). Thus \equationlink{BOX}{14}{BOX-27} proves the desired upper bound. For \(h\) use \(|bh-\pi/3|\le b/3\) in \equationlink{BOX}{14}{BOX-27}. The few continuous kernel comparisons here are enclosed by \filelink{box_tail.py}{\code{box\_tail.py}}.

\subsection{Exactly two classes near the top}\label{sec-BOX-11}

Use the six open arcs of radius \(\pi/24\) about the zeros in \equationlink{BOX}{3}{BOX-5}. On the complementary intervals all signs are fixed. The following argument keeps track of the exact grid endpoints in Hu's interval move.

Fix a descending arc \(I\), where the desired signs change from positive to negative. Replace its amplitudes by \(-A_n\) and those on the opposite arc by \(+A_n\), calling the new field \(g\). Let \(E\) be the set of indices in \(I\) which originally had positive signs. Then
\displaymathblock{BOX-31}{}{
V(f)=V(g)+\frac{4 A_n}n\sum_{j\in E}(T_ng)_j+
\frac{16 A_n^2}{n^2}\sum_{i,j\in E}K_n(i-j).
}
For consecutive \(j,j+1\in I\),
\displaymathblock{BOX-32}{}{
(T_ng)_{j+1}-(T_ng)_j=
\frac4n\sum_{s\text{ in a half-period}} K_n(j-s)(g_{s+1}-g_s).
}
A half-period can be chosen to contain the three neighboring transitions, cutting in the constant regions. The background descent occurs immediately before \(I\). Its kernel argument in absolute value is at most the number of slots in \(I\) minus one, hence strictly less than \(n/24\). Its contribution is nonpositive. The two neighboring ascending transitions have all differences supported on the index just before their arc through the last index of that arc. For \(n\ge30\) every such arc has at least one slot since \(n/24>1\). The distances between the relevant indices \(j\) and \(s\) lie strictly between \(n/8\) and \(5n/24\). For instance on the right, \(s+1\) at the first possible difference and \(j+1\) both lie in their open arcs, as do \(s\) at the last difference and \(j\). On the left the same bounds follow interchanging the two arcs.

On each ascending transition the kernel weights are monotone and at most \(-0.083\). By summation by parts the weighted sum of differences is at most \(-2 A_n\cdot0.083\). Indeed it is bounded by \(A_n\) times the sum of the two endpoint weights plus their total variation. Thus the potential of \(g\) drops by at least \(16 A_n\cdot0.083/n\) per step in \(I\).

If \(E\) is not an initial interval, shift its last nonempty consecutive component one slot to the left. Its internal distances remain unchanged and distances to earlier components decrease. By \equationlink{BOX}{13}{BOX-26} the quadratic sum does not decrease. The gain from the potential alone is at least
\displaymathblock{BOX-33}{}{
64 A_n^2\cdot0.083/n^2>13/n^2,
}
contradicting \equationlink{BOX}{2}{BOX-4}. Reversing signs applies the same argument on ascending arcs. Therefore precisely one transition occurs at each arc, including possible transitions at the exterior edges of its slot interval.

Write \(r_i\) for the three successive lengths, summing to \(m\). The possible exterior step gives \(n/8-1<r_i<5n/24+1\). What matters is that if \(r\) and \(t\) are respectively shortest and longest, all strict intermediate integers \(r<j<t\) satisfy \(n/8<j<5n/24\). This follows by taking the grid edges of two consecutive transitions. Each edge has an endpoint in its arc, so their index separation is strictly between \(n/8-1\) and \(5n/24+1\).

From \equationlink{BOX}{9}{BOX-17} the energy is
\displaymathblock{BOX-34}{}{
3S_n(0)-2\sum_i S_n(r_i),\qquad
S_n(j)=\tfrac12\sum_{l:\gamma_l>0}
\gamma_l\left(\frac{2A_n}{n}\right)^2\frac{\cos(blj)}{\sin^2(la)} .
}
The second difference of \(S_n\) at \(j\) is \(-16 A_n^2 K_n(j)/n^2\). Transferring one unit from the longest length \(t\) to the shortest \(r\) when \(t-r\ge2\) gains twice the sum of these second differences for \(r<j<t\). This is strictly positive, exceeding \(13/n^2\) if \(t-r\ge3\) by \equationlink{BOX}{13}{BOX-26}. Hence the best word is balanced and the only other possible class under \equationlink{BOX}{2}{BOX-4} has \(t-r=2\). Such a class exists as a sign word, and transferring a unit then gives the balanced list. The unique intermediate index is \(h\), so its deficit is \equationlink{BOX}{1}{BOX-3} and is less than \(13/n^2\). The three lengths determine a class because cyclic permutation, reversal and global sign reversal are allowed, the last being a shift by \(m\). This proves the theorem for \(n\ge30\), subject to the stated finite checks.

\subsection{Reproducible integer certificates}\label{sec-BOX-12}

\minorhead{sec-BOX-13}{Checks}

\begin{itemize}
\item For 6 through 28, the script enumerates all half-words after fixing one sign, using global sign symmetry. It groups cyclic runs in a half-period up to rotation and reflection and verifies separation of first and second from all subsequent classes. For signs \(s_0,\ldots,s_{m-1}\) in that half the energy is \(4 A_n^2\sum_{i,j<m}K_n(i-j)s_i s_j/n^2\). The printed scaled gap uses a lower enclosure rounded down to units \(10^{-5}\). The upper bound can exceed this rounded value by at most \(10^{-5}+10^{-9}\). This proves the small-order assertions. The calculation of the exact gap in \sectionlink{BOX}{4}{sec-BOX-11} by second differences also applies whenever the runner-up has three lengths differing by two.
\item For all 2033 even orders from 30 through 4094, \filelink{finite_box.py}{\code{finite\_box.py}} verifies \equationlink{BOX}{13}{BOX-26}, evaluates the balanced trial by \equationlink{BOX}{9}{BOX-17}, and applies \equationlink{BOX}{4}{BOX-8}, \equationlink{BOX}{6}{BOX-12}, \equationlink{BOX}{7}{BOX-13} via the tests in \sectionlink{BOX}{1}{sec-BOX-2}. After computing lower and upper rational enclosures for the inputs, all inequalities use exact fractions. The one irrational operation remaining, the positive square root in the upper bound in \equationlink{BOX}{7}{BOX-13}, is rounded upward by integer square root. For this range the minimum certified margin in the energy comparison exceeded \(0.00104\), the near kernel lower bound exceeded \(0.00485\), and the far kernel upper bound was below \(-0.08565\). The minimum and maximum certified bounds on \(D_n\) in this range lie strictly between 10.59 and 12.69. See \filelink{proof-2106.log}{the verification record}.
\item For \(n\ge4096\), \filelink{box_tail.py}{\code{box\_tail.py}} checks the scalar bounds using \filelink{sign_constants.py}{\code{sign\_constants.py}} for rational enclosures of the elementary functions. For the \(K\) bounds in \equationlink{BOX}{13}{BOX-26}--\equationlink{BOX}{15}{BOX-29} it takes 128 midpoints in each specified short interval and adds \(4\) times the distance to the nearest midpoint to the error, using \(|K'|<4\) on \([0.26,1.32]\) by direct differentiation. The scaled gap is enclosed in \((12.592410,12.768772)\). See \filelink{proof-2106.log}{the verification record}. The continuous support computation is justified separately in \sectionlink{CORE}{6}{sec-CORE-6}.
\end{itemize}

\minorhead{sec-BOX-14}{Fixed-point error in the finite range}

Here are details justifying the enclosure used by the integer part of the script. Let \(Q=10^{52}\). An integer \(x\) represents \(x/Q\). In the following error estimates a unit means \(1/Q\). All divisions marked by double slashes round down. The functions lo and hi enclose the represented approximations with an outward allowance of at least \(10^{-14}\). We verify that every quantity passed to them has absolute error below \(10^{-14}\).

\begin{enumerate}
\item The integer \(P\) satisfies \(P<Q\pi<P+1\) by the alternating sums in \code{pi\_check} and Machin's identity. The angle \(a=\pi/n\) is represented to within two units. The sine and cosine of \(a\) are computed through degree 47 by products with the rounded angle divided by the new degree. With \(a<0.53\) each term has at most ten units of error by induction, since the input to the multiplication is bounded by one in modulus. Taylor's error is below one unit. The initial complex rotation is within 1000 units. Its powers up to \(n\), rounded at each step by less than two units in complex modulus, have error below \(10^7\) units by the geometric sum, since \(n<4096\). A sign change gives the rest of the period.
\item All nonzero positive sine denominators on the grid are at least \(2/n>10^{-4}\). Consequently each individual sine has relative error at most \(10^{11}\) units where it occurs as a factor in a quotient. The half-angle expression \(A_n=n\sin a/(1+\cos a)\) has error below \(10^{14}\) units. Multiplying or dividing up to six such accurate factors incurs relative error below \(10^{16}\) units before the final rounding (multiply the bounds \(1\pm10^{14}/Q\) and their reciprocals). In particular every \(\gamma_l\) used has error below \(10^{17}\) units, since \(\gamma_l\le1\) by the sine lower bound of \sectionlink{CORE}{2}{sec-CORE-2}. In \equationlink{BOX}{9}{BOX-17} the cosine bracket has absolute error below \(10^8\) units and modulus at most 9. The factor \(4 A_n^2/(n^2\sin^2(pa))\) is at most 4. Thus the finite sum for \(V_0\) and the starting values \(K_n(0),K_n(1)\) obtained by direct Fourier summation have error below \(10^{23}\) units, including all rounding.
\item The other kernel values use the first line of \equationlink{BOX}{15}{BOX-29}. The forcing term has absolute error below \(10^{20}\) units by the same sine bounds, separating the final cosine factor and using \(\sin a\le\sin(bj)\) at these indices. With the exact coefficient \(2\cos b\) on the error sequence the additional local error is below \(10^{20}\) units whenever the previous approximate kernel is bounded by \(10^4\). The exact kernel has modulus at most \(n/2\). The impulse response after \(r\) steps is \(\sin((r+1)b)/\sin b\), of modulus at most \(r+1\). Thus an induction gives kernel errors below \(10^{29}\) units, since \(2n\cdot10^{23}+2n^2\cdot10^{20}<10^{29}\). This also validates the assumed bound on the approximate kernel.
\item The remaining fixed-point sums are \(J_n\) and the small-order energies. The absolute value operation has Lipschitz constant one, so \(J_n\) has error below \(10^{32}\) units by its normalized average formula. In the small-order energies the sum of the absolute coefficients on the kernel entries is \(A_n^2\le4\), giving the same error bound. Thus even \(10^{32}/Q=10^{-20}\) suffices before taking lo and hi. No floating-point input, optimizer, or unproved monotonicity between tested integer orders is needed. \(\square\)
\end{enumerate}

\section{Why opposite vertices must be partners}\label{sec:CONE}
\begin{theorem}[Opposite vertices]\label{th:pairs}
Let \(n=2m\ge16\). At every global maximum the \(m\) opposite pairs in
boundary order are diameters. Between any two successive oriented
opposite diameters there is exactly one other diameter, of offset
\(m+1\) or \(m-1\).
\end{theorem}
For the smaller even orders the same conclusion follows from
\chapterref{SINE} and the quadrilateral argument in \sectionlink{SATURATION}{7}{sec-SATURATION-7}. To prove the theorem we
use the contact forces of \chapterref{SATURATION}, the harmonic identities of \chapterref{CORE} and
the paired projections of \cite{Puniru}. Only the argument for
\(16\le n\le126\) requires the bound on the sign energy in \chapterref{BOX}.

Here is the obstruction we shall use. If a vertex misses its opposite
partner, a longer offset must occur in the diameter walk. We estimate
the cost of that event before making any choice of signs. \S\S\ref{sec-CONE-7}--\ref{sec-CONE-11} carry out the comparison for \(n\ge128\), and \sectionlink{CONE}{12}{sec-CONE-12} treats
the remaining orders. Both arguments use
\equationlink{BRIDGE}{8}{BRIDGE-20}.

\subsection{The geometric obstruction}\label{sec-CONE-1}

Use diameter two. Write \(w_i=e^{2\pi i\,\mathrm i/n},\ a=\pi/n,\ n=2m,\ S_j=\sin(ja),\ C_j=\cos(ja)\). List the \(n\) sites in positive boundary order. Center and rotate so \(\langle z_i/w_i\rangle=\rho\ge0\). By opposite chords \(\rho\le1\). Put \(D=n^2(1-\rho)\) and \(d=D/2\). Let
\displaymathblock{CONE-1}{}{
c^k_i=(z_{i+k}-z_i)/(w_{i+k}-w_i)=r^k_i e^{\mathrm i\beta^k_i},
\quad \Phi(r)=r-1-\log r,\quad U=\sum_i\Phi(r_i^1).
}
All angle errors here are principal. Suppose opposite matching fails in \chapterref{SATURATION}. The walk in \sectionlink{CORE}{1}{sec-CORE-1} then visits offset \(m+2\). In boundary order write that contact as \(C,D'\), and the two sites immediately inside its long arc as \(A,B\). Thus \(A,B\) are an opposite pair. Write \(x=|A-C|,\ y=|B-D'|\).

\textbf{Lemma.} When \(x,y\le1\),
\displaymathblock{CONE-2}{}{
4-|A-B|^2\ \ge\
2xy\cos(\arcsin(x/4)+\arcsin(y/4)).
}
Indeed place \(C=(-1,0),D'=(1,0)\) with \(A\),\(B\) above the line. Write
\displaymathblock{CONE-3}{}{
A-C=x(\sin u,\cos u),\qquad B-D'=y(-\sin v,\cos v).
}
By the two other distances \(u\in[\arcsin(x/4),\pi/2]\) and similarly for \(v\). The left side is
\displaymathblock{CONE-4}{}{
4x\sin u-x^2+4y\sin v-y^2+2xy\cos(u+v).
}
For each fixed \(v\) the \(u\) derivative divided by \(2x\cos u\) equals \(2-y\sin v-y\cos v\tan u\), nonincreasing. The function therefore attains its minimum over \(u\) at an endpoint. Apply the same argument to \(v\). At both lower endpoints we get the claimed expression. At \(u=\pi/2,\ v=\arcsin(y/4)\) it is \(4x-x^2-xy^2/2\ge2xy\), and likewise by exchange. At both upper endpoints it is \(4(x+y)-(x+y)^2\ge2xy\).

The two copies of that opposite pair in the mean defining \(\rho\) imply \(D\ge n(4-|A-B|^2)/4\). In particular, if \(L\le1\) satisfies \(\Phi(L)=U/2\) and \(R\ge1\) satisfies \(\Phi(R)=U\), then failure of matching forces
\displaymathblock{CONE-5}{1}{
D \ \ge\ 2n S_1^2 L^2(1-S_1^2R^2/2),\qquad 2S_1R\le1.
}
The condition on \(R\) is a hypothesis for this bound. Use convexity of \(\Phi(e^t)\) on the two log lengths to get \(xy\ge4S_1^2 L^2\).

\subsection{The linear inequalities}\label{sec-CONE-2}

Use normalized cyclic means. For each layer \(1\le k\le m\) define \(X_k,I_k,E_k,T_k\) as \(n^2/2\) times the means respectively of
\displaymathblock{CONE-6}{}{
(r\cos\beta-1)^2,\quad r^2\sin^2\beta,\quad r(1-\cos\beta),\quad\Phi(r).
}
Here \(r,\beta\) are on that layer. Put \(Y_k=E_k-d,\ P_k=X_k+I_k-2E_k\). These are the same scaled means of \(r-1,(r-1)^2\), respectively. Write \(t_k=2/n\) up to \(k=m-1\) and \(t_m=1/n\). Then
\displaymathblock{CONE-7}{2}{
Y_1\le \tfrac12n^2(\sec(a/2)-1),\quad
\sum t_k(Y_k-T_k)=\mu/2,\quad Y_m+P_m\le0,\quad U=2T_1/n.
}
Use the difference polygon bound for the first and \(r^m_i\le1\) for the third. Here \(\mu=\log(\Delta/n^n)\) in diameter-two normalization.

Use the paired projection of \href{https://github.com/Puniru01/erdos-1045-note/tree/52b7221ac5943e292fd88cf5100aac5f829e3bb0}{Puniru, \sectionlink{CONE}{2}{sec-CONE-2}}, in the elementary version where we omit sibling compensation. For \(k=h+l\le m,\ h,l>0\),
\displaymathblock{CONE-8}{3}{
Y_k\le\frac{S_h}{S_k}(C_l Y_h+M_l T_h)+\frac{S_l}{S_k}(C_h Y_l+M_h T_l).
}
Here \(M_j\) can be any positive number satisfying
\displaymathblock{CONE-9}{}{
M_j\ge S_j^2/C_j,\qquad M_j\log(1+C_j/M_j)\ge S_j(\pi/2-ja).
}
To recall the argument, put \(B_i=\arg(z_{i+k}-z_i)\) in increasing lifts. Project the two ways of decomposing each \(k\)-chord onto its direction and average. The \(h\)-chord from \(i\) appears with the average of unit vectors at \(B_i,B_{i-l}\), of length \(\cos v\) for \(v=(B_i-B_{i-l})/2\in[0,\pi/2]\). These turns and their mean \(la\) follow from crossing chords and one total turn, as in Puniru's angular lift lemma. For each \(v\in[0,\pi/2]\),
\displaymathblock{CONE-10}{}{
x(\cos v-C_l)+S_l(v-la)\le M_l\Phi(x).
}
Minimizing in \(x\) reduces this to \(Q(v)=M_l\log(1+(C_l-\cos v)/M_l)-S_l(v-la)\ge0\). At \(v=la\) both \(Q\) and its derivative vanish. The second derivative has the sign of \((M_l+C_l)\cos v-1\), nonnegative up to \(la\) and changing at most once. Use the endpoint price at \(\pi/2\). The \(l\)-chord terms are the same with exchanged roles.

\subsection{Spectral identities}\label{sec-CONE-3}

Expand the real and imaginary parts \(x_i,y_i\) of \(c_i^1-\rho\) on frequencies \(e^{\mathrm i h(2i+1)a}\). For \(1\le h\le m\) take the positive semidefinite 2 by 2 real covariance
\displaymathblock{CONE-11}{}{
\Omega_h=b_h
\begin{pmatrix}|\widehat x_h|^2 & \Re(\widehat x_h\overline{\mathrm i\widehat y_h})\\
\Re(\widehat x_h\overline{\mathrm i\widehat y_h})&|\widehat y_h|^2\end{pmatrix}.
}
Here \(b_h=n^2\) for \(h<m\) and \(b_m=n^2/2\). Use the cross term at the positive \(h\) only with this factor. Closure forces the covariance at one onto the line \((1,1)\) since \(\widehat x_1=\mathrm i\widehat y_1\). At \(m\) the cross term vanishes.

Write \(R_j(k)=S_{jk} S_1/(S_j S_k)\) with \(R_0(k)=k S_1/S_k\). Set \(A_{hk}=(R_{h+1}(k)+R_{h-1}(k))/2,\ B_{hk}=(R_{h+1}(k)-R_{h-1}(k))/2\). Put \(Z=D^2/(2n^2)\). Then
\displaymathblock{CONE-12}{4}{
X_k=Z+\sum_h (A,B)\Omega_h(A,B)^\top,\qquad
I_k=\sum_h (B,A)\Omega_h(B,A)^\top.
}
For each term use \(A=A_{hk},B=B_{hk}\). Indeed summing the \(k\) consecutive edge increments multiplies the positive \(h\) Fourier coefficient of the complex error by \(R_{h+1}(k)\), in the phase centered on the chord. At the conjugate frequency it uses \(R_{h-1}(k)\). Extract real and imaginary parts and apply Parseval. Use \(Z\le d\) unconditionally or \(Z\le D_0d/n^2\) after proving \(D\le D_0\).

\subsection{Two bounds for use with the layer identities}\label{sec-CONE-4}

Projection (\ref{sec:BRIDGE}.8) of \chapterref{BRIDGE} holds throughout our even range. In the edge coordinates this says
\displaymathblock{CONE-13}{5}{
(1,-1)\Omega_2(1,-1)^\top/2+.81 Z-1.62d\le0 .
}
In fact the coefficient at frequency \(-2\) of the first-layer complex error has modulus \(|\widehat z_{n-1}|\) by summing the increments of that mode, whose sine ratio has modulus one. It is the conjugate of \(\widehat x_2-\mathrm i\widehat y_2\) in the midpoint convention. Hence the quadratic expression in \(\Omega_2\) is exactly the \(w'_{n-1}\) of \chapterref{BRIDGE}.

We also use
\displaymathblock{CONE-14}{6}{
\Phi(r)\ge\frac{3(r-1)^2}{2(1+2r)} .
}
This is Jensen's inequality applied to \(1/(1+t(r-1))\) with density \(2t\) on \([0,1]\), as in \sectionlink{BRIDGE}{1}{sec-BRIDGE-2}.

\subsection{An elementary angular bound from edge data}\label{sec-CONE-5}

Suppose \(D\le D_0,\ U\le U_0\). Write \(\ell_0=\sec(a/2),\ H_0=n^2(\ell_0-1)+D_0,\ e=H_0/n\). Consider any layer \(k\). For \(u=S_k/S_1,\ t_j=(2j+1-k)a,\ j=0,\ldots,n-1\) and \(0<b<\pi/2\) set
\displaymathblock{CONE-15}{}{
f_j=e^{-\mathrm i b}\left[(1_{j<k}-k/n)e^{\mathrm i t_j}-u/n\right],\quad
\alpha=\sqrt{\frac{\ell_0\sum|f_j|^2}{2e}},\quad
p_j=\Im f_j+\frac{|f_j|^2}{2\alpha},\quad v_j=p_j-\langle p\rangle .
}
Every angle on that layer has modulus less than \(b\) if
\displaymathblock{CONE-16}{7}{
2\alpha e+\sqrt{2U_0\sum v_j^2}+U_0\max v_j
< (1-D_0/n^2)u\sin b.
}
In fact for any arc starting at \(i\),
\displaymathblock{CONE-17}{}{
\sum_j f_j c^1_{i+j}=u e^{-\mathrm i b}(c_i^k-\rho)
}
by closure. On each edge with \(r=|c^1|\),
\(\Im(f c^1)\le\alpha(r-\Re c^1)+r p\) by the tangent line for a square root. Use \(\sum(r-\Re c^1)\le e\) and the edge sum bound to pay \(2\alpha e\) for these terms and the mean of \(p\). The remaining \(\sum v_j (r-1)\) is bounded by \(\sqrt{2U_0\sum v_j^2}+U_0\max v_j\), by applying
\(v(r-1)\le L\Phi(r)+v^2/[2(L-\max v)]\) and optimizing \(L\). The scalar inequality follows by maximizing in \(r\). Thus \(\Im(e^{-\mathrm i b} c_i^k)<0\). Applying the same proof after reflection with reversed order bounds the negative angle, proving \equationlink{CONE}{7}{CONE-16}. Similarly the triangle inequality and the entropy of the \(k\) edges give
\displaymathblock{CONE-18}{}{
r_i^k\le\min\{1/S_k,(k+\sqrt{2kU_0}+U_0)/u\}.
}

\subsection{Extra inequalities from the neighboring diameter boxes}\label{sec-CONE-6}

Write \(d_j=(z_j-z_{j+m})/2=w_j(1-r_j+\mathrm i t_j)\) and \(C_j=(z_j+z_{j+m})/2\). Here \(r\) is the radial deficit, not a chord ratio, and \(t\) denotes a real site list, not the weights. They are half-periodic, \(r\ge0,\ \langle r\rangle=D/n^2,\ \langle t\rangle=0\). For each nonzero even \(h\),
\displaymathblock{CONE-19}{}{
(A_{hm},B_{hm})\Omega_h(A_{hm},B_{hm})^\top\le D^2/n^2
}
by the absolute Fourier coefficient bound for \(r\). Put \(S^2=\|t\|_A^2=\sum_{i<j}|(t_i-t_j)/(w_i-w_j)|^2\). By \equationlink{CONE}{4}{CONE-12} applied on the last layer
\displaymathblock{CONE-20}{}{
S^2=\sum_{h\ {\rm even}}\frac{h(n-h)}n
(B_{hm},A_{hm})\Omega_h(B_{hm},A_{hm})^\top .
}
Use the center edge coordinates of \sectionlink{CORE}{3}{sec-CORE-3}, without requiring a matching. Thus
\(\Delta C_j=(2S_1/n)e^{\mathrm i(2j+1)a}(q_j+\mathrm i p_j)\) and \(q\) is \(-n\) times the odd-frequency part of the imaginary edge field. Project \(|d_j+d_{j+1}\pm\Delta C_j|\le2\) onto the midpoint direction to get
\displaymathblock{CONE-21}{8}{
|q_j|\le A_n+\tfrac n2\Delta t_j+\alpha_j,\qquad
A_n=n\tan(a/2),\quad \alpha_j=\tfrac n2\cot a(r_j+r_{j+1}),\quad
0\le\langle\alpha\rangle\le D/\pi.
}
Define \(V=V(q)=\frac12\langle q,T_n q\rangle\) as in \chapterref{BOX} with multiplier \(\gamma_h=g_h\) on odd frequencies and zero otherwise. Then \(V=\sum_{h=1}^m \gamma_h(\Omega_h)_{22}\).

The following argument is useful without a bound on the number of sign changes. Write \(B=\max_{|f|\le A_n}V(f)\) on antiperiodic real lists and \(g=T_n q\). By convexity, testing against \(f=A_n\operatorname{sgn}g\) with antiperiodic tie choices,
\displaymathblock{CONE-22}{9}{
\begin{gathered}
V\le B+\langle |g|,\tfrac n2\Delta t+\alpha\rangle
\le B+\sqrt V (c_1 D+c_2 S/n),\\[2pt] c_1=\sqrt{2\sum\gamma_h}/\pi,\quad
c_2^2=4\max_{h\ne0}\frac{n^3\sin^2(ha)\gamma_h}{h(n-h)} .
\end{gathered}
}
In \(c_1\) use the full frequency list. For the term with \(\alpha\), use the sup bound by Cauchy--Schwarz. For the angular term, apply the \(A\) norm to \(t\) as in \equationlink{CORE}{C}{CORE-15}. One can remove the absolute value from \(g\) in the resulting quadratic upper bound. In fact \(F(x)=\sin^2(\pi x)/(x(1-x))\), extended continuously at the ends and periodically, has negative nonconstant Fourier coefficients. Put \(J(k)=\int_0^k(1-\cos(2\pi t))\,dt/t\). Pair the two fractions in \(F\). The coefficient at positive \(k\) is \((J(k-1)+J(k+1))/2-J(k)\), strictly negative by comparing the two consecutive increments of \(J\). The series is absolutely summable by piecewise smoothness or the telescoping differences. Thus its samples also have nonpositive off-diagonal coefficients, so the multiplier quadratic form decreases on replacing a vector by its coordinatewise modulus. This proves \equationlink{CONE}{9}{CONE-22} with the stated constant. In particular for \(0<\eta,\lambda<1,\ D\le D_0\),
\displaymathblock{CONE-23}{10}{
(1-\eta)V\le B+\frac{c_1^2 D_0 D}{4\eta\lambda}
+\frac{c_2^2 S^2}{4\eta(1-\lambda)n^2}.
}

\subsection{A common initial bound at larger orders}\label{sec-CONE-7}

Use \chapterref{BRIDGE}, equation \equationlink{CONE}{2}{CONE-7}, in this section. This gives \(D<11,\ U<.87\) at every even \(n\ge128\) once \sectionlink{CONE}{8}{sec-CONE-8} below has provided the trial value. The proof of \chapterref{BRIDGE} uses only convexity and the diameter constraint.

\subsection{A feasible trial for every even order from 16}\label{sec-CONE-8}

Set \(\epsilon=2S_1/n,\ A=A_n\), let \(\sigma\) have the three successive runs \(b,m-2b,b\) repeated antiperiodically, where \(b=\lfloor(m+1)/3\rfloor\), and put \(f=A\sigma\). The completion map \(C^0\) of \sectionlink{CORE}{3}{sec-CORE-3} sets \(p=\mathsf Jq\) to the first harmonic prescribed by closure, with no other \(p\) modes. We use
\displaymathblock{CONE-24}{}{
q=(1-\epsilon/(12A))f,\qquad z=w+C^0(q).
}
In the midpoint convention \(\|\mathsf J f\|_\infty\le2|\widehat f_1|\le.5\). For \(n<128\) the last bound is checked in \code{trial()} of \filelink{verify_bootstrap.py}{\code{verify\_bootstrap.py}} by \equationlink{BOX}{9}{BOX-17},
\displaymathblock{CONE-25}{}{
|\widehat f_p|^2=\left(\frac{2A}{n\sin(pa)}\right)^2
\left(3-2\sum_{j=1}^3\cos(2pa r_j)\right)
\quad(p\ {\rm odd}),
}
where \(r_j\) are the three runs. For \(n\ge128\), expand the cosines at the common length \(n/6\), use \(\sum(r_j-n/6)=0,\ \sum(r_j-n/6)^2\le2/3\), and take the quadratic remainder in absolute value. This gives
\displaymathblock{CONE-26}{}{
|\widehat f_1|^2\le\left(\frac{2A}{n S_1}\right)^2 (2\pi/n)^2(2/3),\qquad
|\widehat f_3|^2\ge1-8\pi^2/(3n^2).
}

Opposite distances are two. The neighboring squared distances are bounded by
\((2\cos a+\epsilon |q_j|)^2+\epsilon^2(.5)^2\le(2-\epsilon^2/12)^2+\epsilon^2/4<4\).
At offset \(m-k,\ 2\le k<m\), bound the distance by \(2\cos(ka)+k\epsilon\sqrt{A^2+.25}<2\), using monotonicity of \((1-\cos x)/x\) up to \(\pi/2\) and \(n S_1>\sqrt{A^2+.25}\).

By \sectionlink{CORE}{3}{sec-CORE-3}, \(\|[C^0(q)]\|_\infty\le r_0=(A+.5)/n\) where brackets denote chord differences divided by reference chords. Also \(\|C^0(q)\|_A^2\le A^2/2\) by \equationlink{CORE}{B}{CORE-7} with \(b'_k\le1\) for \(2\le k<n,\ 2b'_2\le1\). For the first bound use \(u_k\ge k(n-k)/n\) away from \(n-1\), and check \(n-1\) directly. The first harmonic uses the second bound because of the closure completion. Odd powers cancel in the log by the half turn. The quadratic term is \(V(q)\) by \equationlink{CORE}{B}{CORE-7}, so
\displaymathblock{CONE-27}{11}{
\mu\ge V(f)(1-\epsilon/(12A))^2-\frac{r_0^2 A^2}{4(1-r_0^2)}>.224.
}
The last inequality is checked by \code{trial()} for \(16\le n<128\). For \(n\ge128\) use \(V(f)\ge g_3|\widehat f_3|^2>.241\) by \(g_3\ge(1-4/n)\operatorname{sinc}^2(a)/4\), where \(\operatorname{sinc}(x)=\sin x/x\).

\subsection{The angular and scalar estimates from 128}\label{sec-CONE-9}

Write \(H=2E_1,\ T=\sum t_k T_k,\ \ell=\langle r^1\rangle,\ s_n=(n-1)/n\).
We use two stages, rough with \(H\le12.25,\ U\le.87\), then fine with \(H\le3.8,\ U\le.40\). For \(k\ge2\), \(r^k_i\le2.26\) in the rough stage and \(r^k_i\le1.8\) in the fine stage. At \(k=2\) apply Jensen giving \(\Phi(r^2_i\cos a)\le U/2\) if \(r^2_i\cos a\ge1\). At \(3\le k\le4\) and \(5\le k\le n/4\) use \sectionlink{CONE}{5}{sec-CONE-5} with \(u\ge k\operatorname{sinc}(4\pi/128)\) and \(u\ge k\operatorname{sinc}(\pi/4)\) respectively. Beyond that use diameter.

Use the following uncentered variant of \sectionlink{CONE}{5}{sec-CONE-5} to get individual bounds \(b\) on \(|\beta|\). For a \(k\)-step chord write
\displaymathblock{CONE-28}{}{
s=k/n,\quad w=\operatorname{sinc}(\pi s)/\operatorname{sinc}(a),
\quad w_2=\operatorname{sinc}(2\pi s)/\operatorname{sinc}(2a),
\quad f_j=(1_{j<k}-s)e^{\mathrm i((2j+1-k)a-b)} .
}
Then \(\sum f_j c^1_{i+j}=kw e^{-\mathrm i b}c^k_i,\ \sum |f_j|^2=k(1-s)\). Set \(\alpha=\sqrt{k}/p\) with \(p=.44,.245\) in the two stages, \(v=\Im f+|f|^2/(2\alpha)\) centered by subtracting its mean. As in \equationlink{CONE}{7}{CONE-16} it suffices that
\displaymathblock{CONE-29}{12}{
\alpha H/128+1.0004\, k(1-s)/(2\alpha)
+\sqrt{2U\sum v_j^2}+U\max v_j < k w\sin b.
}
Here \(1.0004>\ell\) and the left side bounds the imaginary part of the sum. With \(e=(1-2s)/(2\alpha)\),
\displaymathblock{CONE-30}{}{
\begin{aligned}
v_j&=(1_{j<k}-s)(\sin((2j+1-k)a-b)+e)+sw\sin b,\\
k^{-1}\sum v_j^2&=(1-s)(1/2+e^2)-\cos(2b)(1-2s)w_2/2\\
&\quad -2e\sin b(1-2s)w-sw^2\sin^2 b,\\
\max v_j&\le\max((1-s)(\sin(\pi s-b)+e),s)+sw\sin b .
\end{aligned}
}
For the maximum, on the arc the larger endpoint sine is the one shown and there is no interior maximum. On the complement use the bound one.

Here is the table of \(k,b,W_k\) used below. In each stage \(W_1=1\).

\begin{center}
\renewcommand{\arraystretch}{1.1}\begin{tabular}{cccccc}
\toprule
\color{teal}\bfseries rough \(k\) & \color{teal}\bfseries \(b\) & \color{teal}\bfseries \(W_k\) & \color{teal}\bfseries fine \(k\) & \color{teal}\bfseries \(b\) & \color{teal}\bfseries \(W_k\)\\
\midrule
2 & unrestricted & 1.455 & 2 & .41 & .21\\
3 & .80 & .47 & 3 & .30 & .07\\
4 & .55 & .24 & 4 & .26 & .03\\
5 & .46 & .16 & \(\ge\)5 & .23 & 0\\
6 & .40 & .10 &  &  & \\
7 & .375 & .08 &  &  & \\
8 & .35 & .05 &  &  & \\
9 to 12 & .33 & .03 &  &  & \\
\(\ge\)13 & .28 & 0 &  &  & \\
\bottomrule
\end{tabular}\end{center}

The function \code{cap()} in \filelink{verify_bootstrap.py}{\code{verify\_bootstrap.py}} checks \equationlink{CONE}{12}{CONE-29} after division by \(k\) on 1000 subintervals of \([0,1/2]\) for \(s\). For a range \(k_0\le k\le k_1\) restrict \(s\le k_1/128\), and \(1/\sqrt k\) between \(1/\sqrt{k_1}\) (or zero) and \(1/\sqrt{\max(k_0,128s)}\). The variance is convex in this last variable, so evaluation at the endpoints suffices. Use monotonicity of sinc on \([0,\pi]\) and \(1/\operatorname{sinc}(a)<1.0002,\ 1/\operatorname{sinc}(2a)<1.0005\).

Let \(K=1.145,\ L=.455\), with \(\tau=.25,.60\) in the two stages. On every layer \(k\ge2\),
\displaymathblock{CONE-31}{13}{
2E_k-2T_k\le K I_k-L X_k+2W_k E_k-\tau T_k.
}
Indeed with \(z=1-\cos\beta\) this reduces pointwise to
\displaymathblock{CONE-32}{}{
(2-\tau)\Phi(r)-L(r-1)^2+
rz\{(K+L)(2-z)r-2(1+L-W_k)\}\ge0.
}
The first two terms sum to a nonnegative number by the \(r\) upper bounds and the Jensen bound of \sectionlink{CONE}{4}{sec-CONE-4}. For \(r\le1\) they give at least \(\delta(r-1)^2\) with \(\delta=1-\tau/2-L\). The left side is concave in \(z\). At \(z=0\) this suffices, as it does for unrestricted angles with \(W_k=1+L\). At \(h=1-\cos b\), put \(A=(K+L)(2-h),\ B=2(1+L-W_k)\). In each row \code{wtest()} verifies \(4\delta(A-B)>h B^2\), which suffices at \(r\ge1\) and gives a negative quadratic discriminant for \(0<r<1\).

\subsection{The multiplier and the entropy trade}\label{sec-CONE-10}

We claim
\displaymathblock{CONE-33}{14}{
\sum_{k\ge2} t_k(K I_k-L X_k)
\le \tfrac12 n^2\langle y,J y\rangle+D^2/(2n^2),
}
where \(J\) is the symmetric edge multiplier with
\displaymathblock{CONE-34}{}{
J_0=0,\quad J_1=.345,\quad J_2=.35,\quad J_3=.37,\qquad
J_h=\frac{1.34n}{(h+1)(n-h+1)}\quad (4\le h\le m).
}
The mean term is nonpositive. At \(h=1\), the two energies are equal at each layer by closure, and the coefficient on \(y\) energy is at most \((K-L)b'_2\le.345\) by \equationlink{CORE}{B}{CORE-7}. For \(2\le h\le m\), use \(p=b'_{h+1},q=b'_{n-h+1}, g=g_h\) there. With \(A=A_{hk},B=B_{hk}\) from \equationlink{CONE}{4}{CONE-12}, \equationlink{CORE}{B}{CORE-7} gives
\displaymathblock{CONE-35}{}{
Y=\sum_{k\ge2} t_k B^2=(p+q-2g)/4,\quad
W=\sum_{k\ge2}t_k A^2=Y+g-2/n,\quad
Z'=\sum_{k\ge2} t_k AB=(p-q)/4 .
}
In fact the removed edge has \(A=1,B=0\). Equivalently apply the monomial sum in \sectionlink{CORE}{2}{sec-CORE-2} to \(R_{h+1}^2,R_{h-1}^2\) and the product \(R_{h+1}R_{h-1}\). The matrix paired with \(\Omega_h\) is
\displaymathblock{CONE-36}{}{
\begin{pmatrix}KY-LW&(K-L)Z'\\(K-L)Z'&KW-LY\end{pmatrix}.
}
At \(h\) equal to two subtract
\((A_{2m},B_{2m})^{\otimes2}/2+\operatorname{diag}(0,.35)\).
The resulting matrix is negative definite by \code{spectral()} on 128 intervals in \(0\le1/n\le1/128\). Here \(u=1+2\cos(2a),\ A_{2m}=(1-1/u)/2,\ B_{2m}=-(1+1/u)/2\). Use the first bound of \sectionlink{CONE}{6}{sec-CONE-6} for the added rank-one term.

At \(h\ge3\), \(p/g,q/g\) are at least one and their product is \(1+2n/((h-1)(n-h-1))\), by \sectionlink{CORE}{2}{sec-CORE-2}. Thus \(Y/g,|Z'|/g\le\theta=n/(2(h-1)(n-h-1))\). Set \(z=2/(ng)\). From \(u_j\le j/\operatorname{sinc}(a)\) one gets
\(z\le2(h+1)/(.9997(n-h-1))\). Also
\displaymathblock{CONE-37}{}{
ng\ge .9997\pi^2(1-n/(h(n-h)))/4
}
by \(S_{h+1}S_{h-1}\le S_h^2\le4h(n-h)/n^2\), using \(\sin(\pi x/2)\ge x\) on the unit interval after reflection. Complete the square with
\(u'=L(1-z)-(K-L)\theta>0\). The required coefficient on \(y\) energy is at most
\displaymathblock{CONE-38}{}{
g\left(K+(K-L)\theta+\frac{((K-L)\theta)^2}{u'}\right).
}
In the ranges \(3,\ 4\ldots 7,\ 8\ldots16,\ h\ge17\), \code{spectral()} checks positivity and bounds the parenthesis by 1.455 in the first range and 1.34 thereafter. It uses the first bound on \(z\) up to 16 and the second beyond. Now apply \(g\le n/((h+1)(n-h+1))\) to obtain \equationlink{CONE}{14}{CONE-33}.

We have \(\max J_h\le.37,\ \sum J_h/n\le11.4/128,\ \sum J_h^2\le1.76\). For the sums over the full list bound the tail by \(1.34(1/(h+1)+1/(n-h+1))\). In squaring, use \(1/((h+1)(n-h+1))=(1/(h+1)+1/(n-h+1))/(n+2)\). Bound harmonic numbers by \(\log n+.586\) using the 64th value, and use monotonicity of the resulting upper bounds from 128. The entropy bound of \sectionlink{CORE}{4}{sec-CORE-4}, yields
\displaymathblock{CONE-39}{}{
\tfrac12 n^2\langle y,Jy\rangle\le
(.37+11.4U/128+\sqrt{3.52 U/128})H .
}

Finally transfer \(2\sum t_k W_k E_k\) down to the edges using \equationlink{CONE}{3}{CONE-8}, valid on the \(E\) terms since the two linear coefficients sum to one. At each \(k\) split into \(\lfloor k/2\rfloor,\lceil k/2\rceil\). This yields
\displaymathblock{CONE-40}{}{
2\sum t_k W_k E_k\le (2\sum W_k/n)H+2\sum t_j Q_j T_j .
}
The coefficients \(Q_j\) can be bounded from above by starting with the \(W\) list and transferring down in descending order. At parent \(k\) with current weight \(w\) add \(w S_h/S_k\) to child \(h\) and \(w M_{k-h}S_h/S_k\) to \(Q_h\), once for each child. This drops a cosine in an upper bound. The exact conserved total \(W\) was used for the \(H\) term. All parents are strictly below \(m\). For a uniform upper bound use \(n=128\) for the ratios by monotonicity of \(x\cot x\), and for the prices as in \sectionlink{CONE}{7}{sec-CONE-7}. The function \code{transfer()} verifies \(Q_1<.06,\ Q_{j\ge2}<.12\) in the rough case and \(.01,.005\) in the fine case. The actual upper values on the latter list are below .00270 and .00095 respectively.

Since \(\mu+s_nD=2\sum t_k(E_k-T_k)\), keeping the edge term exact and using \equationlink{CONE}{13}{CONE-31} elsewhere now gives
\displaymathblock{CONE-41}{15}{
\begin{gathered}
\mu+s_nD+c U+c'(T-U)\le \lambda H,\\[2pt]
\lambda=.37+11.4 U_0/128+\sqrt{3.52 U_0/128}
+\sum W_k/64+D_0/(2\cdot128^2).
\end{gathered}
}
Here \(D\le D_0,\ U\le U_0\), with \(c=1.88,\ c'=.01\) in the rough stage and \(c=1.98,\ c'=.59\) in the fine stage. To absorb the last term of \equationlink{CONE}{14}{CONE-33} it suffices to use \(D\le H\). This also follows without any perimeter lower bound by taking that term to the left in \equationlink{CONE}{15}{CONE-41} before absorbing it, since \(\mu\ge.224\) and the other terms give \( (s_n-D_0/(2n^2))D\le(\lambda-D_0/(2\cdot128^2)) H\).

Use \(H\le1.235+D,\ s_n>.992\) and \equationlink{CONE}{11}{CONE-27}. The arithmetic in \code{numbers()} gives the following successive bounds, using \(1.98-.59\ge1.38\).

\begin{center}
\renewcommand{\arraystretch}{1.1}\begin{tabular}{cccc}
\toprule
\color{teal}\bfseries input \(D_0,U_0\) & \color{teal}\bfseries stage & \color{teal}\bfseries upper \(\lambda\) & \color{teal}\bfseries output\\
\midrule
11, .87 & rough & .662 & \(D<2.5,\ U<.4\)\\
2.5, .4 & fine & .533 & \(D<1,\ U<.24\)\\
1, .24 & fine & .495 & \(D<.8,\ U<.20\)\\
.8, .20 & fine & .485 & \(.506 D+.59T+1.38U<.375\)\\
\bottomrule
\end{tabular}\end{center}

\subsection{The cut, including the nonlinear error}\label{sec-CONE-11}

For this section use \(Z=2\sum_{i<j}r(1-\cos\beta)\), \(M=\sum(r-1)^2,\ R=\sum(r-1)^2/r\), and the remaining pair notation of \sectionlink{CORE}{2}{sec-CORE-2}. Thus
\displaymathblock{CONE-42}{16}{
H\le1.985,\quad U<.20,\quad
Z=\mu+s_n D+2T\le .485H+1.41T-1.38U.
}
We first justify \( .47< r <1.8\) everywhere, \(M\le3.1 T,\ R\le2.8 T\). The edge interval \((.492,1.8)\) follows from \(U\) since both endpoint entropies exceed .20. In particular
\displaymathblock{CONE-43}{}{
\sum_i|c_i^1-1|^2\le3.1U+2H/n<.652 .
}
For \(k\ge3\) the bound \(|c_i^k-1|\le\sqrt{.652k}/u_k\) follows by summing the \(k\) increments. Use \(u_k\ge k\operatorname{sinc}(5\pi/128)\) up to five and \(u_k\ge2k/\pi\) thereafter. At two, the real part is at least
\(.492-H/(2n)-\tan a\sqrt{.652/2}>.4702\), checked in \filelink{verify_bootstrap.py}{\code{verify\_bootstrap.py}}. The upper bound was proved in \sectionlink{CONE}{9}{sec-CONE-9}. Apply the Jensen estimate of \sectionlink{CONE}{4}{sec-CONE-4} throughout the resulting interval for \(M\) and \(R\). For all \(k\ge2\) we have \(|\beta|<.27\) by \equationlink{CONE}{12}{CONE-29} with \(p=.177,\ H\le2,\ U\le.20\) in \code{cuts()}. Therefore \(\max r(1-\cos\beta)\le.072\), using \(H/n\) at the first layer. By \sectionlink{CORE}{2}{sec-CORE-2}, \(X+I\ge V_x+V_y\), hence
\displaymathblock{CONE-44}{}{
V_x\le X\le(\sqrt M+.19\sqrt Z)^2
}
by the triangle inequality for \(\Re c-1=(r-1)-r(1-\cos\beta)\).

Let \(\eta\) be a cut in \sectionlink{CORE}{1}{sec-CORE-1}, special if its positive interval has \(m-1\) sites. In the notation of \sectionlink{CORE}{5}{sec-CORE-5}, put
\displaymathblock{CONE-45}{}{
L_x=2\sum_{l=2}^{n-2}|\widehat\eta_l|^2g_l\cos^2(la),\qquad
L_y=\sum_{l=2}^{n-2}|\widehat\eta_l|^2 C_l^2,\qquad
B^2=\sum_{i<j}\sin^2\beta_{ij}/k_{ij}^2
}
with \(k\) the smaller cyclic separation. Repeating the expansion of \sectionlink{CORE}{5}{sec-CORE-5} gives
\displaymathblock{CONE-46}{17}{
\frac1n\left|\sum_i\eta_i\delta_i\right|
\le\sqrt{L_x V_x}+\sqrt{2H L_y\max r_i^1}
+\frac{4(R+Z/.47)+H}{128}+\frac2\pi\sqrt{4.65 R B^2}.
}
Indeed use Cauchy--Schwarz for the linear part of \sectionlink{CORE}{5}{sec-CORE-5}, the edge bound \(n^2\langle y^2\rangle\le2H\max r_i^1\) and \(D\le H\) for the mean. The two unweighted errors from \sectionlink{CORE}{5}{sec-CORE-5} each cost at most \(2\sum|c-1|^2/r\) before dividing by \(n\). The crossing error uses \(r+1/r+2\le4.65\) and \(|\cot(ka)|\le n/(\pi k)\). Keeping even the noncrossing terms in \(B^2\), transfer as in \sectionlink{CONE}{10}{sec-CONE-10} with weights \(1/k^2\) through 24, all other weights zero. The largest entropy charge is below .0065 by \code{numbers()}. Thus
\displaymathblock{CONE-47}{}{
B^2\le [2(1.645 H/128+.0065T)+Z/625]/.47 ,
}
since \(\sin^2\beta\le 2(1-\cos\beta)\).

For clarity, the coefficient bounds in \code{cuts()} follow from
\displaymathblock{CONE-48}{}{
|\widehat\eta_l|\le2/(n S_l),\qquad
0\le C_l\le l/(l+1)\quad(2\le l\le m).
}
For the latter use \(P_l\le(l-1)/(l+1),\ P_{n-l}\le1\) from \sectionlink{CORE}{5}{sec-CORE-5}. For special cuts the Fourier moduli equal \(2/n\) at nonzero even \(l\) and \(2|\cot(la)|/n\) at odd \(l\). Thus
\displaymathblock{CONE-49}{}{
L_x\le\frac{16}{\pi^2}\sum_{l\ge2}
\frac{1/(l+1)+2/128}{l^2}
}
in general, using \(\cot(la)\le n/(\pi l)\) up to \(m\) after combining with the cosine. In the special case restrict the sum to odd indices and add \(16(1+\log128)/128^2\) for the even indices. In either case truncate at 100 using integrals for the tail. For \(L_y\) use \(\csc^2 x\le1/x^2+.60\) up to \(\pi/2\) (the difference is increasing by pairing terms of the partial fraction expansion). This gives
\displaymathblock{CONE-50}{}{
L_y\le \frac8{\pi^2}(\pi^2/6-1.25)+2.4/128 .
}
In the special case the bound is \(2(\pi^2/6-1)/\pi^2+2/128\) by summing over odd \(l\) and adding the nonzero even contribution.

The final interval calculation \code{cuts()} uses hundredths for \(D\) and \(U\), the lower endpoints in \(T\le(.375-.506D-1.38U)/.59\), the upper endpoints for \(H\) and \(\max r_i^1\le1+U+\sqrt{2U}\), and \equationlink{CONE}{16}{CONE-42}. For special cuts \(L_x<.081,\ L_y<.15\) and the right side of \equationlink{CONE}{17}{CONE-46} is less than 1.9. For general cuts \(L_x<.27,\ L_y<.36\) and it is less than 2.7. These bounds are strictly below \(2s_n,4s_n\) respectively. Positivity in \equationlink{CORE}{A}{CORE-2} excludes the corresponding cuts. With \chapterref{BRIDGE} in \sectionlink{CONE}{7}{sec-CONE-7} this proves opposite matching for every even \(n\ge128\).

Use the three scripts indicated at the end of \chapterref{BRIDGE} and \code{uv run verify\_bootstrap.py}. Only the last needs python-flint.

\subsection{The finite moment certificates below 128}\label{sec-CONE-12}

For every even \(16\le n\le126\), the inequalities in \S\S\ref{sec-CONE-2}--\ref{sec-CONE-6} and the trial in \sectionlink{CONE}{8}{sec-CONE-8} give
\displaymathblock{CONE-51}{}{
D<.16,\qquad U<.09,\qquad D<9.5/n .
}
For the missing-contact test \equationlink{CONE}{1}{CONE-5} take \(L=.72,\ R=1.5\), since \(\Phi(.72)>.09/2,\ \Phi(1.5)>.09\). The checker compares the individual bounds directly to the right side of \equationlink{CONE}{1}{CONE-5}. For instance at 126 the successive estimates give \(D<.0692,\ U<.0224\) against a missing-contact cost above .0811. This proves the theorem by the walk argument of \sectionlink{CORE}{1}{sec-CORE-1}.

The verifier for this step is \filelink{plain_verify.py}{\code{plain\_verify.py}}.

The input is \filelink{plain_chain.jsonl}{\code{plain\_chain.jsonl}}, with one record per order. The calculation uses python-flint at 150 bits. The output in \filelink{proof-2106.log}{the verification record} includes the final \(D\) and \(U\) bounds and the cost at each order. The checker accepts only the inequalities specified below.

The verifier starts with a trial log bound \(\mu_0\) stored in millionths, verified by \equationlink{CONE}{11}{CONE-27} with the improved bound \(\|C^0(q)\|_A^2\le E\) in place of \(A^2/2\), where
\displaymathblock{CONE-52}{}{
E=2b'_2|\widehat f_1|^2+\tfrac12\sum_{h=3,5,\ldots,n-3} b'_{h+1}|\widehat f_h|^2 .
}
This is the exact norm squared before shrinkage, by \equationlink{CORE}{B}{CORE-7}. Use the same Fourier formula for the box upper bound \(B\), by \chapterref{BOX}.

There are three to six successive steps per order. At the first step use \(0<r\le1/S_k\) and unrestricted angles. Each later step uses the previous bounds \(D_0,U_0\) in \sectionlink{CONE}{5}{sec-CONE-5}. The angle certificate lists \(b\) in hundredths of a radian with zero denoting unrestricted. The check of \equationlink{CONE}{7}{CONE-16} and the length bound precede the next step. Each step proves \textbf{two} upper bounds, one for \(2d\), one for \(2T_1/n\), in units of \(10^{-4}\).

To describe the check of a single bound, regard \(d,Z=D^2/(2n^2),(X_k,I_k,E_k,T_k),\Omega_h\) as formal variables. The certificate gives nonnegative coefficients for the following inequalities, all with the stated direction and constants on the right.

\begin{itemize}
\item Use \(Y_1\le n^2(\sec(a/2)-1)/2,\ \sum t_k(T_k-Y_k)\le-\mu_0/2,\ Z\le d\) (or \(Z\le D_0 d/n^2\)), and \(Y_m+P_m\le0\).
\item Use \equationlink{CONE}{3}{CONE-8}. The verifier checks the two sufficient inequalities on each split price directly. Also use \equationlink{CONE}{5}{CONE-13}.
\item After the first step use the first inequality of \sectionlink{CONE}{6}{sec-CONE-6}, with \(D^2/n^2\) replaced by \(2dD_0/n^2\), and \equationlink{CONE}{10}{CONE-23} with \(S^2,V\) expressed in the covariances.
\end{itemize}

Add arbitrary signed multiples of both identities \equationlink{CONE}{4}{CONE-12}, with the right side subtracted from the left. The coefficients for these combinations are integers divided by \(10^{13}\). The combined right side must be strictly less than the output bound. For the left side subtract the target \(2d\) or \(2T_1/n\). The coefficients on \(d\) and \(Z\) must be nonnegative. On each covariance the remaining functional must be nonnegative on the positive semidefinite cone. At \(h=1\) check just the direction \((1,1)\), and at \(m\) check just the diagonal entries, as in \sectionlink{CONE}{3}{sec-CONE-3}. All other blocks use two diagonal signs and a determinant.

Finally, on each layer let \(x,i,e,t\) be the four coefficients, \(R\) the current length bound, \(H=1-\cos b\) or 2, and \(z=1-\cos\beta\). It remains to check
\displaymathblock{CONE-53}{}{
t\Phi(r)+x(r-1)^2+(e+2x)rz+(i-x)r^2z(2-z)\ge0,\qquad
0<r\le R,\quad 0\le z\le H.
}
The check is over the entire rectangle. Require \(t>0\). At \(z=0\) use decreasing \(\Phi(r)/(r-1)^2\) with continuous value \(1/2\) at one. At \(z=H\) the expression is \(t\Phi(r)+A r^2+B r+C\). Check \(R\) and all interior stationary points by
\(2t/r=B+t\pm\sqrt{(B+t)^2+8At}\). The zero end diverges to positive infinity. A minimum in the interior in \(z\) is needed only if \(x>i\) and the derivative is not already of fixed sign. Put \(b'=(e+2x)/(2(x-i))\). The only candidate has \(rz=r-b'\), giving
\(A=i,\ B=e,\ C=x-(x-i)b'^2\) in the same test, restricted to \(r(1-H)\le b'\le r\). Endpoints of this restriction other than \(R\) lie on the two \(z\) boundaries already checked. This proves the nonnegativity required for a dual certificate, with no assumption that a finite test grid finds a worst length, angle or covariance.

\section{Comparison on a prescribed graph below order 128}\label{sec:SECANT}
\begin{theorem}\label{th:finite} For every even \(16\le n\le126\), the maximum at diameter two is attained uniquely up to isometries and labeling. In boundary order every opposite pair is a diameter. Write \(n=2m\) and \(b=\lfloor(m+1)/3\rfloor\). The intermediate diameters have the word of three runs of lengths \(b,m-2b,b\), repeated with opposite signs. In particular the diameter graph consists of an \((n-3)\)-cycle with three pendant edges. Its three attachment vertices cut the cycle into paths of lengths \(2b-1,2(m-2b)-1,2b-1\).\end{theorem}

\sectionlink{SECANT}{7}{sec-SECANT-9} gives the exact answer as a distinguished zero of an explicit square system. At \(n=16\), for example, \(\log(M_{16}/16^{16})\) lies within \(10^{-20}\) of \(0.23609616937853451238\). The proof uses \chapterref{CONE} for matching and localization, the model estimates of \chapterref{BOX}, and a finite calculation with rigorous error bounds.

The main point of the comparison is that contacts give \emph{exact quadratic equalities} in the vertex coordinates. Even a coefficient of arbitrary sign times such an equality can be used in an upper bound. We use this freedom to cancel the large linear variation in the directions constrained by the contacts. The angular bounds then allow one quadratic form per graph, valid simultaneously on the whole region where a global optimizer can lie. A second use of the same comparison, at a certified stationary point, handles the equality case.

\subsection{Data at a putative optimizer}\label{sec-SECANT-1}

All normalizations are those of \chapterref{CONE} and \chapterref{FROZEN}. Set \(a=\pi/n,\ w_j=e^{2\mathrm i ja},\ u_j=e^{\mathrm i(2j+1)a},\ S_1=\sin a,\ C_1=\cos a,\ \epsilon=2S_1/n,\ A=n\tan(a/2)\). Write
\displaymathblock{SECANT-1}{}{
[z]_{ij}=(z_i-z_j)/(w_i-w_j),\qquad
\mu(z)=2\sum_{i<j}\log|[z]_{ij}|=\log(\Delta(z)/n^n).
}
The chord norm uses this unordered, unnormalized sum, and \(\|z\|_A=|[z]|_2\). Vertex and edge norms and brackets use normalized averages. Keep the mean-zero translation and the orientation of \chapterref{CONE} so that \(\langle z/w\rangle\) is real and positive. Write
\displaymathblock{SECANT-2}{}{
d_j=(z_j-z_{j+m})/2=w_j e^{\mathrm i\theta_j},\qquad
C_j=(z_j+z_{j+m})/2,\quad \Delta C_j=\epsilon u_j(q_j+\mathrm i p_j).
}
Here \(\Delta\) with a subscripted list denotes the next minus current entry. The intermediate unit direction is
\displaymathblock{SECANT-3}{}{
E_j=(d_j+d_{j+1}+\sigma_j\Delta C_j)/2
=u_j e^{\mathrm i\chi_j},\qquad \sigma_{j+m}=-\sigma_j .
}
Indeed a \(+1\) is the contact \(j+1,j+m\), and a \(-1\) the contact \(j,j+1+m\). These are the only options by \chapterref{CONE} and the exact contact count. The unit \(E\) lies strictly between the two neighboring unit \(d\) directions.

Use the individual final upper bounds \(D_0,U_0\) from \sectionlink{CONE}{12}{sec-CONE-12}. They bound \(n^2\langle1-\cos\theta\rangle\) and the edge entropy. Let \(r_-<1<r_+\) be outer bounds on every edge ratio, obtained from \(\Phi(r_\pm)\ge U_0\), with \(\Phi(r)=r-1-\log r\). Put
\displaymathblock{SECANT-4}{}{
\tau=\arccos(1-D_0/(2n)),\qquad
\delta=\max_{r=r_-,r_+}|2\arcsin(S_1r/2)-a|.
}
The principal angle satisfies \(|\theta_j|\le\tau\) by its two copies. Each turn from \(d\) to \(E\) or from \(E\) to the next \(d\) equals \(2\arcsin(S_1r/2)\) for one of the two edge ratios. Consequently
\displaymathblock{SECANT-5}{1}{
|\chi_j-\theta_j|,\ |\chi_j-\theta_{j+1}|\le\delta,\qquad
|\chi_j|\le\tau+\delta.
}
For clarity about lifts, the positive turns are below \(\pi\), since a longer turn is excluded by the antipodal order. The sum of the two turns in the slot equals \(2a+\theta_{j+1}-\theta_j\) modulo \(2\pi\), and the bounds above put both sides within an interval of length less than \(2\pi\). Thus the indicated differences are ordinary real differences after choosing the lift of \(\chi_j\).

For each separation \(k\le m\) use
\displaymathblock{SECANT-6}{}{
|[z]_{ij}|\le R_k,\qquad |\arg[z]_{ij}|\le B_k .
}
Here \(R_k\) is the smaller of \(1/\sin(ka)\) and \(k S_1 r_k^+/\sin(ka)\) with \(r_k^+\ge1,\ \Phi(r_k^+)\ge U_0/k\). Use the triangle inequality followed by Jensen on the \(k\) edges. The angles are certified by \equationlink{CONE}{7}{CONE-16} at the given \(D_0,U_0\). At \(m\) we can also use \(\tau\), and at one, \(\tau+\arcsin(S_1r_+/2)\). Indeed each edge is a signed difference of two consecutive directed diameters, so its direction relative to the regular edge is the average of their deviations plus or minus \(a/2\). More explicitly the two angles are \(h_j+(b_j-\sigma_j a_j)/2,\ h_j+(b_j+\sigma_j a_j)/2\), where \(h_j=(\theta_j+\theta_{j+1})/2,\ a_j=a+\Delta\theta_j/2,\ b_j=\chi_j-h_j\). The bound uses that both turns are at most \(2\arcsin(S_1r_+/2)\).

Use \sectionlink{CORE}{3}{sec-CORE-3} for the decomposition \(C=C^0(q)+v,\ p=\mathsf J q+p_v\) with \(q(v)=0\) and \((\mathsf J q)_j=2\Im(\widehat q_1 u_j)\). Use the operator \(T_n\), the energy \(V\) and the maximum \(B\) of \chapterref{BOX}, writing \(f=A\sigma\). A feasible reference independent of the actual word is the balanced trial \(w+C^0((A-\epsilon/12)\sigma_{\rm bal})\) of \sectionlink{CONE}{8}{sec-CONE-8}. Direct enclosure of its product gives
\displaymathblock{SECANT-7}{2}{
\mu_{\rm trial}> B-.56/n^2.
}
The file \filelink{secant_inputs.py}{\code{secant\_inputs.py}} checks the angle ranges in \equationlink{SECANT}{1}{SECANT-5}, the estimate \equationlink{SECANT}{2}{SECANT-7} and the chord bounds, using \filelink{secant_angles.json}{\code{secant\_angles.json}} only for proposed angles.

\subsection{A secant inequality}\label{sec-SECANT-2}

Let \(z^0\) be a reference and \(c^0=[z^0]_{ij}\) on a pair at separation \(k\). Put \(y=(z_i-z_j)/(z_i^0-z_j^0)-1\). With
\displaymathblock{SECANT-8}{}{
R=R_k/|c^0|,\quad b=B_k+|\arg c^0|<\pi/2,\qquad h=1-\cos b,
}
choose \(0<L<1,\ L(1+2R)\le3,\ K\ge1+2h(1+L)/((2-h)(1-L))\). Then
\displaymathblock{SECANT-9}{3}{
2\log |1+y|\le 2\Re y-L(\Re y)^2+K(\Im y)^2.
}
This is precisely the scalar proof of \equationlink{CONE}{13}{CONE-31} with zero entropy tax and zero angle charge. To recall it, let \(r=|1+y|,\ t=1-\cos(\arg(1+y))\). The difference of the right side and the left is
\displaymathblock{SECANT-10}{}{
2\Phi(r)-L(r-1)^2+rt\{(K+L)(2-t)r-2(1+L)\}.
}
It is concave in \(t\). The first two terms sum to a nonnegative number by the Jensen bound of \chapterref{CONE}, and for \(r\le1\) they sum to at least \((1-L)(1-r)^2\). At \(t=h\) the condition on \(K\) gives the required sign by the quadratic discriminant.

We first apply \equationlink{SECANT}{3}{SECANT-9} on whole classes of words for a preliminary restriction. After that restriction we apply \equationlink{SECANT}{3}{SECANT-9} with the actual reference coordinates on each word. Orders through 32 go directly to the latter step.

\subsection{Spectral restriction to high-energy words}\label{sec-SECANT-3}

We give the detail behind \filelink{secant_filter.py}{\code{secant\_filter.py}}. Put
\displaymathblock{SECANT-11}{}{
\begin{gathered}
t_j=\sin\theta_j,\quad r_j=1-\cos\theta_j,\quad Z=[d-w],\\[2pt]
\psi=\|t\|_A,\quad W=\sqrt{V(p_v)},\quad
\xi=\|q-f\|_2,\quad P_f=\|\mathsf J f\|_2.
\end{gathered}
}
Thus \(\langle t\rangle=0,\ \|r\|_A\le\tan\tau\,\psi\). Write
\displaymathblock{SECANT-12}{}{
\gamma=\max\gamma_l,\quad g_2^2=\sum_l\gamma_l^2,\quad
b_v=2/(n\min_{\gamma_l>0}\gamma_l),\quad c_v=1+n/(2(n-4)).
}
By the same proof as \equationlink{FROZEN}{4}{FROZEN-7}, with the actual constants, we have
\displaymathblock{SECANT-13}{}{
\begin{gathered}
\|p_v\|_2\le\sqrt{nb_v}\,W,\quad |[v]|_2^2\le c_v W^2,\quad
\|T_n f\|_\infty\le g_2\sqrt{A^2-P_f^2},\\
V(f)\le\gamma(A^2-P_f^2)/2,\qquad X=[C^0(f)],\\
n|X|_\infty\le A+\sqrt2 P_f,\qquad
|X|_2^2\le\min(c_v V(f)+P_f^2/2,A^2/2).
\end{gathered}
}
For the \(A^2/2\) bound see \sectionlink{CONE}{8}{sec-CONE-8}. Divide \(0\le P_f\le A\) into 40 equal bins \([p_-,p]\). Write \(V_*=\min(B,\gamma(A^2-p_-^2)/2)\),
\(x=(A+\sqrt2 p)/n,\ F=nx\sqrt{\min(c_v V_*+p^2/2,A^2/2)}\).

Use the reference \(z^0=w+C^0(f)\) and \(Y=[z-z^0]=Z+[v]+[C^0(q-f)]\). In \equationlink{SECANT}{3}{SECANT-9} use \(R=R_k/(1-x),\ b=B_k+\arcsin x\). Choose \(L\) slightly below or equal to \(\min(.79,3/(1+2R))\) and \(K\) just above its lower bound. With \(\lambda=.95/x\), set
\displaymathblock{SECANT-14}{}{
l_k=\frac{L\lambda/(\lambda+L)-\lambda x^2}{(1-x^2)^2},\qquad
k_k=\frac{K\lambda/(\lambda-K)+\lambda x^2}{(1-x^2)^2}.
}
As in \equationlink{FROZEN}{8}{FROZEN-20}, the quadratic part of \equationlink{SECANT}{3}{SECANT-9} is bounded by \(-l_k(\Re Y)^2+k_k(\Im Y)^2\). Denote the sum by \(\mathcal Q\).

\minorhead{sec-SECANT-4}{Fourier check}

For positive frequencies \(h\) up to \(m\) use the midpoint phase on each chord layer as in \equationlink{CONE}{4}{CONE-12}. Given lists \(a_k,b_k\) depending on \(h\), form
\displaymathblock{SECANT-15}{}{
L_h=\sum_k t_k(k_k b_k^2-l_k a_k^2),\quad
J_h=\sum_k t_k(l_k-k_k)a_k b_k,\quad
K_h=\sum_k t_k(k_k a_k^2-l_k b_k^2)
}
with layer weights \(t_k=2/n\) except \(t_m=1/n\). These weights are independent of the site list \(t\). We prove
\displaymathblock{SECANT-16}{4}{
\mathcal Q-(n-1)D/n\le -A_s\psi^2-B_s W^2+C_s\xi^2,\quad
D=n^2\langle r\rangle .
}
At even \(h\) take \(a_k=\cos(hka),\ b_k=\sin(hka)\cot(ka)\). The real and imaginary parts of \(Z\) on an offset are the average of \(-r\) plus half the \(t\) difference times the cotangent, and the average of \(t\) plus half the \(r\) difference times the cotangent, respectively. In coefficient variables \((\widehat r_h,\mathrm i\widehat t_h)\) the real and \(i\) times imaginary coefficients are thus \((-a_k,b_k)\) and \((-b_k,a_k)\) applied to these variables. Use the exact identity \(D=(n^2/2)\langle r^2+t^2\rangle\). Writing \(s=(n-1)/n,\ d_h=h(n-h)/n\), it suffices that
\displaymathblock{SECANT-17}{}{
\begin{pmatrix}
(L_h-s)/d_h-\eta &J_h/d_h\\
J_h/d_h &(K_h-s)/d_h+\eta\tan^2\tau+A_s
\end{pmatrix}\preceq0,\qquad \eta=2.5 .
}
Indeed the extra term summed with weight \(n^2 d_h/2\) per frequency is \(\eta(\tan^2\tau\,\psi^2-\|r\|_A^2)\ge0\). The mean contributes a nonpositive term.

At odd \(h\) take \(a_k=A_{hk}, b_k=B_{hk}\) from \equationlink{CONE}{4}{CONE-12}. For the variables \((\widehat{p-\mathsf J f}_h,\mathrm i\widehat{q-f}_h)\), the real and \(i\) times imaginary chord coefficients now use \((a_k,-b_k)/n,(b_k,-a_k)/n\). It suffices that
\displaymathblock{SECANT-18}{}{
\begin{pmatrix}
L_h+B_s\gamma_h &J_h\\ J_h &K_h-2C_s
\end{pmatrix}\preceq0\quad(h\ge3),\qquad
L_1+K_1-2J_1\le2C_s .
}
At one the variables are negatives of each other by closure. At a self-conjugate frequency testing the entire matrix is sufficient. The function \code{spectral()} chooses \(C_s\) at least .3, increasing it to satisfy the first harmonic and to exceed \(K_h/2\) on the remaining odd list. It uses the Schur complements to choose \(A_s,B_s\) rounded downward. These tests prove \equationlink{SECANT}{4}{SECANT-16}.

\minorhead{sec-SECANT-5}{Costs of the linear term}

Put \(y=n\psi,\ z=n W\). We have \(|Z|_2\le(1+1.3\tan\tau)\psi\). In fact \(\|wt\|_A\le\psi\) by zero mean, while
\(\|wr\|_A^2\le\|r\|_A^2+n^2\|r\|_2^2/2\).
Use \(r\le|t|\tan(\tau/2)\) and \(n\|t\|_2\le\sqrt{n/(n-2)}\,\psi\). The parity calculation preceding \equationlink{FROZEN}{9}{FROZEN-26}, now for \(Y=Z+[v]+[C^0(q-f)]\), gives
\displaymathblock{SECANT-19}{5}{
\begin{aligned}
n^2(B-V(f))\ \le\ &
.56+\frac{F^2}{2(1-x^2)}-A_s y^2-B_s z^2+C_s(n\xi)^2\\
&+\frac{2F}{1-x^2}
\left((1+1.3\tan\tau)y+x(\sqrt{c_v}z+n\xi/\sqrt2)\right)
+n^2\langle T_n f,q-f\rangle .
\end{aligned}
}
Indeed the reference contributes at most \(V(f)+|X^2|_2^2/(2(1-x^2))\). The denominator expansion of \(2\Re\sum Y/(1+X)\) gives \(-sD\) and \(-2\Re\sum YX=\langle T_n f,q-f\rangle\) before its tail. Use \equationlink{SECANT}{2}{SECANT-7} and \equationlink{SECANT}{4}{SECANT-16}.

The following bound on \(\xi\) keeps its Cauchy--Schwarz cost small. Put \(t_e=\tan((\tau+\delta)/2)\), \(a_j^*=\tan(\theta_j/2),\ e_j^*=\tan(\chi_j/2)\). Project the difference from the regular \(d\) and unit intermediate reference onto the two midpoint axes. Since \(\cos\chi-1=-\tan(\chi/2)\sin\chi\), this gives
\displaymathblock{SECANT-20}{6}{
q_j-f_j-\sigma_j n\Delta t_j/2
=\frac{\sigma_j C_1}{\epsilon}
\sum_{i=j,j+1}(a_i^*-e_j^*)t_i
+\sigma_j e_j^* n\Delta r_j/2-e_j^*p_j.
}
Each \(|a_i^*-e_j^*|\le (1+t_e^2)\delta/2\) by \equationlink{SECANT}{1}{SECANT-5}.
Write \(d_t=\sqrt{n/(n-2)},\ d_\theta=d_t/\cos\tau,\ o=\sqrt{8/n}\), so that \(n\|\theta\|_2\le d_\theta\psi\) and \(n\|\Delta t\|_2/2\le o\psi\). We use
\displaymathblock{SECANT-21}{}{
\begin{gathered}
p_\infty=n(r_+-1)/\sqrt2+(D_0+n^2(\sec(a/2)-1))/2,\\[2pt]
q_\infty=n S_1 r_+^2/(2\cos\tau)+\tan\tau\,p_\infty,\qquad
\kappa=(a+\delta)/\sin(a+\delta).
\end{gathered}
}
These are valid sup bounds for \(p\) and \(q\). Use the argument of \equationlink{FROZEN}{6}{FROZEN-13}, now with total squared edge radial error bounded by \((r_+-1)^2\) by the increasing ratio \((r-1)^2/\Phi(r)\). Also \(\chi=h+b\) and
\(\sin b_j=\sigma_j\epsilon(p_j\cos h_j-q_j\sin h_j)/2\)
by \equationlink{FROZEN}{5}{FROZEN-12}, with \(|b_j|\le a+\delta\). Hence
\displaymathblock{SECANT-22}{}{
\|e^*\mathsf J f\|_2\le c_0\left[d_\theta\psi/n+
\frac{\kappa\epsilon}{2}(\|p\|_2+q_\infty d_\theta\psi/n)\right],
\qquad c_0=\sqrt2p(1+t_e^2)/2 .
}
In the last term of \equationlink{SECANT}{6}{SECANT-20} use this bound plus \(t_e(\xi+\sqrt{nb_v} W)\) for the remaining harmonics and change in \(q\). With \(p_1=c_0\kappa\epsilon/2,\ e=t_e+p_1\) the result is
\displaymathblock{SECANT-23}{7}{
\begin{aligned}
n\xi\le L_\xi&=\frac{(o+S_0)y+e\sqrt{nb_v}\,z+np_1 p}{1-e},\\
S_0&=\frac{C_1\delta(1+t_e^2)d_t}{\epsilon n}
+t_e o\tan\tau+\frac{c_0d_\theta}n(1+\kappa\epsilon q_\infty/2).
\end{aligned}
}
Here \(p\) without a norm in the scalar formulas is the upper bin endpoint.

Finally use \(q-f=\sigma n\Delta\theta/2+\mathrm{error}\) as in \equationlink{FROZEN}{12}{FROZEN-32}. In the angular term \(\sigma T_n f\) has standard deviation at most \(\gamma A/2\), since its mean is \(2V(f)/A\) and the second moment is at most \(2\gamma V(f)\). With \(p_2=p+\sqrt{b_v/n}\,z+L_\xi/n,\ H_*=2(1-\cos(a+\delta))/\epsilon\), we obtain
\displaymathblock{SECANT-24}{}{
\begin{aligned}
n^2\langle T_n f,q-f\rangle\le&
\frac{\gamma A\sqrt{8n}}{2\cos\tau}\,y+
g_2\sqrt{A^2-p_-^2}\left[
\left(\frac8{n^3\epsilon\cos^2\tau}+\frac{.53 H_*d_\theta^2}{n^2}\right)y^2
+\frac{d_\theta}{\cos\tau}y p_2\right.\\
&\left.\hspace{12mm}+
\frac{\epsilon n^2}{2(1+\cos(a+\delta))\cos\tau}
(p_2+q_\infty d_\theta y/n^2)^2\right].
\end{aligned}
}
The four terms in square brackets correspond to the Taylor remainder of \(2(1-\cos a_j)/\epsilon\), the factor \(\sec h_j-1\le.53h_j^2\), the product \(p_j\tan h_j\) and the term from \(1-\cos b_j\), respectively. Use \(\|\theta\|_A\le\psi/\cos\tau\).

Insert \equationlink{SECANT}{7}{SECANT-23} and this last inequality into \equationlink{SECANT}{5}{SECANT-19}. The maximum of the quadratic polynomial over all real \(y,z\) is evaluated by completing the square, checking negative definiteness. Discard bins whose upper bound is strictly below \(n^2(B-V_*)\). This proves the following thresholds \(n^2(B-V(f))<L_n\) in \filelink{proof-2106.log}{the verification record}.

\begin{center}
\renewcommand{\arraystretch}{1.1}\begin{tabular}{cccccc}
\toprule
\color{teal}\bfseries \(n\) & \color{teal}\bfseries 34 & \color{teal}\bfseries 36 & \color{teal}\bfseries 38, 40 & \color{teal}\bfseries 42, 44, 46 & \color{teal}\bfseries 48 to 126\\
\midrule
\(L_n\) & 70 & 55 & 48 & 43 & 52\\
\bottomrule
\end{tabular}\end{center}

\subsection{Covering the words by improvement}\label{sec-SECANT-6}

For \(n\le40\) enumerate every length-\(m\) half-word modulo the dihedral action on its antiperiodic extension. Global sign reversal is included by shifting \(m\). The orbit test uses all length-\(m\) windows starting at the first \(n\) positions of the three half-words \(s,-s,s\), and the same windows for the reflected half-word. From 34 use the thresholds in \sectionlink{SECANT}{3}{sec-SECANT-3}.

For \(42\le n\le126\) we give an improvement argument so that only a short list needs to be searched. By \filelink{near_improve.py}{\code{near\_improve.py}}, every word above the threshold either satisfies the six-arc localization (\ref{sec:BOX}.3) of \chapterref{BOX}, or \textbf{has a single flip improving the model}. Here a flip includes the antipodal slot. The proof is the integer calculation in \subpair{BOX}{1}{5}, using \(B-L_n/n^2\) as lower threshold but \(4A K_n(0)/n\) as cutoff in the potential test. A wrong sign outside the arcs with potential above the negative of this cutoff can be flipped with strictly positive gain. In the two sectors through phase \(3\pi/8\), use the triples \((p,q,t)\) of \equationlink{BOX}{4}{BOX-8} given by
\displaymathblock{SECANT-25}{}{
(.50,.23,.50),\quad (.45,.37,.5139) \quad (n<80),
\qquad (.60,.25,.60),\quad (.60,.50,.6915) \quad (n\ge80).
}
The lower \(t\) values follow by the endpoint comparisons there. The remainder of that proof is unchanged. For a localized word the interval move of \sectionlink{BOX}{4}{sec-BOX-11} improves it if an arc is not sorted, and otherwise a single slot transfer improves any nonbalanced triple. The interval move changes two signs in a common open arc of width \(\pi/12\), so their step separation is strictly below \(n/24\). None of the gains need exceed the threshold. Repeating strictly improving moves stays within the threshold and ends at a balanced word.

Reverse these moves. Start the search at the balanced orbit. For each visited class test all single flips and all two-flips with cyclic step separation strictly below \(n/24\), modulo \(m\) with the antipodal convention. Retain every neighbor passing the threshold test and continue until the set stabilizes. This includes all words that could win. In the threshold test the value is computed using the integer kernel with scale \(10^{52}\) from \filelink{finite_box.py}{\code{finite\_box.py}}. If \(N_k\) is the number of sign disagreements over a half-period at shift \(k\), then
\displaymathblock{SECANT-26}{}{
V(f)=\frac{4A^2}{n^2}\sum_{k=0}^{m-1} K_n(k)(m-2N_k).
}
This follows by grouping the convolution into shifts. The fixed point error in each resulting value is below \(10^{-14}\) by \sectionlink{BOX}{5}{sec-BOX-12}. The script retains values within an extra \(10^{-7}\) in the scaled threshold \(n^2(B-V)\). Thus no boundary convention is needed for uncertain values. The output of \filelink{secant_words.py}{\code{secant\_words.py}} contains 2,706 orbits including the 56 balanced ones.

\subsection{The quadratic form for an individual graph}\label{sec-SECANT-7}

Fix the word \(\sigma\). In the first comparison (exclusion) take \(z^0=w+C^0(f)\). In the second (uniqueness) take the stationary \(z^0\) of \sectionlink{SECANT}{7}{sec-SECANT-9}. Write \(x=z-z^0\) for the trial displacement, now a complex list or a real vector of length \(2n\). The actual \(z\) is a global optimizer obeying \equationlink{SECANT}{1}{SECANT-5}. Both lists satisfy the two translation gauges and the rotation gauge. For the exclusion, use regular matching directions and regular intermediate directions \(u_j\) as auxiliary references. The latter need not be the intermediate vectors of \(z^0\) itself.

On the linear displacement define, with \(m\)-periodic extension of \(R\) and \(T\),
\displaymathblock{SECANT-27}{}{
-R_j+\mathrm i T_j=\frac{x_j-x_{j+m}}{2w_j},\quad
Q_j+\mathrm i P_j=
\frac{\Delta(x_j+x_{j+m})}{2\epsilon u_j},\qquad
\Omega_Y=n\Delta Y/2 .
}
For uniqueness the reference angle deviations \(\theta^0,\chi^0\) satisfy
\displaymathblock{SECANT-28}{8}{
|\theta_j^0|<.02,\quad |\theta_i^0-\chi_j^0|<.02\quad(i=j,j+1),\qquad
\|\sin\theta^0\|_A<.10 .
}
For exclusion use \(\theta^0=\chi^0=0\) in the auxiliary reference. Let \(a_0=.02\) for uniqueness and zero otherwise. Set
\displaymathblock{SECANT-29}{}{
\rho=\tan((\tau+a_0)/2),\qquad \chi=\tan((\tau+\delta+2a_0)/2),
\quad \alpha=C_1(\delta+a_0)(1+\chi^2)/(n\epsilon).
}
We need three inequalities on the actual displacement. First
\displaymathblock{SECANT-30}{9}{
\|R\|_2^2\le\rho^2\|T\|_2^2,\qquad
\|R\|_A^2\le K_*^2\|T\|_A^2,\qquad
K_*=\tan\tau+\mathbf1_{\rm uniqueness}
\frac{.10\sqrt{2\mathcal H_{m-1}}}{n\cos^3\tau}.
}
Indeed \(R_j/T_j=\tan((\theta_j+\theta_j^0)/2)\) when defined. For the second bound write \(R_j=F(t_j^0+T_j)-F(t_j^0)\), \(t_j^0=\sin\theta_j^0,\ F(t)=1-\sqrt{1-t^2}\). On the relevant interval \(|F'|\le\tan\tau,\ |F''|\le\sec^3\tau\) since \(a_0\le\tau\). On the line segment joining \((t_i^0,T_i)\) to \((t_j^0,T_j)\) both sine arguments stay in the interval. Integrating the derivative along this segment gives
\displaymathblock{SECANT-31}{}{
|R_i-R_j|\le\tan\tau\,|T_i-T_j|+
\sec^3\tau\|T\|_\infty |t_i^0-t_j^0|.
}
Now \(T\) has mean zero by the orientation gauges, so use the harmonic sum in \equationlink{FROZEN}{2}{FROZEN-4} with no mean term.

The third bound is
\displaymathblock{SECANT-32}{10}{
\|Q-\sigma\Omega_T\|_2^2\le
\frac{\alpha^2 n^2}{.4}\|T\|_2^2+
\frac{\chi^2}{.03}\|\Omega_R\|_2^2+
\frac{\chi^2}{.57}\|\widetilde P\|_2^2 .
}
Here \(\widetilde P=P\) for uniqueness, \(P+\mathsf J f\) for exclusion. To prove it repeat \equationlink{SECANT}{6}{SECANT-20} on the difference of two angle lists. The matching cosine loss divided by the change of sine uses \(a_i^*=\tan((\theta_i+\theta_i^0)/2)\), the crossing uses \(e_j^*=\tan((\chi_j+\chi_j^0)/2)\). Thus
\displaymathblock{SECANT-33}{}{
Q_j-\sigma_j(\Omega_T)_j
=\frac{\sigma_j C_1}{\epsilon}
\sum_{i=j,j+1}(a_i^*-e_j^*)T_i+
\sigma_j e_j^*(\Omega_R)_j-e_j^*\widetilde P_j.
}
In exclusion the change from the auxiliary reference \(E^0=u\) has \(q\) increment \(q-f\) and \(p\) increment equal to the entire \(p\), explaining the extra term. The first norm is bounded by \(\alpha n\|T\|_2\) by \equationlink{SECANT}{1}{SECANT-5},\equationlink{SECANT}{8}{SECANT-28} and the derivative of tangent. Use \(|e_j^*|\le\chi\) and weighted Cauchy--Schwarz with the three positive weights summing to one.

For a contact \(e=(i,j)\), write \(C_e(z)=|z_i-z_j|^2/4-1\) and let \(\mathcal E\) be the \(n\) contacts from the fixed word. For every pair put \(y_{ij}=(x_i-x_j)/(z_i^0-z_j^0)\). Choose
\displaymathblock{SECANT-34}{}{
L_{ij}=\min(.70,3/(1+2R))-10^{-12},\qquad
K_{ij}=1+\frac{2h(1+L_{ij})}{(2-h)(1-L_{ij})}+10^{-12}
}
with \(R,h\) from \equationlink{SECANT}{3}{SECANT-9}. The interval implementation uses \(\min(a,b)=(a+b-|a-b|)/2\). Define the upper polynomial
\displaymathblock{SECANT-35}{}{
\mathcal P(x)=\mu(z^0)-\mu_{\rm target}
+2\Re\sum y_{ij}+
\sum\{K_{ij}(\Im y_{ij})^2-L_{ij}(\Re y_{ij})^2\}
-\sum_{e\in\mathcal E}\lambda_e C_e(z^0+x).
}
The target is \(\mu_{\rm trial}\) for exclusion and \(\mu(z^0)\) for uniqueness. In either case by \equationlink{SECANT}{3}{SECANT-9} and the actual contact equalities,
\(\mu(z)-\mu_{\rm target}\le\mathcal P(x)\).
For exclusion the \(\lambda_e\) are arbitrary real numbers. For uniqueness they are the stationary multipliers. In that case the constant vanishes and the linear term is a linear combination of gauges, hence also vanishes on the displacement.

Add to \(\mathcal P\) the right minus left sides of \equationlink{SECANT}{9}{SECANT-30}, with positive multipliers \(.6 n^2,2\), respectively, and of \equationlink{SECANT}{10}{SECANT-32} with multiplier .4. Subtract \(|\sum_i x_i|^2+(\sum_i T_i)^2\), identically zero on actual displacements. The resulting polynomial remains an upper bound. For exclusion homogenize the constant coordinate as the final row and column of the matrix. A strictly negative definite matrix excludes this word since the final coordinate is one. For uniqueness omit the zero constant and the gauge-linear term, and use the homogeneous matrix on \(2n\) variables. Strict negative definiteness forces every maximizer in that word to equal \(z^0\), since \(z^0\) is feasible.

\subsection{Matrix construction and strict exclusion}\label{sec-SECANT-8}

The lower triangle is computed by \filelink{secant_matrix.py}{\code{secant\_matrix.py}}. The variables are the real and imaginary parts of the displacement, interleaved by vertex. For a pair write \(a+\mathrm i b=1/(z_i^0-z_j^0)\) temporarily. The quadratic block on the real and imaginary parts of \(x_i-x_j\) has entries
\displaymathblock{SECANT-36}{}{
-La^2+Kb^2,\quad (L+K)ab,\quad Ka^2-Lb^2
}
in order \(11,12,22\). A contact adds \(-\lambda_e/4\) to both diagonals of this block. The helper \code{pair()} adds the block and its two cross blocks in the vertex variables. For \equationlink{SECANT}{9}{SECANT-30}, \equationlink{SECANT}{10}{SECANT-32} the helper \code{add()} adds a scalar multiple of an outer product. For instance summing the four copies of a pair at half-word indices \(i<j<m\) in \(\|R\|_A^2\) gives coefficient \((1/\sin^2((j-i)a)+1/\sin^2((m-j+i)a))/2\) on \((R_i-R_j)^2\). The factor two in the multiplier of this inequality removes that denominator.

To specify a reproducible choice of multipliers in exclusion, let \(g_i=2\sum_{j\ne i}1/(z_i^0-z_j^0)\) and
\displaymathblock{SECANT-37}{}{
a_j-\mathrm i b_j=\epsilon u_j\sum_{i>j}g_i,\qquad
e_j=\frac{\sigma_j}{\epsilon}\big((a_j-a_{j+m})/2-(\mathsf J b)_j\big).
}
Use \(2e_j\) for the jth crossing and
\displaymathblock{SECANT-38}{}{
\lambda_j=\tfrac12\Re(g_j w_j+g_{j+m}w_{j+m})-C_1(e_j+e_{j-1})
}
for the jth matching contact, each for \(0\le j<m\). This choice comes from the gradients in \(q\) and radial directions. Its only requirement is that the resulting matrix pass the strict sign test, since each contact equality is exact.

The sign test itself is the following. For a proposed negative definite matrix \(M\), a floating point Cholesky factor of \(-M-10^{-6}I\) is multiplied by \(10^{12}\) and rounded toward zero to give an integer matrix \(Z\). Compute \(ZZ^\top\) by integer multiplication. For every row check
\displaymathblock{SECANT-39}{}{
N_{ii}>\sum_{j\ne i}|N_{ij}|,\qquad N=-10^{24}M-ZZ^\top
}
with Arb enclosures. Then \(N\) is positive definite by the elementary inequality \(2|x_i x_j|\le x_i^2+x_j^2\). This proves the required sign of \(M\) regardless of accuracy of the proposed Cholesky factor. For the 2,650 nonbalanced orbits retained through \sectionlink{SECANT}{4}{sec-SECANT-6} all tests passed, see \filelink{proof-2106.log}{the verification record}. The balanced graph alone remains.

\subsection{The winning stationary root and exact value}\label{sec-SECANT-9}

Use the canonical balanced half-word of plus, minus, plus runs of lengths \(b,m-2b,b\) and append its negative. For this word solve the real square system of size \(3n+3\) consisting of the first derivatives in \(z\) and in all multipliers of
\displaymathblock{SECANT-40}{11}{
\mu(z)-\sum_{e\in\mathcal E}\lambda_e C_e(z)
-\alpha\sum\Re z_i-\beta\sum\Im z_i-\gamma\sum\Im(z_i/w_i).
}
Let \(f(y)=0\) denote this system, with \(y\) the concatenation of interleaved real vertex coordinates, matching multipliers, crossing multipliers and the final three real multipliers. The root specified below is unique. At its \(z\) coordinates the answer is
\displaymathblock{SECANT-41}{}{
M_n=\prod_{i<j}|z_i-z_j|^2.
}
All equations in \equationlink{SECANT}{11}{SECANT-40} after differentiation are rational in the variables, with algebraic constants. Distinctness, also checked, permits clearing the denominators.

One exact isolating prescription is the following set of conditions on a root. The prescribed contact pairs are the only diameters, all pair lengths are at most two and strictly positive, the angle bounds and norm in \equationlink{SECANT}{8}{SECANT-28} hold, and the homogeneous matrix of \sectionlink{SECANT}{5}{sec-SECANT-7} is strictly negative definite for that root using its own multipliers. In defining the angle deviations take principal differences from the unit directions \(w_j,u_j\). Use the exact minimum for \(L\) before subtracting \(10^{-12}\) in \sectionlink{SECANT}{5}{sec-SECANT-7}. Any such root is the same \(z\) by the global comparison, since an actual optimizer has this word. Multipliers are unique as well, by invertibility of the Jacobian at the verified root and linearity in the multipliers. Alternatively the explicit small cube in \filelink{secant_root.py}{\code{secant\_root.py}} gives an isolating neighborhood directly.

Here is the interval proof of existence, independent of which approximate roots a numerical iteration proposes. The code uses the actual residual and Jacobian, writing \(J=f'\). For a pair difference with coordinates \(a,b\), the contribution of the log product to the gradient on the difference is \(u(a,b)\), \(u=2/(a^2+b^2)\). The Hessian on the difference is \(uI-u^2(a,b)^\top(a,b)\), with the row convention for \((a,b)\). Add the constant contact Hessian and the rows and columns for the constraints in \equationlink{SECANT}{11}{SECANT-40}.

A few Newton steps followed by residual corrections propose a center \(y_0\) and real preconditioner \(E\). The verifier checks at this center with \(h=10^{-23}\)
\displaymathblock{SECANT-42}{}{
\|E f(y_0)\|_\infty<h/4,\qquad
\|E\|_\infty<10^{10},\qquad \|I-EJ(y_0)\|_\infty<.1 .
}
All matrix norms are maximum absolute row sums. In the full closed sup cube of radius \(h\) the code also verifies that every pair distance exceeds .021. On this cube \(\|J(y)-J(y_0)\|_\infty\le10^{10}h\). Indeed the entries of the log block are signed real and imaginary parts of \(2/(z_i-z_j)^2\), changing by at most \(12h/.02^3\) since a difference moves by less than \(3h\). There are at most \(4(n-1)\) contributions per row. Contact and gauge terms add less than \(10nh\), directly from their quadratic formulas. Thus \(y\mapsto y-Ef(y)\) contracts the closed cube into itself with Lipschitz constant below \(1/4\). Also \(E\) is invertible since its product with \(J(y_0)\) is. There is a unique root there with invertible Jacobian.

On this enclosure the verifier checks feasibility, \equationlink{SECANT}{8}{SECANT-28}, the objective against the trial, and the homogeneous matrix sign test. The prescribed distances equal two by the equations. The check of \equationlink{SECANT}{8}{SECANT-28} uses real parts compared to \(\cos(.02)\) on the unit directions and on their relative rotations. All 56 root checks passed, see \filelink{proof-2106.log}{the verification record}. As explained in \sectionlink{SECANT}{5}{sec-SECANT-7}, the stationary point is the only maximizer with that labeling in the stated gauges. Cyclic shifts, sign reversal and reflection are realized by cyclic relabeling and possibly reflecting the configuration. This proves uniqueness up to isometry and labeling. The symmetry and path count follow from the same argument as \sectionlink{CORE}{1}{sec-CORE-1}.

\subsection{Reproduction}\label{sec-SECANT-10}

Use the \chapterref{CONE} calculations first, in particular the verification of \filelink{plain_chain.jsonl}{\code{plain\_chain.jsonl}}.

The input files are \filelink{plain_chain.jsonl}{\code{plain\_chain.jsonl}} and \filelink{secant_angles.json}{\code{secant\_angles.json}}. The checks use \filelink{plain_verify.py}{\code{plain\_verify.py}}, \filelink{finite_box.py}{\code{finite\_box.py}} and \filelink{near_improve.py}{\code{near\_improve.py}}. Scripts include the dependencies in their headers. The first three checks require only python-flint in addition to the standard library. The last two also use NumPy and SciPy for proposals. The matrix and root proofs use interval tests or integer inequalities for every required sign or norm bound.

\section{The maximizing sign pattern and its unique realization}\label{sec:FROZEN}
\begin{theorem}\label{th:uniform}
Proposition~\ref{p:pattern} holds for every even \(n\ge128\).
\end{theorem}

By Theorem~\ref{th:pairs} the diameters can be encoded by signs.
Theorem~\ref{th:signs} singles out the balanced words, but the gap
to the next value is only of order \(n^{-2}\). We separate the
displacement forced by the crossing diameters from the free
displacement. The former depends on the signs and can be large enough
to affect the comparison. The latter costs a definite quadratic
amount. A uniform estimate first reduces the list of signs. Estimating
the forced term again for the surviving words decides the comparison.
Finally we prove strict concavity in a neighborhood containing every
maximizer with the chosen signs.

\subsection{Coordinates and consequences of matching}\label{sec-FROZEN-1}

Use \subpair{CORE}{2}{3}, writing \(a=\pi/n,\ A=A_n=n\tan(a/2)\le1.571,\ \epsilon=2\sin a/n\). Norms on vertex and edge lists are normalized, and the chord norm is the unnormalized Euclidean norm over unordered pairs. Thus \([u]_{ij}=(u_i-u_j)/(w_i-w_j),\ \|u\|_A=|[u]|_2\), where \(w_j=e^{2\mathrm i j a}\). The same letter \(A\) in the subscript stands for the norm of \sectionlink{CORE}{2}{sec-CORE-2}. Keep the orientation of \chapterref{CONE}, so the mean of \(z_j/w_j\) is real and positive. By matching and centering, write
\displaymathblock{FROZEN-1}{}{
z=d+C,\quad d_j=w_j e^{\mathrm i\theta_j},\quad
C=C^0(q)+v,\qquad
\Delta C_j=\epsilon e^{\mathrm i(2j+1)a}(q_j+\mathrm i p_j),\quad
p=\mathsf Jq+p_v.
}
Here \(\theta\) is half-periodic with \(\langle\sin\theta\rangle=0\), \(C\) and \(v\) are half-periodic and mean zero, and \(q\) and \(p\) are real antiperiodic. The first harmonic \(\mathsf Jq\) completes closure, and \(q(v)=0\). Write \(T_n,V,B\) for the operator, quadratic energy and best sign value of \chapterref{BOX}. In this proof use
\displaymathblock{FROZEN-2}{}{
S=\|\theta\|_A,\quad W=\sqrt{V(p_v)},\quad Q=\|q\|_2,\quad P=\|\mathsf Jq\|_2,\quad
D_\theta=n^2\langle\theta^2\rangle/2,\quad \tau=\|\theta\|_\infty .
}
In particular \(W\) here uses the multiplier norm. We will use \(N=128,\ \kappa=\sqrt{n/N},\ M=\sqrt{nN}=N\kappa,\ d_*=.509,\ c=4.32,\ \gamma=.251,\ b_*=.85\).

With \(D=n^2\langle1-\cos\theta\rangle\), \chapterref{CONE} gives
\displaymathblock{FROZEN-3}{1}{
.506D+.59T+1.38U<.375,\quad T\ge U,\quad
H\le1.985,\quad .47<|[z]|<1.8,\quad |\arg[z]|<.27.
}
Here \(T\) is the full chord entropy and \(U\) the edge entropy. On edges the angle bound follows from \(r(1-\cos\beta)\le H/n\), \(r>.47\). Using the two entries at a maximum angle, and bounding the mean by
\(|\langle\theta\rangle|\le\tau^2\|\theta\|_2/6\), we have
\displaymathblock{FROZEN-4}{2}{
\tau\le.078,\qquad
(1-\tau^2/12)D_\theta\le D\le D_\theta,\qquad
D_\theta\le d_* S^2,\qquad n\tau\le c\kappa S.
}
Indeed \(D<.75\) and \(2n(1-\cos\tau)\le D\). At nonzero frequencies of \(\theta\), \(l(n-l)\ge2(n-2)\) in \equationlink{CORE}{B}{CORE-7}, proving the third bound. For the last use Cauchy--Schwarz on the nonconstant coefficients, with
\(\sum_{0<l<n,\ l\ {\rm even}}1/(l(n-l))=\mathcal H_{m-1}/n\) for the harmonic number \(\mathcal H\), and \(\sqrt{2\mathcal H_{m-1}}\le\sqrt{2(1+\log(n/2))}<4.3\kappa\), since the square divided by \(n\) decreases from 128. Add the small mean above. The factor \(\kappa\) will be absorbed first by a bound on \(MS\) and then by a bound on \(nS\).

Put
\displaymathblock{FROZEN-5}{}{
X=[C^0(q)],\quad Z=[d-w],\quad Y=Z+[v],\qquad
\Omega=n\Delta\theta/2,\quad h_j=(\theta_j+\theta_{j+1})/2 .
}
The following inequalities will be used with all orders in the stated range.
\displaymathblock{FROZEN-6}{3}{
\begin{gathered}
\|\Omega\|_2\le\sqrt{8/n}S,\quad \|\Omega\|_\infty\le2S,\quad
|Z|_\infty\le .64 S+\tau,\quad |Z|_2\le (1+1.4\tau)S,\\
|\Re Z|_2\ge\sqrt{\cos^2\tau\, S^2-D_\theta/2}
-\tau\sqrt{D_\theta}/2,\qquad
|\Im Z|_2\le\sqrt{D_\theta/2}+\tau S .
\end{gathered}
}
For \(\Omega\) use \(\sin^2(la)\le4l(n-l)/n^2\) in the Fourier norm, and then half-periodicity. At separation \(k\le m\), summing \(k\) differences gives \(|\theta_{j+k}-\theta_j|\le4\sqrt{k}S/n\). Since \(\sin(ka)\ge\sqrt{k}\sin a\) (directly for \(k\) equal to two and by \(2k/n\) from three), the sine ratio in \([d]\) differs from one by at most \(.64 S\). The phase gives at most another \(\tau\). The linearization \([\mathrm i w\theta]\) has norm squared
\(S^2-n\langle\theta^2\rangle/2+n^2\langle\theta\rangle^2/2\le S^2\).
For the last inequality use \(n\tau^4/36\le(1.001D)^2/(36n)<.000123\), by \(2n(1-\cos\tau)\le D\), together with the bound on \(|\langle\theta\rangle|\) in \equationlink{FROZEN}{2}{FROZEN-4}.
The nonlinear remainder is at most \(\tau S+\tau\sqrt{D_\theta}/2\) by differencing \(e^{\mathrm i\theta}-1-\mathrm i\theta\) and the factor \(w\) separately. For the last two bounds set \(t=\sin\theta,\ r=1-\cos\theta\). Up to signs the real part combines \(\cot(ka)(t_i-t_j)/2\) and \((r_i+r_j)/2\). The cotangent term has squared norm \(\|t\|_A^2-n^2\|t\|_2^2/4\) since \(\langle t\rangle=0\), and \(\|t\|_A\ge\cos\tau\,S\). The other term has norm at most \(n\|r\|_2/\sqrt2\le \tau\sqrt{D_\theta}/2\). The imaginary part uses \((t_i+t_j)/2\) and the cotangent term of \(r\), for which \(\|r\|_A\le\tau S\).

\subsection{Center bounds}\label{sec-FROZEN-2}

With the multiplier convention of \chapterref{BOX} and \sectionlink{CORE}{2}{sec-CORE-2},
\displaymathblock{FROZEN-7}{4}{
\begin{gathered}
V(q)\le\tfrac{\gamma}{2}(Q^2-P^2),\qquad
|X|_2^2\le 1.52 V(q)+P^2/2
\le Q^2/2-(1/\gamma-1.52)V(q),\\[2pt]n|X|_\infty\le\|q\|_\infty+\sqrt2 P,\quad
|[v]|_2^2\le1.52 W^2,\quad |\Im[v]|_2^2\le .26 W^2,\\
|\Re[v]|_2^2=W^2+|\Im[v]|_2^2,\quad \Re\sum [v]X=0,\\
\|p_v\|_2\le\sqrt{b_*n}\,W,\quad \|p_v\|_\infty\le .653 nW,\quad
|[v]|_\infty\le.653 W,\\
\|T_n q\|_\infty\le.63 Q,\qquad \|\Delta T_n q\|_2\le 2\pi Q/n .
\end{gathered}
}
Here are details of the constants. Write \(g_l=\gamma_l\) on the odd frequencies from 3 to \(n-3\). They are at most \(\gamma\), by monotonicity in \chapterref{BOX} and the formula \(g_3=(n-4)/(4n\cos^2 a\cos(2a))\). The average of the two ratios \(b'_{l+1}/g_l,b'_{n-l+1}/g_l\) is at most \(1+n/((l-1)(n-l-1))<1.52\) as in \sectionlink{CORE}{3}{sec-CORE-3}. The first frequency is handled by \(2b'_2\le1\). The real mixed term vanishes by the identity for \(P(C)\) in \sectionlink{CORE}{3}{sec-CORE-3}. Both chord sup bounds follow by the root projection of \sectionlink{CORE}{3}{sec-CORE-3}.

Next \(ng_l\ge 2/b_*\). For \(3\le l<32\) use \(ng_l\ge.9997(n-l-1)/(l+1)\), thereafter through \(m\) use the lower bound in \sectionlink{CONE}{10}{sec-CONE-10}, and reflect. This gives the \(p_v\) bound, and antiperiodicity costs at most \(\sqrt{n/2}\) for the sup. Also
\displaymathblock{FROZEN-8}{}{
\sum_l \gamma_l^2\le
\frac{\pi^2/6-1}{2}+\frac{2}{n}(\log(n/2)+.586-1)<.63^2
}
by squaring the bound \(1/(l+1)+1/(n-l+1)\) on the odd list. Finally
\(\sin^2(la)g_l\le l(n-l)\sin^2 a/n\) by \((n-1)\sin^2(la)\ge l(n-l)\sin^2 a\), itself a consequence of \(u_l\ge l(n-l)/n\). Use \(\sin(la)\ge\pi l(n-l)/n^2\) to get the last derivative bound. The same estimate gives \(c_2\le 2\pi<6.29\) in \equationlink{CONE}{9}{CONE-22}.

The cut estimates in \equationlink{CONE}{16}{CONE-42} give
\displaymathblock{FROZEN-9}{}{
|[z]-1|_2^2\le 4.51 T+.485H-1.38U <3.5 .
}
For the last inequality use \(H\le1.235+D\) jointly with \equationlink{FROZEN}{1}{FROZEN-3}. Since \(Z\) and \([C]\) are orthogonal by the half turn, \equationlink{FROZEN}{2}{FROZEN-4} to \equationlink{FROZEN}{4}{FROZEN-7} give \(S<2.3\) and \(W<3.5\) once \(Q\le2.05\).

\subsection{The length product in one slot}\label{sec-FROZEN-3}

Let \(\sigma_j\) be the sign of the chosen crossing, as in the contact equation of \sectionlink{CORE}{3}{sec-CORE-3}. Its oriented unit direction lies between \(d_j\) and \(d_{j+1}\) at angle \((2j+1)a+h_j+b_j\), with
\displaymathblock{FROZEN-10}{}{
|b_j|<a_j=a+\Delta\theta_j/2 .
}
This uses the turn order in \sectionlink{CORE}{1}{sec-CORE-1}. In particular \(a_j\le a+2S/n\). From the contact equation
\displaymathblock{FROZEN-11}{}{
\sigma_j\epsilon(q_j+\mathrm i p_j)e^{-\mathrm i h_j}
=2(e^{\mathrm i b_j}-\cos a_j),
}
we obtain, writing \(r_+,r_-\) for the two edge ratios at \(j\) and \(j+m\),
\displaymathblock{FROZEN-12}{5}{
q_j=\sigma_j\frac{2(\cos b_j-\cos a_j)}{\epsilon\cos h_j}-p_j\tan h_j
=\sigma_j\frac{n\sin a}{2\cos h_j}r_+ r_--p_j\tan h_j .
}
Indeed the two actual edge lengths are \(4\sin((a_j\pm b_j)/2)\) in some order. They are differences of consecutive directed diameters. The numerator in the first expression is nonnegative.

We check the starting bounds
\displaymathblock{FROZEN-13}{6}{
Q\le2.05,\qquad |X|_\infty\le 8.3/M.
}
Write \(u=(r_++r_-)/2-1,\ v_0=(r_+-r_-)/2\). Then
\displaymathblock{FROZEN-14}{}{
u^2+v_0^2\le1.55 U,\qquad
\|p\|_2\le\sqrt n(\sqrt{3.1 U}+H/n),\qquad
|p_j|\le n |v_0|+H/2 .
}
Use \(\sum_{\rm edges}(r-1)^2\le3.1U\), the odd projection of the real edge ratio, and \(\sum_{\rm edges}r(1-\cos\beta)=H/n\). Since \(r^4\le1+4(r-1)+9.9(r-1)^2\) for \(r\le1.8\), we have
\displaymathblock{FROZEN-15}{}{
\langle(r_+r_-)^2\rangle\le1+4(\sec(a/2)-1)+9.9\cdot3.1 U/n .
}
Use \(\tau\le\sqrt{1.001 D/n}\) from \equationlink{FROZEN}{2}{FROZEN-4} and half-periodicity, and \(DU\le .375^2/(4\cdot.506\cdot1.97)\). Combining these estimates in \equationlink{FROZEN}{5}{FROZEN-12} gives \(Q\le2.05\). To see the sup bound, with \(L=n\sin a/2\le1.571\) use
\displaymathblock{FROZEN-16}{}{
|q_j|\cos\tau\ \le L(1+1.55U)
+\sqrt{(4L^2+1.001nD)\,1.55 U}+\tau H/2 .
}
This follows by Cauchy--Schwarz on \(2L u+n\tau |v_0|\). Use the product bound on DU and \(U<.20\). Divide by \(\kappa\) and use \(n/\kappa^2=N\), \(1/\kappa\le1\). After adding \(\sqrt2 Q/\kappa\) the result is less than 8.3. Since \(M=n/\kappa\), this proves \equationlink{FROZEN}{6}{FROZEN-13}.

\subsection{The log at fixed forced centers}\label{sec-FROZEN-4}

Let a row of the calculation have bounds \(S\le s,\ W\le w,\ P\le p,\ \tau\le t\), \(t=\min(.078,cs/N)\). After the initial row require also \(\kappa S\le s\), so that \(n\tau\le cs\) by \equationlink{FROZEN}{2}{FROZEN-4}. Use \(r_*=\sqrt{2d_*}\), and put \(D_*=1.571+2s+.64s^2\), \(H_*=\sec t\). Taylor's formula gives
\displaymathblock{FROZEN-17}{}{
0\le 2(1-\cos a_j)/\epsilon\le A+\Omega_j+.16\Omega_j^2 .
}
Indeed \(1/(n^2\epsilon)<.16\). Use \equationlink{FROZEN}{5}{FROZEN-12} with \(\cos b_j\le1\), square the last polynomial and use \(\langle\Omega\rangle=0\) and \equationlink{FROZEN}{3}{FROZEN-6}. After taking the norm, add the \(p\) term in \equationlink{FROZEN}{5}{FROZEN-12}. The following are valid upper bounds \(q\) and \(X_*\) on \(Q\) and \(n|X|_\infty\), respectively, with the one exception in \equationlink{FROZEN}{6}{FROZEN-13} noted below.
\displaymathblock{FROZEN-18}{7}{
\begin{aligned}
q&=H_*\left(\sqrt{1.571^2+
(1+.32\cdot1.571+.64s+.1024s^2)8s^2/N}
+cs(p/N+\sqrt{b_*/N}\,w)\right),\\
X_*&=H_*D_*+H_* cs(\sqrt2 p/N+.653 w)+\sqrt2 p .
\end{aligned}
}
After the first line one may replace \(p\) by \(\min(p,q)\). Take \(x=X_*/N\). If \(V(q_{\rm list})\ge m_0\), where \(q_{\rm list}\) denotes the actual \(q\) field, use
\displaymathblock{FROZEN-19}{}{
H_X=\min\left(q^2/2,\ q^2/2-(1/\gamma-1.52)m_0,\
1.52\gamma q^2/2+p^2/2\right).
}
By \equationlink{FROZEN}{4}{FROZEN-7}, \(|X|_2^2\le H_X\). Without the lower bound just use \(H_X=q^2/2\). Put \(F=X_*\sqrt{H_X}\), so \(|X^2|_2\le F/n\). In the initial row we instead take \(q=2.05,\ X_*=8.3\) from \equationlink{FROZEN}{6}{FROZEN-13}, using \(|X|_\infty\le X_*/M\le x,\ |X^2|_2\le F/M\).

Let \(R=Y/(1+X)\), pointwise. Choose \(L,K\) so that
\displaymathblock{FROZEN-20}{8}{
2\log|1+R|-2\Re R\le -L(\Re R)^2+K(\Im R)^2.
}
There are two sufficient tests in \filelink{frozen_verify.py}{\code{frozen\_verify.py}}. The first uses \equationlink{CONE}{13}{CONE-31} with no transfer or entropy term, namely \(W_k=\tau_{\rm tax}=0\). Use \(|1+R|\le1.8/(1-x)\) and \(|\arg(1+R)|\le.27+\arcsin x\) by \equationlink{FROZEN}{1}{FROZEN-3}. Thus it suffices that
\displaymathblock{FROZEN-21}{}{
\begin{gathered}
L(1+3.6/(1-x))\le3,\quad
(1-L)((K+L)(2-h)-2(1+L))>h(1+L)^2,\\[2pt] h=1-\cos(.27+\arcsin x).
\end{gathered}
}
The other test bounds \(|R|\le r=(.64s+t+.653w)/(1-x)\). For \(r<1\) the log series gives \equationlink{FROZEN}{8}{FROZEN-20} if \(2r/(3(1-r))\le\min(1-L,K-1)\).

For any \(\lambda>K\) define
\displaymathblock{FROZEN-22}{}{
l=\frac{L\lambda/(\lambda+L)-\lambda x^2}{(1-x^2)^2},\qquad
k=\frac{K\lambda/(\lambda-K)+\lambda x^2}{(1-x^2)^2}.
}
The right side of \equationlink{FROZEN}{8}{FROZEN-20} is at most \(-l(\Re Y)^2+k(\Im Y)^2\). Indeed \((1-x^2)/(1+X)\) lies in the disk of radius \(x\) about one. Add a complex increment of length at most \(x|Y|\) to \(Y\), penalize its squared length with coefficient \(\lambda\), and complete the two squares separately.

Let \(s_n=(n-1)/n\). Summing and using parity in \(Y=Z+[v]\), \equationlink{FROZEN}{2}{FROZEN-4} to \equationlink{FROZEN}{4}{FROZEN-7} give
\displaymathblock{FROZEN-23}{}{
-s_n D-l|\Re Y|_2^2+k|\Im Y|_2^2\le-A_0 S^2-B_0 W^2 ,
}
where
\displaymathblock{FROZEN-24}{}{
\begin{aligned}
A_0&=l\cos^2t-kt^2-lt\sqrt{d_*}-2kt\sqrt{d_*/2}\\
&\qquad +d_*\min(0,(1-1/N)(1-t^2/12)-(l+k)/2),\\
B_0&=l-.26(k-l).
\end{aligned}
}
In the real part in \equationlink{FROZEN}{3}{FROZEN-6}, bound the cross term in the squared lower bound by \(t\sqrt{d_*}S^2\). For the linear term in \equationlink{FROZEN}{8}{FROZEN-20},
\displaymathblock{FROZEN-25}{}{
2\Re\sum Y/(1+X)
\le -s_nD+\frac{2F}{n(1-x^2)}
\left((1+1.4t)S+x\sqrt{1.52} W\right).
}
The constant denominator term uses the mean, the term linear in \(X\) vanishes by parity and \equationlink{FROZEN}{4}{FROZEN-7}, and among later terms \(Z\) pairs only with even powers of \(X\), \([v]\) only with odd powers. Similarly \(2\sum\log|1+X|\le V(q_{\rm list})+F^2/(2n^2(1-x^2))\). In the initial row these two remainders have denominators \(M(1-x^2)\) and \(2M^2(1-x^2)\), respectively, since only \(|X^2|_2\le F/M\) is being used.

The trial of \sectionlink{CONE}{8}{sec-CONE-8} gives \(\mu\ge B-.9/n^2\). Indeed \(B\le.251\cdot1.571^2/2<.31\), the balanced word has \(P_f=\|\mathsf J f\|_2\le7.3/n\) by the formula there, and the unshrunk trial has \(|X|_2^2\le1.52 B+P_f^2/2\). Use \(n|X|_\infty\le1.571+\sqrt2 P_f\) and the same shrinkage and log tail. We obtain
\displaymathblock{FROZEN-26}{9}{
n^2(B-V(q_{\rm list}))\le
-A_0 y^2-B_0 z^2+P_0 y+Q_0 z+R_0,\quad y=nS,\quad z=nW,
}
with
\displaymathblock{FROZEN-27}{}{
P_0=2F(1+1.4t)/(1-x^2),\quad Q_0=2Fx\sqrt{1.52}/(1-x^2),
\qquad R_0=.9+F^2/(2(1-x^2)).
}
In the initial row replace \(n\) by \(M\) in \equationlink{FROZEN}{9}{FROZEN-26}, including the definitions \(y=MS,\ z=MW\), keeping the actual quantities \(B,V,S,W\). The trial loss is still bounded by \(.9/M^2\) since \(M\le n\).

\subsection{Two comparisons for the forced term}\label{sec-FROZEN-5}

Resume \(q\) as a field when writing \(V(q),T_n q\) and as its upper norm bound otherwise. Put \(f=A\sigma,\ d_f=B-V(f)\). We use the template
\displaymathblock{FROZEN-28}{10}{
n^2\{B-V(q)\}\ge \alpha n^2 d_f-\mathcal P(y,z).
}
In particular \equationlink{FROZEN}{9}{FROZEN-26} and \equationlink{FROZEN}{10}{FROZEN-28} give a quadratic constraint with no unknowns except \(y,z,d_f\).

First take \(\alpha=0\). In the support argument of \equationlink{CONE}{9}{CONE-22} use the more precise amplitude from \equationlink{FROZEN}{5}{FROZEN-12}. Namely
\displaymathblock{FROZEN-29}{}{
|q_j|\le A+\Omega_j+\mathcal E_j,\qquad
\mathcal E_j=.16\Omega_j^2+.51D_* h_j^2+H_*|h_j p_j|.
}
This follows from \(\sec h-1\le.51h^2\). The mean, multiplied by \(n^2\), is bounded by
\displaymathblock{FROZEN-30}{}{
E(y,z)=\left(\frac{1.28}N+\frac{.51 D_* r_*^2}{N^2}\right)y^2
+H_*r_*y(p+\sqrt{b_*/N}\,z) .
}
For \(g=T_n q\) we have
\(\langle |g|,\Omega\rangle\le 6.29\sqrt{V(q)}S/n\)
by the modulus argument in \equationlink{CONE}{9}{CONE-22}. Since \(A\operatorname{sgn}g\) with antiperiodic ties is a word, convexity gives \equationlink{FROZEN}{10}{FROZEN-28} with
\displaymathblock{FROZEN-31}{11}{
\mathcal P=6.29\sqrt{\gamma/2}\,q\,y+.63q E(y,z).
}
This also works with \(M\) in place of \(n\) in \equationlink{FROZEN}{10}{FROZEN-28} in the initial row. For example \(M^2\langle|hp|\rangle\le r_* y((M/n)p+\sqrt{b_*/n}\,z)\) with \(y=MS,\ z=MW\). The terms quadratic in \(S\) use exactly the same coefficients, and \(M/n\le1\) in the angular term.

In the second comparison \(s<.5,\ w<.3,\ t<.02\). Take \(\alpha=1-4s/\pi\). Set \(g=T_n f\) and \(e=q-f-\sigma\Omega\). The supporting plane at \(f\) gives \(A\langle |g|-\sigma g\rangle\le d_f\). Therefore
\displaymathblock{FROZEN-32}{12}{
V(q)\le B-(1-4s/\pi)d_f+\langle |g|,\Omega\rangle+
.63\cdot1.571\|e\|_1+\tfrac\gamma2\|q-f\|_2^2.
}
To bound the second term on the right after the loss use \equationlink{CORE}{C}{CORE-15}. If \(D_g\) is the normalized standard deviation of \(|g|\), then
\displaymathblock{FROZEN-33}{}{
n|\langle |g|,\Omega\rangle|\le 2 S\sqrt{D_g\,2\pi\cdot1.571},\qquad
D_g^2\le 2\gamma V(f)-(2V(f)/1.571)^2 .
}
This uses \equationlink{FROZEN}{4}{FROZEN-7} for the derivative of \(g\). Use \(D_g\le \gamma\cdot1.571/2\) or substitute a lower bound on \(V(f)\) above the vertex of the quadratic.

In \equationlink{FROZEN}{5}{FROZEN-12} the difference from replacing \(\cos b_j\) by one is at most
\displaymathblock{FROZEN-34}{}{
\frac{\epsilon}{2(1+\cos b_j)\cos h_j}
(|p_j|+t|q_j|)^2\le\frac{1.58}{n^2}(|p_j|+t|q_j|)^2
}
by the imaginary part of the contact equation and \(|b_j|\le(\pi+2s)/n\). The remaining error is bounded by \(\mathcal E_j\), by the same expansion as in \equationlink{FROZEN}{11}{FROZEN-31}. Put \(p_2=p+tq,\ p_*=(\sqrt2 p+t X_*)/N+.653w\). The rms of \(|p_j|+t|q_j|\) is at most \(p_2+\sqrt{b_*/n}\,z\), and its maximum at most \(np_*\). Consequently
\displaymathblock{FROZEN-35}{}{
\begin{aligned}
n^2\|e\|_1&\le E(y,z)+1.58(p_2+\sqrt{b_*/N}\,z)^2,\\
n\|q-f\|_2&\le a_1 y+a_2 z+a_3,\qquad
a_1=(1+.32s)\sqrt{8/N}+.51 D_*r_* t/N+cH_*p/N,\\
a_2&=(cH_*s+1.58p_*)\sqrt{b_*/N},\qquad a_3=1.58p_*p_2 .
\end{aligned}
}
For \(a_1\) use \(\|\Omega^2\|_2\le2s\|\Omega\|_2,\ \|h^2\|_2\le t\|h\|_2,\ \|\theta\|_\infty\le c\kappa S/n\) with \(\kappa/n\le1/N\). For \(a_2\) use \(n\tau\le cs\) in the mixed term. These formulas give \(\mathcal P\) directly from \equationlink{FROZEN}{12}{FROZEN-32}.

\subsection{The model comparisons needed here}\label{sec-FROZEN-6}

The following strengthening of \chapterref{BOX} in this range suffices.
\displaymathblock{FROZEN-36}{13}{
\begin{gathered}
B>.256,\qquad n^2 d_f>12\quad\text{for a nonbalanced word},\\
n^2 d_f<27\ \Longrightarrow\ P_f\le25/n,\qquad
n^2 d_f<13\ \Longrightarrow\ P_f\le15/n .
\end{gathered}
}
For the first two and the localization (\ref{sec:BOX}.3) of \chapterref{BOX} with threshold 27 in place of 13, use \filelink{near_check.py}{\code{near\_check.py}} up to 4094. This repeats exactly the integer proof of \filelink{finite_box.py}{\code{finite\_box.py}} with 27 in the cutoff and comparison value, keeping the checks of the kernel signs and runner-up gap. The smallest verified lower bounds for \(B\) and the gap are above .258 and 12.10 respectively. From 4096 the same continuous proof in \chapterref{BOX} works. In \equationlink{FROZEN}{10}{FROZEN-28} there after subtracting \(27/n^2\) the lower bound still exceeds .2652 by the last check in \filelink{near_check.py}{\code{near\_check.py}}, and \(4A\cdot.008/n>27/n^2\). For the gap use \equationlink{BOX}{14}{BOX-27} with \(|2\pi b/n-\pi/3|\le2\pi/(3n)\). On this interval \(K(\pi/3)<-.1605,\ |K'|<2\) by the explicit formula there. The approximation error is less than .001, so \(K_n(b)<-.158\), giving the stated bound.

A noninterval move in \sectionlink{BOX}{4}{sec-BOX-11} gains more than \(13/n^2\), hence there can be at most two such moves (shifting the last component one step toward the beginning of the arc). Each changes the first coefficient by at most \(8A\sin(\pi/24)/n<1.65/n\), as the two switched sites in a half-period lie in the same open arc of length \(\pi/12\). When all components are intervals, the word has three runs, with range at most three. Indeed, a spread at least four would permit a transfer gaining at least \(3\cdot32 A^2\cdot.083/n^2\), still leaving a spread at least two, hence a nonbalanced word. This exceeds the permitted total loss using the gap above. A spread of three or less implies \(\sum(r_i-n/6)^2\le6\). The Fourier bound in \sectionlink{CONE}{8}{sec-CONE-8} is
\displaymathblock{FROZEN-37}{}{
|\widehat f_1|\le \sec^2(a/2)(2\pi/n)\sqrt{\sum(r_i-n/6)^2}.
}
One interval move and this bound give \(P_f=\sqrt2|\widehat f_1|\le25/n\). After two moves the loss is below \(1/n^2\), so the final triple is balanced and the bound follows as well. Under threshold 13 the \chapterref{BOX} classification gives spread at most two and a sum of squares at most \(8/3\), giving \(P_f\le15/n\).

\subsection{Closing the estimates}\label{sec-FROZEN-7}

Run the standalone checks by \code{uv run near\_check.py} and \code{uv run frozen\_verify.py}. The latter uses Arb at 144 bits. The function \code{row()} computes \equationlink{FROZEN}{9}{FROZEN-26} and \equationlink{FROZEN}{10}{FROZEN-28}. First, maximizing the right side of \equationlink{FROZEN}{9}{FROZEN-26} gives a lower bound on \(V(q)\) using \(B>.256\), and therefore \(P\le\sqrt{q^2-2V(q)/\gamma}\) using the bound on the norm for \(q\). For \equationlink{FROZEN}{10}{FROZEN-28} the combined inequality has the form
\displaymathblock{FROZEN-38}{}{
\alpha n^2 d_f+A' y^2+B' z^2\le C' yz+P' y+Q' z+R' .
}
The function \code{square()} checks positive definiteness of the quadratic form and completes both squares. It outputs upper bounds for \(y\) and \(z\) and for \(\alpha n^2 d_f\). Explicitly put \(H=A'B'-C'^2/4\), \(u=(B'P'+C'Q'/2)/(2H)\), \(v=(A'Q'+C'P'/2)/(2H)\), \(M=R'+(P'u+Q'v)/2\). The three bounds are
\(u+\sqrt{M B'/H},\ v+\sqrt{M A'/H},\ M\).

The data table in \code{check()} uses columns \(s,w,p,L,K,\lambda\), a choice of mode (0 initial, 1 support, 2 signed), and optional previous bounds on \(V(q)\) from below and \(n^2 d_f\) from above. The code checks that each row implies the inputs to the next. In particular it uses \(|P-P_f|\le\|q-f\|_2\) and \equationlink{FROZEN}{13}{FROZEN-36} as soon as a loss below 27 or 13 is available. The initial row gives \(MS<104,\ MW<73\). In particular \(\kappa S<104/N<.88\). Each later row bounds \(nS\), so its comparison with the next \(s\) times \(N\) bounds \(\kappa S\) as well. At the end of the support stage \(nS<22.71,\ nW<14.02,\ V(q)>.253,\ P<.721\). The first signed row uses the unrestricted variance bound since no upper bound on the word loss is yet available. The signed rows give successive upper bounds 39.58, 26.81, 23.57, 12.52 and 11.15 for \(n^2 d_f\). Thus by \equationlink{FROZEN}{13}{FROZEN-36} the winning word is balanced and
\displaymathblock{FROZEN-39}{14}{
S<7/n,\qquad W<4/n .
}

\subsection{Strict concavity, symmetry and exact value}\label{sec-FROZEN-8}

Use the mean-zero angle gauge from now on. Set
\displaymathblock{FROZEN-40}{}{
\mathcal B=\{S<8/n,\quad W<5/n\}.
}
By \equationlink{FROZEN}{14}{FROZEN-39}, an optimizer can be put in this set. Indeed the rotation through \(-\langle\theta\rangle\) does not change \(S\) and has size at most \(\tau^2\|\theta\|_2/6\). Rotating \(C\) changes each of \(q\) and \(p\) in rms by at most \(|\langle\theta\rangle|\sqrt n\|C\|_A\) using just the edge part of the norm, and in sup by at most \(|\langle\theta\rangle|n\|C\|_A\). In \(W\) the change is at most the rms change of \(p\) times \(\sqrt{\gamma/2}\), since only its higher modes enter. Use \equationlink{FROZEN}{14}{FROZEN-39}, \equationlink{FROZEN}{2}{FROZEN-4}, \(\|C\|_A<2\) and \equationlink{FROZEN}{5}{FROZEN-12} to see that also \(\|q\|_\infty<1.8\) in the new gauge. The crossing has positive real part in the midpoint frame by the same bounds.

For any fixed word and \((\theta,v)\in\mathcal B\), solve the contact equation of \sectionlink{CORE}{3}{sec-CORE-3} in \(\|q\|_\infty\le1.8\):
\displaymathblock{FROZEN-41}{}{
\begin{gathered}
q_j=\sigma_j G(D_j,h_j,r_j)/\epsilon,\qquad
D_j=2\cos a_j,\quad r_j=\sigma_j\epsilon (p_v+\mathsf J q)_j,\\[2pt]
G(D,h,r)=\sqrt{4-(D\sin h+r)^2}-D\cos h.
\end{gathered}
}
The following estimates include the derivative calculation for uniqueness. All decimal inequalities are checked with rational arithmetic in \filelink{frozen_curve.py}{\code{frozen\_curve.py}}. Write \(c_0=4.3\kappa,\ H_0=8c_0,\ E=D\sin h+r\). In this section the two constants \(H_0,c_0\) depend on \(n\). The scalar checks evaluate at \(n=N\), since every occurrence of \(\kappa\) after substitution is accompanied by at least \(n^{-1/2}\) and \(\kappa/\sqrt n=1/\sqrt N\). Using mean zero and the harmonic sum from \equationlink{FROZEN}{2}{FROZEN-4}, we have
\displaymathblock{FROZEN-42}{}{
\begin{gathered}|h|\le H_0/n^2,\quad \|p\|_\infty\le5.82,\quad |E|\le106\kappa/n^2,\\
|a_j|\le3.27/n,\quad 2-D\le11/n^2,\quad 6.28<n^2\epsilon<6.29 .\end{gathered}
}
On these ranges direct differentiation gives
\displaymathblock{FROZEN-43}{}{
\begin{gathered}
|G_D|\le1.00002,\quad |G_h|\le38/n^2,\quad |G_r|\le54\kappa/n^2,\\
|G_{DD}|,|G_{Dh}|,|G_{Dr}|\le .01,\quad
|G_{hh}|\le20/n^2,\quad |G_{hr}|\le1.01,\quad |G_{rr}|\le.501.
\end{gathered}
}
For \(G_h\) first use \(|G_h(D,h,0)|\le2|h|(2-D)\) by rationalizing, then the mixed derivative. For \(G_{hh}\) use \(F(E)=\sqrt{4-E^2},\ |F''(E)+1/2|\le E^2\), retaining \(D-D^2/2\) together. In detail the error beyond \(D-D^2/2\) is at most \(4|E|^2+3h^2+2(54\kappa/n^2)|h|\), while \(D-D^2/2\le11/n^2\). In \(G_h\) the factor \(|h|\) comes with \(2-D\), and the remaining term is bounded by \(1.01\cdot6.29\cdot5.82/n^2\). Thus \(G_{hh},G_h\) retain constant numerators. The map into the \(q\) cube has sup at most
\displaymathblock{FROZEN-44}{}{
1.571+16/n+.16(16/n)^2+38H_0/(6.28 n^2)+54\kappa\cdot5.82/n^2<1.8.
}
Its derivative in \(q\) has sup norm at most \(\sqrt2\cdot54\kappa/n^2\). Thus it defines a unique smooth solution by contraction.

Take a line of parameters with derivative \((\eta,v_*)\), normalized by \(u^2+b^2=1,\ u=\|\eta\|_A,\ b=\sqrt{V(p_{v_*})}\). For a single slot
\displaymathblock{FROZEN-45}{}{
D'=-\sin a_j\,\Delta\eta_j,\quad D''=-\cos a_j(\Delta\eta_j)^2/2,\quad
h'=(\eta_j+\eta_{j+1})/2 .
}
Consequently
\displaymathblock{FROZEN-46}{}{
\|D'\|_\infty\le13.1/n^2,\quad \|D'\|_2\le18.51/n^{5/2},\quad
\|h'\|_2\le1.01/n,\quad\|h'\|_\infty\le c_0/n.
}
The first derivative equation yields
\displaymathblock{FROZEN-47}{}{
q_1:=\|q'\|_2\le
\frac{1.00002\cdot18.51/(6.28\sqrt n)+38\cdot1.01/(6.28 n)
+54\kappa\cdot .923/n^{3/2}}{1-54\kappa/n^2}<.35.
}
Thus \(\|p'\|_2\le p_2\sqrt n,\ \|p'\|_\infty\le p_m n\), where \(p_2=.923+q_1/\sqrt n<.955,\ p_m=.653+\sqrt2 q_1/n<.658\).

For the second derivative insert \(D'', r''=\sigma\epsilon\mathsf J q''\) and the six Hessian terms. The following pairs bound respectively the rms and absolute mean, after division by \(\epsilon\), before the term in \(r''\).
\displaymathblock{FROZEN-48}{}{
\begin{array}{c|cc}
&\text{rms}&\text{absolute mean}\\ \hline
G_D D''&1.00002\cdot4\sqrt{32}/(12.56\sqrt n)&1.00002\cdot32/(12.56 n)\\
2G_{hr}h'r' &2.02 c_0p_2/\sqrt n&2.02\cdot1.01p_2/\sqrt n\\
G_{rr}(r')^2 &.501\cdot6.29p_2p_m/\sqrt n&.501\cdot6.29p_2^2/n
\end{array}
}
For the remaining terms use the rms bound
\displaymathblock{FROZEN-49}{}{
.01\,\frac{13.1}{6.28}
\left(\frac{18.51}{n^{5/2}}+\frac{2\cdot1.01}{n}
+\frac{2\cdot6.29 p_2}{n^{3/2}}\right)
+\frac{20c_0\cdot1.01}{6.28 n^2}.
}
The term in \(r''\) adds at most \(54\kappa\|q''\|_2/n^2\) to either column. Thus \(\|q''\|_2<1.10,\ \|q''\|_1<.225\), and
\displaymathblock{FROZEN-50}{15}{
V(q)''\le .251 q_1^2+.63\cdot 1.8\|q''\|_1<.29 .
}

To finish let \(\delta=[z]-1\). In the log product the sum of the linear and quadratic terms is
\displaymathblock{FROZEN-51}{}{
2\Re\sum\delta-\Re\sum\delta^2
=-s_n D-\Re\sum Z^2+V(q)-W^2 .
}
Here \(D\) again means the global \(n^2\langle1-\cos\theta\rangle\) in the current gauge. For the first two terms on the right the second derivative at \(\theta=0\) is exactly \(-2u^2\), using \equationlink{FROZEN}{3}{FROZEN-6} in its linear form. Elsewhere it is bounded by \(-2u^2+.04\). Indeed
\displaymathblock{FROZEN-52}{}{
|Z'-[\mathrm i w\eta]|_2\le 2H_0/n^2,\quad
|Z''|_2\le 2c_0/n+(c_0/n)(1.01/\sqrt2+c_0\cdot 8/n^2)<.1.
}
Difference the products \(w\eta(e^{\mathrm i\theta}-1)\) and \(w\eta^2e^{\mathrm i\theta}\) using \(\|\eta\|_\infty\le c_0/n\). For the change in \(D''\) use \(d_* H_0^2/n^4\), and for the other term use \equationlink{FROZEN}{3}{FROZEN-6}. The term \(-W^2\) gives \(-2b^2\).

By \equationlink{FROZEN}{3}{FROZEN-6}, \equationlink{FROZEN}{4}{FROZEN-7} in this gauge,
\displaymathblock{FROZEN-53}{}{
\begin{gathered}
e:=|\delta|_\infty\le .64(8/n)+H_0/n^2+(1+\sqrt2)1.8/n+.653(5/n)<.104,\\[2pt]
|\delta|_2\le (1+1.4H_0/n^2)8/n+1.8/\sqrt2+\sqrt{1.52}\cdot5/n<1.40 .
\end{gathered}
}
In particular all the logs exist across the convex parameter domain. Also \(|\delta'|_2\le\sqrt{1.52}+q_1/\sqrt2\) by orthogonality of the angle and free center parts, and \(|\delta''|_2\le.1+\|q''\|_2/\sqrt2\). The second derivative of the remaining log terms has modulus at most
\displaymathblock{FROZEN-54}{}{
2((1-e)^{-2}-1)|\delta'|_2^2+
2|\delta''|_2\,e|\delta|_2/(1-e).
}
To obtain this inequality take the first two derivatives of \(2\log(1+\delta)-2\delta+\delta^2\). Summing these bounds in \filelink{frozen_curve.py}{\code{frozen\_curve.py}} gives \(\mu''<-.2\) in every such direction. This proves strict concavity.

At a global optimum all other distances are strictly below two by \chapterref{SATURATION}. A small parameter neighborhood therefore preserves feasibility, so the derivative in the full parameter space vanishes. Fix the canonical balanced word and its sign-reversed second half. At least one optimizer has this word after a dihedral relabeling with reflection if needed. It follows that there is exactly one zero of the gradient on \(\mathcal B\) with the \(q\) branch above. At this zero the exact answer is
\displaymathblock{FROZEN-55}{}{
M_n=\prod_{i<j}|d_i+C_i-d_j-C_j|^2.
}
As in \sectionlink{CORE}{1}{sec-CORE-1} the configuration is unique modulo direct and reversing isometries and permutations. It has reflection symmetry and, if \(6\mid n\), threefold rotational symmetry. The diameter graph is an \((n-3)\)-cycle with three leaves, cutting the cycle into paths of lengths \(2r_j-1\) for the three balanced run lengths \(r_j\).

\section{Effective determination of the maximum}\label{sec:EVALUATION}
For even \(n\ge128\) we can isolate the desired root of \chapterref{ROOT} without comparing critical values. There is also a direct iteration with a uniform convergence bound, and a way to get upper and lower bounds from a single approximate solution. All three statements use the same quantitative curvature estimate from \sectionlink{FROZEN}{8}{sec-FROZEN-8}.

\subsection{A polynomial window}\label{sec-EVALUATION-1}

Use the directions and stationarity equations of \subpair{ROOT}{2}{3}. Write \(w_j=e^{2\pi\mathrm i j/n},\ \nu_j=e^{(2j+1)\pi\mathrm i/n},\ d_j=U_{2j},\ C_j=(Z_j+Z_{j+m})/2\). From \subpair{CORE}{2}{3} use
\displaymathblock{EVALUATION-1}{}{
r_j=\Im(d_j/w_j),\qquad
p_j-\mathrm i q_j=n\frac{C_{j+1}-C_j}{w_{j+1}-w_j},\qquad
W=\sqrt{V(p)}=\sqrt{V(p-\mathsf Jq)} .
}
The last equality uses vanishing of the multiplier at the first harmonics. In addition to the conditions of \chapterref{ROOT} impose
\displaymathblock{EVALUATION-2}{1}{
\begin{gathered}
\Re(d_j/w_j)>.99,\qquad
\Re(U_{2j+1}/\nu_j)>0,\qquad |q_j|<1.8 \quad(0\le j<m),\\
\|r\|_A<7.5/n,\qquad W<5/n .
\end{gathered}
}
These are polynomial tests with real algebraic constants, by squaring both norms and using the formulas of \chapterref{CORE}. There is exactly \textbf{one} real solution of the augmented system. Its value is \(M_n\).

Indeed, set \(\theta_j=\arg(d_j/w_j)\) on the principal branch, then \(\theta_j=\arcsin r_j\). Since \(\cos\theta_j>.99\), the Lipschitz bound on these angles gives
\displaymathblock{EVALUATION-3}{}{
S=\|\theta\|_A\le\|r\|_A/.99<8/n .
}
Reflection gives \(\theta_{-j}=-\theta_j\), fixing the zero-mean gauge. Subtract the mean of the sites and decompose the resulting center list as \(C^0(q)+v\). By \equationlink{EVALUATION}{1}{EVALUATION-2} the tuple \((\theta,v)\) is in the convex set \(\mathcal B\) of \chapterref{FROZEN} and \(q\) is the unique solution of the contact equation there. The positive real part selects exactly the square-root branch.

Conversely the maximizer in \chapterref{FROZEN} has \(S<7/n\) and the bounds on \(W\) and \(q\) after rotation to mean-zero angles. In this gauge reflection about the direction of \(d_0\) gives \(\theta_{-j}=2\theta_0-\theta_j\). There is no ambiguity modulo \(2\pi\) by the uniform small-angle bound of \chapterref{FROZEN}. Taking means gives \(\theta_0=0\), so this is precisely the rotation of \chapterref{ROOT}. The same small-angle and branch bounds give \equationlink{EVALUATION}{1}{EVALUATION-2}, using \(\|r\|_A\le S\). \chapterref{ROOT} proves all the remaining equations at the maximum.

Suppose there are two solutions. Join their chart coordinates by a straight segment in \(\mathcal B\). Reflection and the optional third-turn are linear symmetries in these coordinates, so they hold on the segment. In detail, reflection sends \(\theta_j\) to \(-\theta_{-j}\), \(v_j\) to \(\overline v_{-j}\), and \(q_j,p_j\) to \(-q_{-1-j},p_{-1-j}\). When \(n=6r_0\), the rotation sends \(\theta_j\) to \(\theta_{j+2r_0}\) and \(v_j\) to \(e^{-2\pi\mathrm i/3}v_{j+2r_0}\), shifting \(q\) and \(p\) by \(2r_0\). Each action preserves the contact equations and branch, and commutes with the decomposition of \sectionlink{CORE}{3}{sec-CORE-3}. Hence the complete configurations have the symmetries by uniqueness of \(q\).

Near each endpoint, translate to \(C_0=0\). The directions of the fixed pairs and the crossings are unit vectors by construction and remain strictly ordered by continuity. The symmetries and closure therefore give a differentiable path in the sector of \sectionlink{ROOT}{2}{sec-ROOT-2}. In particular reflection pins \(d_0=1\). By \equationlink{ROOT}{4}{ROOT-7} the derivative of the product along this path vanishes at the endpoint. Thus the two endpoint derivatives of the log product are zero, impossible by strict concavity on a nonconstant segment. This proves uniqueness, including the scalar multiplier when present since \(c_1 y_1\ne0\).

\subsection{Uniformly convergent evaluation}\label{sec-EVALUATION-2}

Let \(\mathcal H\) be the finite-dimensional real parameter space of \sectionlink{FROZEN}{8}{sec-FROZEN-8}, with squared norm
\displaymathblock{EVALUATION-4}{}{
\|(\theta,v)\|_{\mathcal H}^2=S^2+W^2,\qquad
W^2=V(p_v).
}
This is positive definite because the angle mean is zero and \(p_v\) has no first harmonics. On the closed product of balls \(K=\{S\le8/n,\ W\le5/n\}\), let \(L\) denote \(\log(\Delta/n^n)\) using the unique \(q\) in the cube. The formulas and estimates of \chapterref{FROZEN} apply on the closure as all numerical inequalities there have slack. They imply
\displaymathblock{EVALUATION-5}{2}{
-3.8 I\ \le\ \nabla^2 L\ \le\ -.2 I
}
in this metric. To see the lower bound, the estimates in that proof are absolute estimates on the changes from \(-2\) along a unit line. In particular \(|V(q)''|\le .251 q_1^2+.63\cdot1.8\|q''\|_1\), by the same multiplier norms used in \equationlink{FROZEN}{15}{FROZEN-50}. The angle term differs from \(-2\|\theta'\|_A^2\) by at most .04 and the log remainder is bounded in absolute value. The sum of all three error bounds is strictly below 1.8 as verified in \filelink{frozen_curve.py}{\code{frozen\_curve.py}}.

Start at \(Y_0=0\). Iterate
\displaymathblock{EVALUATION-6}{}{
Y_{k+1}=\operatorname{proj}_K\big(Y_k+\tfrac12\nabla L(Y_k)\big).
}
The projection just rescales the two components independently when their bounds are exceeded. Compute the gradient in the indicated inner product by differentiating the contact equation, whose \(q\) derivative on the right has norm strictly below one. The derivative of the map before projection has norm at most .9 by \equationlink{EVALUATION}{2}{EVALUATION-5}. Orthogonal projection on a closed convex set is nonexpanding, and the maximizing point \(Y_*\) is fixed since it is stationary. Therefore
\displaymathblock{EVALUATION-7}{3}{
\|Y_k-Y_*\|_{\mathcal H}\le\frac{\sqrt{89}}n(.9)^k,\qquad
0\le\log(M_n/n^n)-L(Y_k)\le\frac{170}{n^2}(.81)^k .
}
The last estimate follows by Taylor's formula at \(Y_*\). The iterations are defined on all of \(K\), whether or not the intermediate configurations satisfy every distance inequality.

\subsection{An a posteriori certificate}\label{sec-EVALUATION-3}

There is a convenient check which works with \textbf{any} proposed \(x\) values satisfying just \sectionlink{ROOT}{2}{sec-ROOT-2} and \equationlink{EVALUATION}{1}{EVALUATION-2}. There is no need to check stationarity or uniqueness numerically. For arbitrary real symmetric numbers \(\lambda_{ij}\) supported on the prescribed contacts \(\mathcal E\), set
\displaymathblock{EVALUATION-8}{}{
R_i=2\sum_{j\ne i}\frac{Z_i-Z_j}{|Z_i-Z_j|^2}
-\tfrac12\sum_{j:\,ij\in\mathcal E}\lambda_{ij}(Z_i-Z_j).
}
Then
\displaymathblock{EVALUATION-9}{4}{
0\le\log\frac{M_n}{\prod_{i<j}|Z_i-Z_j|^2}
\le\frac{11}{n-1}\sum_i |R_i|^2 .
}
Indeed \equationlink{EVALUATION}{2}{EVALUATION-5} gives \(\max_K L-L(Y)\le2.5\|\nabla L(Y)\|_{\mathcal H}^2\) by maximizing the quadratic upper bound on the displacement. For a unit parameter derivative, \sectionlink{FROZEN}{8}{sec-FROZEN-8} gives
\displaymathblock{EVALUATION-10}{}{
\|Z'\|_A^2\le(\sqrt{1.52}+.35/\sqrt2)^2<2.2 .
}
Since all contact lengths remain constant, \(L'=\sum R_i\cdot Z_i'\), using the real Euclidean dot product. As the residuals sum to zero, take \(Z'\) of mean zero. By \equationlink{CORE}{B}{CORE-7},
\displaymathblock{EVALUATION-11}{}{
\sum |Z_i'|^2\le \frac{2}{n-1}\|Z'\|_A^2.
}
Cauchy--Schwarz proves \equationlink{EVALUATION}{4}{EVALUATION-9}. In particular an error in the contact multipliers can only worsen this upper bound. No definiteness test for an approximate root is required.

\subsection{Computation}\label{sec-EVALUATION-4}

The supplementary evaluator \filelink{value_even.py}{\code{value\_even.py}} uses the sector of \chapterref{ROOT}. It first proposes dyadic values for every \(x\) except \(x_1\) when the linear equation is needed. In that case solve the equation exactly for \(x_1\). These inputs determine a trial without any rounding of the diameter conditions. The proposal uses floating-point Newton steps in the free \(x\) coordinates, followed by four steps using a fixed approximate inverse and rounded high-precision gradients. There is no convergence assumption on this heuristic. For a guaranteed procedure one can use \equationlink{EVALUATION}{3}{EVALUATION-7}, or enumerate dyadic trials in the strict window \equationlink{EVALUATION}{1}{EVALUATION-2} and keep checking \equationlink{EVALUATION}{4}{EVALUATION-9}. Indeed the winning coordinates are interior and have zero force residual for the true multipliers. Rational symmetric multipliers are dense, and the explicit multiplier prescription below also converges to the true ones. Increasing the arithmetic precision suffices for arbitrarily small requested error.

In \code{check()} all coordinates are reconstructed with 224-bit real and complex balls. It checks order, positivity, the open inequalities \equationlink{EVALUATION}{1}{EVALUATION-2}, and evaluates the original product. The Fourier tests in \code{window()} use only the magnitudes of coefficients so either Fourier sign and either edge phase convention give the same squared norms. In \code{residual()} each degree-one site determines a proposed multiplier by projecting its force on its outgoing unit contact direction. Subtract these contributions at the other endpoints. At each cycle vertex project the remaining force onto the basis given by the two cycle directions, using two by two determinants. For each cycle edge retain the coefficient from its lower-index endpoint and use it at both ends. These directions are independent by strict convexity. Use the resulting dyadic numbers in the original expression for \(R_i\), and enlarge the log value by the upper bound in \equationlink{EVALUATION}{4}{EVALUATION-9} on both sides.

At orders below 128 this code returns only the numerical value at the trial. The rigorous references there are \chapterref{SINE} and \chapterref{SECANT}. For diagnostic checks \filelink{value_probe.py}{\code{value\_probe.py}} compares with the independently enclosed optima in \filelink{proof-2106.log}{\code{proof-2106.log}}. Run the scripts from the main folder.

\filelink{value_probe.log}{The first comparison} gives overlap with all 61 independent enclosures from 6 through 126. Even without the four refinements, the error bounds at 128, 130 and 132 are below \(2\cdot10^{-19}\) on the recorded run. With refinement these three normalized logs are respectively
\displaymathblock{EVALUATION-12}{}{
\begin{aligned}
.25810534306913352967894604652206801994,\\
.25819921072610539102348070748670715210,\\
.25853298004666638083947411008665637142,
\end{aligned}
}
each to within \(10^{-38}\). \filelink{value_blocks.log}{The additional blocks} give, for example, \(L_n=\log(M_n/n^n)\) with
\displaymathblock{EVALUATION-13}{}{
(n^2(L_{n+2}-L_n))_{n=432,434,436}
=(-2.090204,\ 2.079288,\ 6.267054)
}
to within \(10^{-6}\) in each entry. These numerical results are illustrations. No estimate in the classification depends on the approximate Newton solver.

\minorhead{sec-EVALUATION-5}{Check using unreduced coordinates}

\filelink{value_cross.py}{\code{value\_cross.py}} runs an independent calculation on \(128,130,132,180,222\). Its starting point is the first-harmonic center lift. It calls the full \(3n+3\) equation KKT solver of \chapterref{SECANT}, with only the roots of unity and lift as inputs. It checks that all noncontacts are strictly below two and all distances exceed .021. In the Jacobian variation estimate of \sectionlink{SECANT}{7}{sec-SECANT-9} the log contribution per row is bounded by \(4\cdot255\cdot12/.02^3\) and the other terms by \(10\cdot256\), still below \(10^{10}\) in total. Thus the same contraction proof certifies these five stationary enclosures.

For identifying each root, its opposite angles have absolute value below .01, with sine mean zero by the phase gauge. Its angle mean has absolute value below \(2\cdot10^{-7}\) by the cubic sine remainder. The script checks \(n S,n W<1,\ |q_j|<1.7,\ |p_j|<1\) and crossing real parts in midpoint frames greater than .99. Rotating away the angle mean preserves \(S\), increases the suprema of \(p\) and \(q\) by at most \(4\cdot10^{-7}\), and increases \(W\) by at most \(4\cdot10^{-7}\) by the multiplier bound on \(V\). The contacts thus give the branch in \chapterref{FROZEN}. The three gauge multipliers vanish at stationarity by differentiating along translations and rotation, since the contact lengths are unchanged and the first vertex harmonic is positive. Hence the chart derivative vanishes, identifying the global optimizer by \chapterref{FROZEN}.

The \filelink{value_cross.log}{full-coordinate enclosures} contain the much narrower estimates from \equationlink{EVALUATION}{4}{EVALUATION-9} in all five cases. The script also adds \(2^{-25}\) to one of three free \(x\) entries in each trial, retaining the order and enforcing the same closure equation. All fifteen modified trials have strictly lower products by the full-coordinate comparison, and adding their respective force error allowances puts them strictly above the full-coordinate upper endpoints. This test distinguishes a bound on the extremal value from an enclosure only of the trial value.

\subsection{A bit-complexity guarantee}\label{sec-EVALUATION-6}

For any integer \(b\ge1\), one can obtain an interval of width at most \(2^{-b}\) containing \(L_*=\log(M_n/n^n)\) in a deterministic number of bit operations polynomial in \(n\) and \(b\). This statement concerns approximation of the real value. The exact algebraic prescription in \chapterref{ROOT} is separate. Here are details to account for rounding and boundary effects in \equationlink{EVALUATION}{3}{EVALUATION-7}.

\textbf{Coordinate choice.} Use real sine and cosine coordinates orthonormal for \(\mathcal H\), with the usual single middle frequency if present. For \(\theta\) take even nonzero frequencies and for \(p_v\) odd frequencies other than \(\pm1\). In a real Fourier basis initially orthonormal in normalized mean square, the squared norm weights are \(n l(n-l)/2\) and \(g_l/2\), respectively, by \subpair{CORE}{2}{3}. They and their reciprocals are polynomially bounded, since \(1\le u_j\le n/2\) for \(1\le j<n\) in the notation there. The total dimension is \(n-3\). From \(p_v\) recover \(v\) by summing its increments and centering. In these coordinates the two balls are ordinary Euclidean balls.

\textbf{Value oracle on \(K\).} Given rational parameter coordinates in \(K\) and \(0<\omega\le1\), a rational approximation to \(L(Y)\) within \(\omega\) costs polynomial time in \(n\), the input bit lengths and \(\log(1/\omega)\). To see this, solve the \(q\) equation of \sectionlink{FROZEN}{8}{sec-FROZEN-8} by iteration from zero. Its contraction constant is below .005. Approximate each step in sup norm to \(\omega/(64n)\) and clip each component to \([-1.8,1.8]\). This clipping cannot increase the error relative to the exact step. After \(O(\log(n/\omega))\) steps the error from the solution is at most \(\omega/(16n)\). A change of \(q\) by \(t\) in sup norm changes every normalized chord by at most \((1+\sqrt2)t/n\) by \sectionlink{CORE}{3}{sec-CORE-3}. For this final tolerance both endpoints and the intervening chords have modulus above .8, by the bound .104 in \chapterref{FROZEN}. Consequently the change in the log product is below \(4nt\), leaving ample room to evaluate the sum of the log chord ratios within \(\omega/2\).

For clarity, these evaluations use sums of polynomially many terms with polynomially bounded factors, not exact symbolic Fourier transforms. One \(q\) step uses the two first-harmonic sums, the contact square root with radicand above three, and division by \(\epsilon>6.28/n^2\). All other denominators, including the regular chords, are at least inverse polynomial in \(n\). Trigonometric arguments may be reduced by known integer periods or evaluated on intervals of polynomial length. Sine, cosine and the logarithms of the squared chord ratios on the stated compact range can be evaluated by Taylor series, with dyadic approximation to \(\pi\) from Machin's formula. Positive square roots use bisection. Polynomially many guard bits suffice by ordinary absolute error propagation. In particular successive \(q\) steps use rounded values, so the input bit lengths to these evaluations remain polynomial.

\textbf{Inexact projection and gradient.} Put
\displaymathblock{EVALUATION-14}{}{
\eta=2^{-b-10}/n^2,\qquad \delta=n\eta/100,\qquad
h=\eta/(100n),\qquad \omega=\eta h/(100n).
}
From a rational \(Y\in K\), take forward differences of step \(h\) in each basis direction at \((1-\delta)Y\), evaluating both \(L\) values within \(\omega\). All probes stay in \(K\) since \(h<5\delta/n\). By \equationlink{EVALUATION}{2}{EVALUATION-5} the resulting gradient approximation \(G\) satisfies
\displaymathblock{EVALUATION-15}{}{
\|G-\nabla L(Y)\|\le 3.8\delta\sqrt{89}/n+
1.9\sqrt n\,h+2\sqrt n\,\omega/h<.4\eta .
}
Compute \(Z=\operatorname{proj}_K(Y+G/2)\), shrink by the factor \(1-n\eta/40\), and round to a rational vector within \(\eta/16\) in Euclidean norm of the shrunken point. For a ball of radius \(R\) use \(v\mapsto Rv/\max(R,\|v\|)\), so projection to this tolerance does not require deciding an exact equality of norms. The shrinkage leaves a radial margin at least \(\eta/8\) in each ball, guaranteeing membership in \(K\). By nonexpansion the total error in this one projected step is at most
\displaymathblock{EVALUATION-16}{}{
.2\eta+\sqrt{89}\,\eta/40+\eta/16<\eta .
}
Dyadic coordinate rounding to precision \(O(b+\log n)\) suffices.

Starting from zero, after \(k=8(b+8)\) steps the distance to the optimum is at most \(\sqrt{89}(.9)^k/n+10\eta<2^{-b-7}\). By \equationlink{EVALUATION}{2}{EVALUATION-5} the log loss is below \(1.9\cdot 2^{-2b-14}\). Evaluate \(L\) there to \(2^{-b-2}\) and give the result radius \(2^{-b-1}\). This proves the stated bound. To obtain an absolute approximation to \(M_n\) itself, allow \(O(n\log n)\) extra bits before exponentiating and multiplying by \(n^n\), since \(0<L_*<1\) by \chapterref{BRIDGE} and the explicit trial.

This procedure gives a worst-case guarantee even when the fast proposal in \filelink{value_even.py}{\code{value\_even.py}} is unsuccessful. It is independent of the floating-point solver. For the finitely many smaller orders, the fixed algebraic numbers specified in \chapterref{ROOT} have polynomial-time refinement in \(b\) by isolation and bisection. The odd formula has the same elementary evaluation property.

\subsection{One numerical command for both parities}\label{sec-EVALUATION-7}

\filelink{maximum.py}{\code{maximum.py}} returns enclosures of both \(M_n\) and \(\log(M_n/n^n)\). It uses the theorem proved by the main checks.

The displayed \(\pm\) values are enclosing radii. The accuracy request is for relative error on the product and absolute error on the normalized log. At 0, 1, 2, 4 and 6 and every odd order the code directly evaluates the formulas. At even orders from 128 it uses \equationlink{EVALUATION}{4}{EVALUATION-9}. Elsewhere it obtains a verified enclosure of the actual free \(x\) coordinates in \chapterref{ROOT} and then refines by an interval Hessian bound. Here is the latter argument.

At 8, 10, 12 and 14, obtain the enclosed directions and positions from the \chapterref{SINE} winning row, applying its same tests. Find the cyclic shift of the known graph to the prescribed signs of \chapterref{ROOT}. At orders 16 through 126, apply the winning KKT contraction and the homogeneous secant comparison of \chapterref{SECANT} with its angle and feasibility checks. In both cases divide all oriented contact vectors by the first opposite one. Their imaginary parts are the \(x\) coordinates of \chapterref{ROOT}. The increasing order between consecutive directions is checked explicitly. This step produces an enclosure of the maximizing free vector \(t_*\), using neither the new proposal nor its computed gradient.

In the free variables \(t\) put \(f(t)=\log F\). If closure imposes an equation, eliminate \(x_1\) with it. In either case \(dx=B\,dt\) with \(B\) constant. Write
\displaymathblock{EVALUATION-17}{}{
Z=a+L y+M x,\quad J=M-L\,\operatorname{diag}(x_j/y_j),\quad
g_i=2\sum_{j\ne i}1/(Z_i-Z_j).
}
The matrices \(L,M\) are built by propagating each coordinate unit vector in \equationlink{ROOT}{1}{ROOT-5} separately for the real and imaginary direction components. For \(i\ne j\) set \(K_{ij}=2/(Z_i-Z_j)^2\), and set the diagonal by zero row sums. Then
\displaymathblock{EVALUATION-18}{}{
\nabla f=B^\top\Re(J^\top g),\qquad
\nabla^2 f=B^\top\Re\left(J^\top KJ-
\operatorname{diag}\left((L^\top g)_j/y_j^3\right)\right)B .
}
The transposes are ordinary, since we are taking real parts of complex logarithmic derivatives. The diagonal uses \(d^2y_j/dx_j^2=-1/y_j^3\).

Given a dyadic proposal \(t\) the script checks \(\|t-t_*\|_\infty<10^{-19}\) from the original enclosures. On this entire cube about \(t\) interval arithmetic verifies, for a fixed inverse approximation \(E\),
\displaymathblock{EVALUATION-19}{}{
\|I-E\nabla^2 f\|_\infty<1/2 .
}
The cube is within the ordered open sector by the order checks on the interval coordinates. Since \(\nabla f(t_*)=0\), the mean value bound on the map \(v\mapsto v-E\nabla f(v)\) now gives
\displaymathblock{EVALUATION-20}{}{
\|t-t_*\|_\infty\le 2\|E\nabla f(t)\|_\infty .
}
Evaluating the product on the resulting smaller box gives the enclosure printed by the command. All inequalities are checked afresh. The script checks its requested precision and stops on an unsuccessful proposal. The worst-case proof of \sectionlink{EVALUATION}{5}{sec-EVALUATION-6} uses a different, guaranteed iteration.

\section{A common field for the extremal coordinates}\label{sec:DEGREE}
For even \(n\ge6\) normalize as in \chapterref{ROOT}, so the first opposite sites are \(1,-1\). The following bound controls one real number field containing all real and imaginary coordinates of this ordered maximizer, all its squared distances and \(M_n\). Put
\displaymathblock{DEGREE-1}{}{
h=\begin{cases}3&6\mid n,\\1&6\nmid n,\end{cases}\qquad
e={\bf1}_{h=1},\quad d=n/(2h)-1,\quad p=d-e,\quad N=n(n-3)/(2h).
}
There is such a field of degree over the rationals at most
\displaymathblock{DEGREE-2}{1}{
\boxed{(2-e)2^d\binom{N+d-1}{p}}.
}
In particular the degree is at most \((2\exp(1)n+O(1))^p\) up to an absolute factor, by \(\binom{m}{p}\le(\exp(1)m/p)^p\). The leading exponent in base \(n\) is at most \((1/2+o(1))n\) when \(6\nmid n\), and \((1/6+o(1))n\) on multiples of six. At six the bound is 2. At twelve it is 72, consistent with the separate \hyperref[sec:TWELVE]{degree-52 calculation}.

General upper bounds for the degree of polynomial extrema on compact
semialgebraic sets are given, for instance, in \cite[Theorem~1]{JPT}.
Here we use the graph and the symmetries of the winner. Logarithmic
derivatives, as in the study of maximum likelihood degree~\cite{Huh},
make the stationarity equations bilinear after the introduction of
reciprocals. Since the coefficients are prescribed, we must verify
nonsingularity at the root in question.

\subsection{Nondegeneracy on the sector}\label{sec-DEGREE-1}

Use \(x_j,y_j,\ 1\le j\le d\) as in \chapterref{ROOT}. Locally the \(y\) variables are smooth positive square roots, and the \(x\) variables run over an open subset of an affine space of dimension \(p\). We claim the Hessian of the restricted log product in any affine coordinates on that space is negative definite at the maximum. If \(p=0\) there is nothing to check.

\begin{itemize}
\item For \(6\le n\le14\), \equationlink{SINE}{11}{SINE-25} bounds the loss below by a positive definite quadratic on the allowed gap displacements. In the correspondence of \sectionlink{SINE}{10}{sec-SINE-14} the gap list has injective differential on the sector. Indeed if every gap derivative is zero then every direction angle has the same derivative, and \(U_0=1\) makes it zero. Thus every free \(x\) derivative is zero. Apply the quadratic bound along any nonconstant affine line in the \(x\) variables through the maximum and divide by the squared displacement.
\item For \(16\le n\le126\), \sectionlink{SECANT}{7}{sec-SECANT-9} verifies invertibility of the Jacobian of the full stationary system. That Jacobian has blocks \(H,A^\top,A,0\), with \(H\) the Lagrangian Hessian and \(A\) the derivative of the constraints, including the gauges. Invertibility implies \(A\) has full row rank, and \(H\) as a bilinear form on \(\ker A\) is nonsingular. Indeed if \(u\in\ker A\) annihilates \(\ker A\) under \(H\), then \(Hu\in\operatorname{im} A^\top\), giving a Jacobian null vector unless \(u=0\). The constraint set is a smooth manifold there and the noncontacts are strictly slack, so \(H\) is negative semidefinite on its tangent space by maximality. It is therefore negative definite there. The sector, translated to mean zero, satisfies these constraints. The phase gauge follows by reflection. In fact \(U_{2j}\) and \(w_j\) are in the same closed quadrant because \(U_m=\mathrm i\), and \(\langle Z_j/w_j\rangle\) is real positive. If the centered differential vanishes, the original derivative is a translation. It vanishes at \(Z_0=1\), hence at every site. The contact directions and every \(x\) then have zero derivative. The sector immersion therefore pulls the negative definite form back to a negative definite form.
\item For \(n\ge128\) a neighborhood of the sector optimum lies in the open window of \equationlink{EVALUATION}{1}{EVALUATION-2}, without imposing stationarity. The coordinates of \sectionlink{FROZEN}{8}{sec-FROZEN-8} give a smooth map into its convex parameter region. If its derivative vanishes along a direction, then \(\theta'=0,\ v'=0\). By the implicit contact equation \(q'=0\), so all centered coordinates have zero derivative. As before this forces every \(x\) derivative to vanish. Strictly negative curvature in \chapterref{FROZEN} and stationarity give the result.
\end{itemize}

This proves nondegeneracy without any assumption about other stationary points. In particular it is unnecessary to exclude singular components of the complex critical locus away from the optimum.

\subsection{The short list of factors}\label{sec-DEGREE-2}

Let \(K^+=\mathbb Q\) for \(h=1\) and \(\mathbb Q(\sqrt3)\) for \(h=3\). Put \(K=K^+(\mathrm i)\). There are \(n(n-3)/2\) unordered pairs outside the prescribed contacts. The linear forms below are affine forms over \(K\).

Reflection gives \(\overline Z_i=Z_{-i}\) in the normalized coordinates of \chapterref{ROOT}, so conjugation merely permutes the complex differences of noncontacts up to signs. Indeed the directions give the same contact equations after reflecting and reversing indices, with the same initial pair. For \(h=3\) simultaneous shift of both indices by \(n/3\) multiplies a difference by \(e^{2\pi\mathrm i/3}\). To see this, the sign list has period \(n/3\) and both the \(U_{2j}\) and the center increments have this covariance. Every orbit of unordered pairs under the shift has size three, since a group of order three cannot nontrivially permute two elements and the shift fixes no site. For \(h=1\) use singleton orbits.

Choose one oriented difference \(L_k=Z_{i_k}-Z_{j_k}\) in each of the \(N\) orbits. Since contacts contribute a constant,
\displaymathblock{DEGREE-3}{}{
F=\mathrm{const}\cdot (L_1L_2\cdots L_N)^{2h}
}
on the sector, with nonzero constant in \(K\). Each \(L_k\) depends affinely on \(x\) and \(y\). These factors are all nonzero at the maximum.

\subsection{Counting nonsingular solutions}\label{sec-DEGREE-3}

Introduce \(v_1=1\) and \(N-1\) new unknowns for the ratios \(v_k=L_1/L_k\). Keep the \(d\) circles and the \(e\) linear closure equations of \chapterref{ROOT}. Add
\displaymathblock{DEGREE-4}{2}{
\begin{aligned}
v_k L_k-L_1&=0                                  &&(2\le k\le N),\\
\sum_{k=1}^N v_k\left(y_j\partial_{x_j} L_k-x_j\partial_{y_j}L_k\right)
-\lambda c_j y_j&=0            &&(1\le j\le d).
\end{aligned}
}
When \(e=0\) omit \(\lambda\) and its term. In the other case it is a scalar Lagrange multiplier, rescaled by \(L_1/(2h)\).

The maximum gives a simple complex solution of this square system. Locally solve the circle and reciprocal equations for \(y\) and \(v\) by their nonzero diagonal derivatives. Divide the last \(d\) equations by \(y_jL_1\), and when needed use the local variable \(\lambda/L_1\). The resulting system is stationarity of \((\log F)/(2h)\) in \(x\) with at most one linear constraint. Its Jacobian is nonsingular by \sectionlink{DEGREE}{1}{sec-DEGREE-1}, since the Hessian on the kernel is nonsingular and \(c_1=2\) in the constrained case. This argument is valid after complexification by local analytic continuation, or just by the identical Jacobian calculation at the real sector coordinates.

Use the two groups of variables \((x,y)\) and \((v_2,\ldots,v_N,\lambda)\), with the last entry omitted if appropriate. They have sizes \(2d,N-1+e\). The bidegrees are bounded respectively by \((2,0)\) for the \(d\) circles, \((1,0)\) for the \(e\) closure conditions, and \((1,1)\) for all \(N-1+d\) equations in \equationlink{DEGREE}{2}{DEGREE-4}. The multihomogeneous Bézout bound~\cite[p.~4]{MM} on isolated roots is the coefficient
\displaymathblock{DEGREE-5}{}{
[s^{2d}t^{N-1+e}]\,(2s)^d s^e (s+t)^{N-1+d}
=2^d\binom{N+d-1}{p}.
}
To recall why the coefficient bounds simple roots, homogenize separately in the two projective groups. A system of products of generic linear forms of the indicated types has exactly this many simple intersections, by assigning one vanishing factor per equation and counting the assignments that pick exactly the dimension of each group. The locus of systems having a singular intersection is a proper algebraic set by projective elimination, and away from it the number is constant by compactness, the implicit function theorem and connectedness over the complex numbers. Simple roots persist under perturbation, so the count bounds even a special system.

The coordinates of a simple solution are algebraic over \(K\). For example a nontrivial transcendence basis among them would permit a derivation over \(K\) differentiating one of those elements to one, contradicting the invertible Jacobian. Every embedding of the solution field over \(K\) gives another simple root, and distinct embeddings differ on the coordinates. Thus the field generated by \(x\) and \(y\) over \(K\) has degree bounded by this coefficient. The extension by \(\mathrm i\) doubles both the real base degree and the degree of the real coordinate field. It follows that \(K^+(x,y)\) has degree over the rationals at most \equationlink{DEGREE}{1}{DEGREE-2}. It contains all site coordinates and the value by construction.

\section{The twelve-point discriminant}\label{sec:TWELVE}
\phantomsection\label{sec-TWELVE-1}

Twelve is the first multiple of six for which the simplex in \sectionlink{ROOT}{2}{sec-ROOT-2}
has positive dimension. It is an interval. The threefold rotation and
the reflection cut the twelve contact directions down to a single
variable. We use it to compute the degree as well as the value.
\begin{prop}\label{p:twelve}The following bounds hold.\displaymathblock{TWELVE-1}{}{
\begin{gathered}
|M_{12}-11503003235816.02418513926623249961|<10^{-18},\\[2pt]
|\log(M_{12}/12^{12})-0.25474947068830149339742550562512|<3\cdot10^{-32}.
\end{gathered}
}\end{prop}

Here is a scalar formula. Write \(s=\sqrt3\), let \(z\in(0,2-s)\), and set
\displaymathblock{TWELVE-2}{}{
\begin{aligned}
R&=\frac{1-3z^2}{s(1+z^2)}, & H&=R/2-2z/(1+z^2),\\
T&=1/8-3H^2/2, & V&=3H/4-H^3,\\
B&=2TR(1-R)(1/4+H^2)(R^3+(1-R)^3)\\
&\hspace{1cm}\cdot (T^2+(V-R^3)^2)(T^2+(V+(1-R)^3)^2).
\end{aligned}
}
There is exactly one root \(z_*\) of \(B'(z)=0\) in the stated interval. It is about \(0.13167342266340967546\). Then
\displaymathblock{TWELVE-3}{}{
\boxed{M_{12}=2^{132}3^{12} B(z_*)^6.}
}
The two real numbers \(z_*\) and \(M_{12}\) generate the same number field, of degree 52 over the rationals. That field also contains \(s\).

\subsection*{Global comparison and uniqueness}\label{sec-TWELVE-2}

Use \chapterref{SATURATION} and the entirety of the proof in \chapterref{SINE}, replacing \(n\) by 12, the number of variable angles by 11, the winning block list by
\displaymathblock{TWELVE-4}{}{
c=(1,1,2,1,1,2,1,1,2)
}
and the threshold \(\mu_0\) by \(25473/100000\). Thus the graph descriptions, bounds, closure correction and contraction argument apply without inferring any extrapolation from ten to twelve sites. The certificate \filelink{sine12.json}{\code{sine12.json}} is verified by \filelink{verify_sine.py}{\code{verify\_sine.py}}.

The \filelink{proof-2106.log}{recorded output} shows the 101 dihedral classes. In total the data use 4604 \(A\) terms, 1239 \(B\) terms, 137 \(C\) terms, 2381 \(T\) terms, 151 \(F\) terms and 133 \(Z\) terms. No \(F\) or \(Z\) term is used on the winner, and every \(A\) and \(B\) term there has exactly \(r=1\). The winning correction has \(|\beta|<4.19\cdot10^{-12}\). The test proves strict global uniqueness on this graph in the normalized coordinates of \chapterref{SINE} and excludes every other graph. This proof uses no conjecture about which contact patterns can occur for a local maximum beyond the proven saturation theorem.

\subsection*{The one free angle}\label{sec-TWELVE-3}

Let \(q\) be the gaps of \chapterref{SINE}. Choosing a new starting corner after three blocks advances the slots by four and preserves the block list. Therefore \(q_{j+4}=q_j\) by uniqueness. Reversal starting at slot 2 also preserves the order of block lengths. Reflect the configuration and start the new angular list there, using an opposite diameter direction if needed. This replaces \(q_j\) by \(q_{1-j}\), with indices modulo 12. Uniqueness now gives
\displaymathblock{TWELVE-5}{}{
(q_0,q_1,q_2,q_3)=(a,a,b,b),\qquad a+b=\pi/6,
\qquad a,b>0 .
}
The three leaves are attached at cycle separations \(3,3,3\). The shift and reversal induce symmetries cyclically permuting the leaves and transposing two leaves respectively. The leaves form an equilateral triangle, as also follows below. Every isometry of the whole set preserves them by the contact graph. Thus these six symmetries are the entire group.

Write \(x=e^{ia}, y=e^{i\pi/6}\) and \(\xi=-y^2\). At diameter one let the first four orbit representatives be
\displaymathblock{TWELVE-6}{}{
0,\quad 1,\quad 1-x,\quad W-xy,\qquad W=1-x+x^2.
}
The first three are cycle vertices and the fourth is the leaf of the third block. After three blocks the points transform by \(w\mapsto W+\xi w\). Its center is \(O=W/(1-\xi)\) and its third iterate is the identity, so these coordinates close identically for the whole one-parameter family. Subtract \(O\) and divide by \(x\). In the new coordinates the representatives become
\displaymathblock{TWELVE-7}{}{
Z_0=-R\bar y,\quad Z_1=1/2+iH,\quad Z_2=-1/2+iH,
\quad Z_3=(R-1)y,
}
where \(z=\tan(a/2)\) and \(R=(2\cos a-1)/\sqrt3\). Their cubes are \(iR^3,T+iV,-T+iV,i(R-1)^3\). The three points of one orbit have mutual distance \(\sqrt3|Z_i|\). The product of the nine distances between two orbits is \(|Z_i^3-Z_j^3|^3\). Squaring the unordered product thus gives \(3^{12} B(z)^6\) at diameter one. The scaling to diameter two proves the stated expression. All noncontact distances at the certified optimizer are strictly less than one and positive by the enclosure check. Consequently the parameter can vary in both directions there, and \(B(z)\ne0\) gives \(B'(z)=0\).

\subsection*{Scalar root count and algebraic degree}\label{sec-TWELVE-4}

The following small exact checks can be reproduced independently of the geometry certificate with \filelink{twelve_degree.py}{\code{twelve\_degree.py}}, \filelink{twelve_degree.log}{log}.

Define
\displaymathblock{TWELVE-8}{}{
\begin{aligned}
U &=24^{21}(1+z^2)^{15}B(z),\\
P &=\frac{(1+z^2)U'-30zU}{z^2(z-2+s)^2}=P_0+sP_1,\\
N &=P_0^2-3P_1^2 .
\end{aligned}
}
Direct polynomial arithmetic gives \(U,P\in\mathbb Z[s][z]\) with \(\deg P=26\). The coefficients of \((1+w)^{26}P((2-s)w/(1+w))\) have signs, in increasing order, thirteen positive followed by fourteen negative. Descartes' rule of signs or direct monotonicity after division by \(w^{13}\) proves the root count. The root found from the optimizer must therefore be this \(z_*\). \filelink{twelve.py}{\code{twelve.py}} and \filelink{twelve.log}{\code{twelve.log}} supply a separate symbolic expansion and numerical check.

For the degree, reduce modulo 43. Normalize \(N\) to be monic. It has degree 52, divides \(z^{43^{52}}-z\) and is relatively prime to \(z^{43^j}-z\) for \(j=26,4\). These three tests prove irreducibility by the finite-field factorization of Frobenius polynomials, as every proper divisor of 52 divides 26 or 4. Hence \(N\) is irreducible over the rationals. Its root \(z_*\) satisfies \(s=-P_0(z_*)/P_1(z_*)\) since the degree-26 denominator cannot vanish there. Thus the product belongs to \(\mathbb Q(z_*)\).

In \(\mathbb F_{43}[z]/(N)\) use the same substitution \(s=-P_0/P_1\) and evaluate \(m=2^{132}3^{12}B(z)^6\). All inverses exist and are checked. The reductions give \(m^{43^{26}}\ne m\) and \(m^{43^4}\ne m\), so \(m\) has degree 52. This proves the claimed degree of the characteristic-zero product. Indeed a rational relation between \(1,M_{12},\ldots,M_{12}^{51}\) could be made integral and primitive. It would reduce to a nontrivial relation modulo 43 because the monic polynomial obtained from \(N\) has coefficients integral at 43 and the denominators used to express the product are invertible modulo 43. In particular the degree of the product itself equals the full degree of its angle parameter.
\section*{Verification and data}\label{verification}
\addcontentsline{toc}{section}{Verification and data}
All computations needed for the classification can be repeated with
the files in the directory \code{anc} of the source archive. There are
473 graph classes at the five small even orders in \chapterref{SINE}.
The middle range in \chapterref{SECANT} has 56 even orders and 2,650
competing classes. No decimal printed in this paper takes the place of
a test of a strict inequality.

From \code{anc}, run
\begin{center}
\begin{tabular}{ll}
\code{uv run verify.py} & check the certificates,\\
\code{uv run maximum.py 12 126 128 --digits 35} & enclose three sample values.
\end{tabular}
\end{center}
The first command checks the files against \code{checksums.tsv}
before and after running the seventeen verification programs of
\cite{cert} and two further tests. The latter prove the inequalities in the
sixteen-point example of \chapterref{ROOT} and the degree computation in
\chapterref{TWELVE}. The programs specify their dependencies.
The first run requires access to Python~3.14 and the indicated
packages. For the corresponding computation in \cite{cert}, the
\filelink{proof-2106.tsv}{original manifest} includes the mathematical
notes and the \filelink{proof-2106.log}{log} records the checks.

The formalization \cite{Lean} uses the ordered product and diameter
constraint in \cite{FC}. Three entry points distinguish its conclusions.
In \href{https://github.com/spiderduckpig/erdos-1045-lean/blob/1c31f967374b403e4c6432b65601d6dec63c6bd7/Diameter/Exact.lean\#L20-L32}{\code{Exact.lean}}
the value is computed from finite sets of real roots by a separate
elimination argument. In
\href{https://github.com/spiderduckpig/erdos-1045-lean/blob/1c31f967374b403e4c6432b65601d6dec63c6bd7/Diameter/OddSolution.lean\#L28-L48}{\code{OddSolution.lean}}
one finds the odd formula, its equality case and the limit. Finally
\href{https://github.com/spiderduckpig/erdos-1045-lean/blob/1c31f967374b403e4c6432b65601d6dec63c6bd7/Diameter/Classification.lean\#L50-L124}{\code{Classification.lean}}
gives uniqueness under translations, rotations and permutations, the
three leaf positions and the counts of distance-preserving permutations.
The even-order assertions about leaves and symmetry start at six.

The two proofs use different estimates in several places, including
some finite comparisons. The simplex construction in
\chapterref{ROOT}, the cost analysis of the numerical method and the
algebraic degree at twelve are separate from the formalized assertions.
For earlier Lean proofs of the value at six and of the nonoptimality
of even regular polygons see \cite{Cole,Sean}.

\end{document}